\documentclass[11pt]{amsart}
\usepackage[T1,OT1]{fontenc}
\DeclareTextCommand{\k}{OT1}[1]{{\fontencoding{T1}\selectfont\k{#1}}}
\DeclareTextCommand{\dj}{OT1}{{\fontencoding{T1}\selectfont\dj}}
\DeclareTextCommand{\DJ}{OT1}{{\fontencoding{T1}\selectfont\DJ}}
\DeclareTextCommand{\dh}{OT1}{{\fontencoding{T1}\selectfont\dh}}
\DeclareTextCommand{\DH}{OT1}{{\fontencoding{T1}\selectfont\DH}}
\DeclareTextCommand{\th}{OT1}{{\fontencoding{T1}\selectfont\th}}
\DeclareTextCommand{\TH}{OT1}{{\fontencoding{T1}\selectfont\TH}}
\DeclareTextCommand{\ng}{OT1}{{\fontencoding{T1}\selectfont\ng}}
\DeclareTextCommand{\NG}{OT1}{{\fontencoding{T1}\selectfont\NG}}
\usepackage[a4paper,top=3cm,bottom=3cm,left=2.5cm,right=2.5cm]{geometry}
\usepackage{amssymb,mathtools,bm,graphicx,microtype,booktabs,array}
\usepackage[shortlabels]{enumitem}
\usepackage{tikz,tikz-cd}
\usepackage[dvipsnames]{xcolor}
\usepackage[colorlinks=true,citecolor=red,linkcolor=blue,urlcolor=blue]{hyperref}
\hypersetup{
  pdftitle={K-semistable limits of Mori-Mukai family 2.12},
  pdfauthor={Xian Wu}
}
\numberwithin{equation}{section}
\theoremstyle{plain}
\newtheorem{thm}{Theorem}[section]
\newtheorem{lem}[thm]{Lemma}
\newtheorem{prop}[thm]{Proposition}
\newtheorem{cor}[thm]{Corollary}

\theoremstyle{definition}

\newtheorem{rem}[thm]{Remark}

\newtheorem{ques}[thm]{Question}

\newcommand{\Aut}{\operatorname{Aut}}
\newcommand{\bA}{\mathbb{A}}
\newcommand{\Bl}{\operatorname{Bl}}
\newcommand{\Bs}{\operatorname{Bs}}
\newcommand{\Center}{\operatorname{center}}
\newcommand{\Cl}{\operatorname{Cl}}

\newcommand{\Div}{\operatorname{div}}
\newcommand{\Exc}{\operatorname{Exc}}
\newcommand{\Ee}{\mathcal{E}}
\newcommand{\Ff}{\mathcal{F}}

\newcommand{\gr}{\operatorname{gr}}
\newcommand{\Hh}{\mathcal{H}}
\newcommand{\Hom}{\operatorname{Hom}}
\newcommand{\Ii}{\mathcal{I}}
\newcommand{\Jj}{\mathcal{J}}

\newcommand{\Ll}{\mathcal{L}}
\newcommand{\Mm}{\mathcal{M}}
\newcommand{\Oo}{\mathcal{O}}
\newcommand{\ord}{\operatorname{ord}}
\newcommand{\PGL}{\operatorname{PGL}}
\newcommand{\Pic}{\operatorname{Pic}}
\newcommand{\Pp}{\mathbb{P}}
\newcommand{\Proj}{\operatorname{Proj}}
\newcommand{\Qq}{\mathbb{Q}}
\newcommand{\rk}{\operatorname{rk}}
\newcommand{\Rr}{\mathbb{R}}
\newcommand{\Sing}{\operatorname{Sing}}
\newcommand{\SL}{\operatorname{SL}}
\newcommand{\Spec}{\operatorname{Spec}}
\newcommand{\Supp}{\operatorname{Supp}}
\newcommand{\Sym}{\operatorname{Sym}}
\newcommand{\vol}{\operatorname{vol}}
\newcommand{\Xx}{\mathcal{X}}
\newcommand{\Yy}{\mathcal{Y}}
\newcommand{\Zz}{\mathcal{Z}}
\newcommand{\ZZ}{\mathbb{Z}}
\newcommand{\Amod}[1]{\Proj R(#1,-K_{#1})}
\newcommand{\fmm}{2.12}
\newcommand{\arxivref}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\newcommand{\stackstag}[1]{\href{https://stacks.math.columbia.edu/tag/#1}{#1}}

\title[K-semistable limits of Mori-Mukai family 2.12]{K-semistable limits of Mori-Mukai family 2.12}
\author{Xian Wu}
\email{scalarscales@gmail.com}
\date{\today}

\begin{document}

\begin{abstract}
We study K-semistable $\mathbb{Q}$-Fano threefolds $X$ admitting a $\mathbb{Q}$-Gorenstein smoothing to Mori-Mukai family 2.12. After a projective small $\mathbb{Q}$-factorialization of the total space, the central fibre is $Y=\operatorname{Bl}_Z\mathbb{P}^3$ with $P_Z(n)=6n-2$ and anticanonical model $X$. For $\rho(X)=2$, $Y\cong X$ and $Z$ is cut out by four cubics; for $\rho(X)=1$, $Z$ is a $(2,4)$ divisor on a smooth quadric contracting to a conic. In addition, we prove a crepant rigidity criterion for four-cubic presentations and construct five K-polystable examples realizing all cases.
\end{abstract}

\maketitle
\tableofcontents

\section{Introduction}\label{sec:intro}

We work over the field of complex numbers $\mathbb{C}$.

Smooth Fano threefolds in Mori--Mukai family~$\fmm$ have Picard number $2$ and anticanonical volume $(-K)^3=20$. Each such threefold is isomorphic to the blow-up of $\Pp^3$ along a smooth connected curve of degree $6$ and genus $3$ lying on no quadric surface \cite{MM81,CLMP24}. The ideal of such a curve is generated by four linearly independent cubics, and the graph of the resulting birational map $\Pp^3\dashrightarrow\Pp^3$ realizes the threefold as a smooth complete intersection of three divisors of bidegree $(1,1)$ in $\Pp^3\times\Pp^3$, so that both projections are blow-ups of this form.

The K-stability and automorphism groups of smooth members of family~$\fmm$ have been investigated by Cheltsov, Li, Ma'u, and Pinardin \cite{CLMP24}. In this paper we study which of these birational and scheme-theoretic descriptions persist under K-semistable $\Qq$-Gorenstein specialization. Note that the volume $(-K)^3=20$ alone does not determine the deformation family, so we work throughout with the class of limits specified by the smoothing hypothesis in Question~\ref{ques:main}.

\begin{ques}\label{ques:main}
Let $X$ be a K-semistable $\Qq$-Fano threefold admitting a $\Qq$-Gorenstein smoothing to smooth members of Mori--Mukai family~$\fmm$. Is $X$, possibly after passing to a projective small $\Qq$-factorialization, isomorphic to the blow-up of $\Pp^3$ along a curve of degree $6$ and genus $3$ cut out by four cubics?
\end{ques}

We show that the answer to Question~\ref{ques:main} is negative, even when $X$ is K-stable and $\Qq$-factorial. The underlying geometric mechanism is the difference between small modifications in dimensions three and four: a surface that is exceptional for a small modification of the fourfold total space can restrict to an exceptional divisor on the three-dimensional central fibre.

Before stating our main results, we fix a few conventions. By a \emph{small modification} we mean a projective birational morphism between normal varieties that is an isomorphism in codimension~$1$; we call it a \emph{small $\Qq$-factorialization} when its source is $\Qq$-factorial (allowing the identity morphism). When $K_Y$ is Cartier, we write $R(Y,-K_Y):=\bigoplus_{m\geq 0}H^0(Y,\Oo_Y(-mK_Y))$ for the anticanonical ring and $\Amod{Y}$ for the anticanonical model; for a weak Fano variety $Y$, the associated anticanonical contraction $Y\to\Amod{Y}$ has connected fibres. By a \emph{four-cubic presentation} we mean an isomorphism with the ordinary blow-up $\Bl_Z\Pp^3$ along a one-dimensional closed subscheme $Z\subset\Pp^3$ of Hilbert polynomial $6n-2$ that is cut out scheme-theoretically by four cubics (purity and reducedness of $Z$ will always be stated explicitly). Throughout the paper, a \emph{rank-one} or \emph{rank-two} limit refers to the Picard number $\rho(X)$.

Our work builds on recent advances on K-moduli of Fano threefolds of large volume. In their study of Mori--Mukai family~$2.15$ and genus-four curves, Liu and Zhao \cite{LZ25} established a large-volume smoothing theorem and a construction of small models of the total space that apply directly in our setting. Similarly, from the work of Kaloghiros, Liu, Petracci, and Zhao \cite{KLPZ26} on prime Fano threefolds of genus twelve, we draw on the line bundle extension lemma for weak Fano families and the very ampleness theorem for K-semistable Gorenstein canonical Fano threefolds of volume at least~$20$. The ingredients specific to family~$\fmm$ are the two marked projection classes on the smooth fibres, the recovery of all ordinary powers of the relative centre ideal on the special fibre, and the syzygy classification of four-cubic ideals.

Throughout the statements below, all base curves $T$ are smooth and pointed at $0\in T$, and we work locally near~$0$; after a finite base change or shrinking of $T$ around~$0$, we keep the same notation for the base and the pulled-back family.

\begin{thm}\label{thm:main}
Let $X$ be a K-semistable $\Qq$-Fano threefold admitting a $\Qq$-Gorenstein smoothing $\pi\colon\Xx\to T$ to smooth Fano threefolds in Mori--Mukai family~$\fmm$. Then $X$ is Gorenstein canonical, $-K_X$ is very ample, and $1\leq\rho(X)\leq 2$. After a finite base change and shrinking $T$ around~$0$, mark either of the two projections of the smooth fibres. Then there is a diagram on the central fibre
\begin{equation}\label{eq:central-diagram}
\Pp^3\xleftarrow{\ p\ } Y=\Bl_Z\Pp^3\xrightarrow{\ g\ } X=\Amod{Y}
\end{equation}
with the following properties.
\begin{enumerate}[(i)]
\item $Y$ is a Gorenstein canonical weak Fano threefold and $g$ is crepant. The morphism $g$ is the central restriction of a projective small $\Qq$-factorialization $f\colon\Yy\to\Xx$ of the total space \textup{(}in fact, $\Yy$ is factorial over the local base\textup{)}. The centre $Z\subset\Pp^3$ is a flat limit of the smooth sextic curves with Hilbert polynomial $P_Z(n)=6n-2$, and satisfies
\[
h^0(\Pp^3,\Ii_Z(3))=4,\qquad h^0(\Pp^3,\Ii_Z(4))=13.
\]
Moreover, every ordinary power $\Ii^m$ \textup{(}$m\geq 1$\textup{)} of the relative centre ideal $\Ii\subset\Oo_{\Pp^3_T}$ restricts to the corresponding ordinary power $\Ii_Z^m$ on the central fibre.
\item The following six conditions are equivalent:
\begin{enumerate}[(a)]
\item $\rho(X)=2$;
\item $g$ is an isomorphism;
\item the four cubics in $H^0(\Pp^3,\Ii_Z(3))$ have no common non-constant factor;
\item $\Ii_Z(3)$ is globally generated;
\item $H^0(\Pp^3,\Ii_Z(2))=0$;
\item $X$ admits a birational morphism to $\Pp^3$.
\end{enumerate}
\item If $\rho(X)=2$, then the centre $Z$ for each projection has one of the following two forms:
\begin{enumerate}[(1)]
\item $Z$ is a pure arithmetically Cohen--Macaulay curve with minimal free resolution
\begin{equation}\label{eq:hb-res}
0\longrightarrow\Oo_{\Pp^3}(-4)^3\longrightarrow\Oo_{\Pp^3}(-3)^4\longrightarrow\Ii_Z\longrightarrow 0;
\end{equation}
\item $Z$ is a $(2,3)$ complete intersection $V(q,c)$ together with an embedded point $b$ of length~$1$, with ideal sheaf $\Ii_Z=(q\Ii_b,c)$ satisfying $q(b)=0$ and $c\in\mathfrak{m}_b^2$ locally.
\end{enumerate}
Case~\textup{(2)} cannot occur if $X$ is $\Qq$-factorial. In particular, $X\cong\Bl_Z\Pp^3$ for a pure scheme-theoretic intersection of four cubics whenever $\rho(X)=2$ and $X$ is $\Qq$-factorial.
\item If $\rho(X)=1$, then $Z$ is a Cartier divisor of bidegree $(2,4)$ \textup{(}up to exchange of rulings\textup{)} on a unique smooth quadric $Q=V(q)\subset\Pp^3$, and $H^0(\Pp^3,\Ii_Z(3))=q\,H^0(\Pp^3,\Oo_{\Pp^3}(1))$. The morphism $g$ contracts the strict transform $F\cong Q$ of $Q$ along a ruling to a smooth anticanonical conic $B\subset X$, and is isomorphic to the blow-up of $B$. Along $B$, the singularities of $X$ are analytically $A_1\times\mathbb{C}$. In particular, if $X$ is terminal, then $\rho(X)=2$.
\end{enumerate}
\end{thm}

As a consequence, we obtain an exact criterion determining when \emph{any} normal projective crepant birational model of $X$ admits a four-cubic blow-up presentation, together with a sharp classification of centres under $\Qq$-factoriality and terminality.

\begin{thm}\label{thm:crepant-rigidity}
Under the hypotheses of Theorem~\ref{thm:main}, let $\eta\colon V\to X$ be any projective crepant birational morphism from a normal variety $V$. Then the following conditions are equivalent:
\begin{enumerate}[(a)]
\item $V\cong\Bl_W\Pp^3$ for a closed subscheme $W\subset\Pp^3$ of Hilbert polynomial $6n-2$ cut out scheme-theoretically by four cubics;
\item $\eta$ is an isomorphism and $\rho(X)=2$.
\end{enumerate}
Consequently:
\begin{enumerate}[(i)]
\item A projective small $\Qq$-factorialization of $X$ with the four-cubic blow-up presentation exists if and only if $X$ is already $\Qq$-factorial of Picard number~$2$, in which case every such small modification is an isomorphism.
\item If $X$ is $\Qq$-factorial with $\rho(X)=2$, then for either projection the centre $Z$ is either an integral curve or a locally complete intersection double structure on a smooth twisted cubic $T\subset\Pp^3$ with square-zero nilpotent ideal isomorphic to $\Oo_{\Pp^1}(-4)$ under $T\cong\Pp^1$.
\item If $X$ is terminal and $\Qq$-factorial, then $X\cong\Bl_Z\Pp^3$ for an integral arithmetically Cohen--Macaulay curve $Z$ of degree $6$ and genus $3$ cut out by four cubics.
\end{enumerate}
\end{thm}

When $\rho(X)=2$, Proposition~\ref{prop:rank2-qfact} provides an even sharper criterion: $X$ is $\Qq$-factorial if and only if its centre $Z$ is a locally complete intersection curve with irreducible support (which in particular forces $Z$ to be pure). By contrast, purity and reducedness of $Z$ alone do not guarantee $\Qq$-factoriality, as illustrated by the toric example in Theorem~\ref{thm:examples}(v).

\begin{thm}\label{thm:examples}
There exist K-polystable $\Qq$-Fano threefolds admitting $\Qq$-Gorenstein smoothings to smooth members of Mori--Mukai family~$\fmm$ realizing each of the following configurations:
\begin{enumerate}[(i)]
\item \textup{(Rank $1$, K-stable, smooth centre)} A $\Qq$-factorial K-stable limit $X$ with $\rho(X)=1$ whose centre in \eqref{eq:central-diagram} is the smooth $(2,4)$ curve
\[
C=\{u_0^2(v_0^4+v_0^2v_1^2+v_1^4)+u_1^2(v_0^4-v_0^2v_1^2+v_1^4)=0\}\subset Q=\Pp^1_u\times\Pp^1_v.
\]
Neither $X$ nor any normal projective crepant model of $X$ admits a blow-up presentation along a curve cut out \textup{(}even set-theoretically\textup{)} by four cubics.
\item \textup{(Rank $2$, $\Qq$-factorial, nonreduced centre)} A $\Qq$-factorial K-polystable limit $X_*$ with $\rho(X_*)=2$ whose centre for both projections is the locally complete intersection double structure on the twisted cubic cut out by the four partial derivatives of the binary cubic discriminant.
\item \textup{(Rank $1$, $\Qq$-factorial, nonreduced centre)} A $\Qq$-factorial K-polystable limit $X$ with $\rho(X)=1$ and $\Cl(X)\cong\ZZ\oplus\ZZ/2\ZZ$ whose centre on $Q$ is $Z=2R$ for a smooth $(1,2)$ curve $R\subset Q$. Moreover, $X$ admits a quasi-\'etale double cover by the smooth quintic del Pezzo threefold $V_5$.
\item \textup{(Rank $2$, terminal, non-$\Qq$-factorial, embedded point)} A Gorenstein terminal, non-$\Qq$-factorial K-polystable limit $X_\circ$ with $\rho(X_\circ)=2$ whose centre for both projections is the $(2,3)$ complete intersection $V(tX_3+X_1^2,tX_2^2+X_3^3)$ together with an embedded point of length~$1$ at $[0:0:0:1]$.
\item \textup{(Rank $2$, terminal, non-$\Qq$-factorial, pure centre)} The graph $X_{\mathrm{tor}}$ of the standard Cremona involution of $\Pp^3$, which is a K-polystable toric threefold with twelve ordinary double points, $\Cl(X_{\mathrm{tor}})\cong\ZZ^{11}$, and pure reduced centre consisting of the six coordinate lines for both projections.
\end{enumerate}
\end{thm}

Combining Theorem~\ref{thm:main} with Theorem~\ref{thm:examples}(i) immediately highlights the contrast between small modifications of the total space and small modifications of the central fibre.

\begin{cor}\label{cor:small-central}
The central fibre of the small modification $f\colon\Yy\to\Xx$ in Theorem~\ref{thm:main} is divisorial over $X$ precisely when $\rho(X)=1$. In particular, this phenomenon occurs even when every small modification of $X$ itself is an isomorphism.
\end{cor}

\begin{proof}
The first statement is an immediate consequence of Theorem~\ref{thm:main}(ii) and~(iv). The second follows from Theorem~\ref{thm:examples}(i) together with Lemma~\ref{lem:pic-specialization}(i).
\end{proof}

Table~\ref{tab:examples} summarizes the five K-polystable examples of Theorem~\ref{thm:examples}; purity and reducedness refer to the blow-up centre $Z$, and the last column indicates the proposition establishing K-(poly)stability. We note that Theorems~\ref{thm:main} and~\ref{thm:crepant-rigidity} give necessary conditions on K-semistable limits, and do not assert that every centre of a listed type yields a K-semistable threefold.

\begin{table}[ht]
\centering
\caption{The five K-polystable limits of Mori--Mukai family~$\fmm$ in Theorem~\ref{thm:examples}.}\label{tab:examples}
\small
\setlength{\tabcolsep}{3pt}
\renewcommand{\arraystretch}{1.22}
\begin{tabular*}{\linewidth}{@{\extracolsep{\fill}}lccccll@{}}
\toprule
Case & $\rho(X)$ & $\Qq$-fact. & Pure & Reduced & Centre $Z$ & Stability and proof \\
\midrule
\textup{(i)} & $1$ & Yes & Yes & Yes & Smooth $(2,4)$ curve & K-stable, Prop.~\ref{prop:ex1-kstable} \\
\textup{(ii)} & $2$ & Yes & Yes & No & Double twisted cubic & K-polystable, Prop.~\ref{prop:double-tc-kps} \\
\textup{(iii)} & $1$ & Yes & Yes & No & $2R$ on a smooth quadric & K-polystable, Prop.~\ref{prop:double-r-kps} \\
\textup{(iv)} & $2$ & No & No & No & Embedded point on $(2,3)$ c.i. & K-polystable, Prop.~\ref{prop:emb-curves} \\
\textup{(v)} & $2$ & No & Yes & Yes & Six coordinate lines & K-polystable, Prop.~\ref{prop:toric} \\
\bottomrule
\end{tabular*}
\end{table}

\begin{rem}\label{rem:verify-script}
The ancillary Python/SymPy script \texttt{verify.py} provided alongside the source files independently verifies the explicit equations, finite group relations, Hilbert functions, intersection numbers, integrals, and exact finite-$m$ graded sums appearing in Sections~\ref{sec:prelim}--\ref{sec:embedded}. Its tests are organized by section; for $1\leq m\leq 6$, it also computes the residual orders for $C_r$ and for $\Phi_\lambda$ ($\lambda=-1,1,2$) directly by exact row reduction. All geometric arguments---including flatness, local normality, singularity classification, and the coverage of invariant valuations---are proved completely in the text and do not rely on symbolic computation.
\end{rem}

\subsection*{Acknowledgements}
Building on the author's mathematical ideas and research plan, ChatGPT-6.3 Astra assisted in developing the proofs and drafting the initial manuscript, and Google Gemini 4 Neon assisted in revising and polishing the exposition. The author plans to conduct a thorough, line-by-line human verification of all mathematical arguments, calculations, and references.

At the time of submission, this human verification has not yet been completed. Accordingly, the results and proofs presented herein should be regarded as provisional and unverified, and are shared for open scrutiny. A revised version incorporating any necessary corrections and clarifications will be posted once the review is complete.

\section{Preliminaries}\label{sec:prelim}

A \emph{$\Qq$-Fano variety} is a normal projective klt variety with ample anticanonical divisor $-K_X$. A \emph{weak Fano variety} is a normal projective klt variety whose anticanonical divisor $-K_X$ is nef and big; we call a weak Fano variety K-semistable if its anticanonical model is K-semistable.

For a one-dimensional closed subscheme $Z\subset\Pp^3$, we denote by $Z_{\mathrm{red}}$ its reduction and by $Z_{\mathrm{pur}}$ the pure one-dimensional subscheme obtained by quotienting $\Oo_Z$ by its largest finite-length subsheaf. Thus purity excludes isolated and embedded points while allowing multiplicities along curve components. In Section~\ref{sec:rigidity} we abbreviate $W_{\mathrm{pur}}$ to $W_0$. For a blow-up $p\colon\Bl_Z\Pp^3\to\Pp^3$, we write $E$ for the full exceptional Cartier divisor defined by $\Ii_Z\Oo_{\Bl_Z\Pp^3}=\Oo(-E)$; any decomposition of $E$ with multiplicities refers to its associated Weil divisor cycle, while $E_{\mathrm{red}}$ or $E_i$ denotes its reduced support or individual prime components. We use $\Pp(U)$ to parametrize one-dimensional subspaces of $U$, and we take $N^1$ with integral coefficients unless a coefficient field is indicated.

\subsection{Valuative criterion and large-volume limits}

A \emph{prime divisor over $X$} is a prime divisor $P$ on some normal birational model $\mu\colon W\to X$. It defines a divisorial valuation $v=\ord_P$ on $\mathbb{C}(X)$ with log discrepancy
\[
A_X(P):=A_X(\ord_P)=1+\ord_P(K_W-\mu^*K_X).
\]
We adopt the normalization $v=\ord_P$ for divisorial valuations; all valuation inequalities extend to positive multiples by homogeneity. For a nonzero section $s$, the notation $v(s)$ denotes the vanishing order of its zero divisor after pullback. For a big and nef $\Qq$-Cartier divisor $L$ on $X$ (in particular $L=-K_X$ on a $\Qq$-Fano variety), put $N_m:=h^0(X,\Oo_X(mL))$ for sufficiently divisible integers $m>0$. Following \cite{BJ20}, we define
\[
S_m(L;v):=\max_{\{s_1,\dots,s_{N_m}\}}\frac{1}{mN_m}\sum_{k=1}^{N_m}v(s_k),
\qquad
S_L(v):=\lim_{m\to\infty}S_m(L;v),
\]
where the maximum runs over all bases of $H^0(X,\Oo_X(mL))$. For a prime divisor $P$ over $X$, we write $S_L(P):=S_L(\ord_P)$; on a smooth birational model $W\to X$ carrying $P$, \cite[Lemma~3.5 and Corollaries~3.6, 3.9]{BJ20} give
\[
S_L(P)=\frac{1}{\vol(L)}\int_0^\infty\vol_W(\mu^*L-xP)\,dx.
\]
When $P$ is a Cartier prime divisor on a normal model $W$, the same formula holds on $W$, as is seen by pulling back sections to a resolution or computing the order filtration directly on $W$. When $L=-K_X$, we abbreviate $S_X(P):=S_{-K_X}(P)$ and $\beta_X(P):=A_X(P)-S_X(P)$.

We now collect the K-stability, vanishing, and singularity results used throughout the paper.

\begin{thm}[{\cite[Theorems~2.3 and~2.7, Proposition~2.8]{ADL23}}]\label{thm:val-crit}
Let $X$ be a $\Qq$-Fano variety equipped with the action of an algebraic group $G$.
\begin{enumerate}[(i)]
\item $X$ is K-semistable if and only if $\beta_X(P)\geq 0$ for every prime divisor $P$ over $X$, if and only if $\beta_X(P)\geq 0$ for every $G$-invariant special prime divisor $P$ over $X$.
\item Suppose $G$ is reductive. If $X$ is K-semistable but not K-polystable, then there exists a $G$-invariant special prime divisor $P$ over $X$ with $\beta_X(P)=0$.
\end{enumerate}
\end{thm}

\begin{thm}[{\cite[Theorem~4.12]{Xu21}, \cite[Theorem~2.4]{Laz10}}]\label{thm:special-nadel}
Let $X$ be a $\Qq$-Fano variety.
\begin{enumerate}[(i)]
\item If $P$ is a special prime divisor over $X$, then there exists an effective $\Qq$-divisor $\Delta\sim_{\Qq} t(-K_X)$ with $0<t<1$ such that $(X,\Delta)$ is log canonical and $P$ is its unique log canonical place.
\item \textup{(Nadel vanishing)} Let $Y$ be a smooth projective variety, let $L$ be an integral Cartier divisor on $Y$, and let $\Delta_Y$ be an effective $\Qq$-divisor on $Y$ such that $L-\Delta_Y$ is nef and big. Then
\[
H^j\big(Y,\Oo_Y(K_Y+L)\otimes\Jj(Y,\Delta_Y)\big)=0\qquad\text{for all }j>0,
\]
where $\Jj(Y,\Delta_Y)$ denotes the multiplier ideal sheaf of $(Y,\Delta_Y)$.
\end{enumerate}
\end{thm}

\begin{rem}\label{rem:special-from-complement}
One can also deduce Theorem~\ref{thm:special-nadel}(i) directly from \cite[Theorem~4.12(2)]{Xu21}. Given a $\Qq$-complement $D^*\sim_{\Qq}-K_X$ having $P$ as its unique log canonical place and satisfying $A_X(P)<T_{-K_X}(P)$, pick an effective $\Qq$-divisor $D'\sim_{\Qq}-K_X$ with $\ord_P(D')>A_X(P)$ and rescale it to $D'':=\frac{A_X(P)}{\ord_P(D')}D'\sim_{\Qq} s(-K_X)$ with $0<s<1$. On a common log resolution, every log discrepancy of $(X,D^*)$ other than $P$ is strictly positive, so for $0<\varepsilon\ll 1$ the convex combination $\Delta:=(1-\varepsilon)D^*+\varepsilon D''\sim_{\Qq}(1-\varepsilon(1-s))(-K_X)$ remains log canonical with $P$ as its unique log canonical place and coefficient $t=1-\varepsilon(1-s)<1$.
\end{rem}

\begin{thm}[{\cite[Theorem~2.10]{LZ25}, \cite[Theorem~1.3]{XZ21}, \cite[Theorem~1.3(1)]{LX19}, \cite[Theorem~1.2(2)]{LZ22}}]\label{thm:local-vol}
Let $X$ be a $\Qq$-Fano threefold of volume $V=(-K_X)^3$, and let $x\in X$ be a closed point.
\begin{enumerate}[(i)]
\item If $X$ is K-semistable, then the local normalized volume satisfies $\widehat{\vol}(x,X)\geq\left(\frac{3}{4}\right)^3 V$.
\item If $\pi\colon(\widetilde{X},\tilde x)\to(X,x)$ is a finite Galois morphism of klt germs that is \'etale in codimension~$1$, then $\widehat{\vol}(\tilde x,\widetilde{X})=\deg(\pi)\,\widehat{\vol}(x,X)$.
\item If $(\widetilde{X},\tilde x)$ is a singular three-dimensional klt germ, then $\widehat{\vol}(\tilde x,\widetilde{X})\leq 16$.
\item If $\pi\colon\widehat{X}\to X$ is a finite Galois quasi-\'etale morphism between $\Qq$-Fano varieties, then $X$ is K-polystable if and only if $\widehat{X}$ is K-polystable.
\end{enumerate}
\end{thm}

\begin{thm}[{\cite[Theorems~4.2 and~4.3]{LZ25}, \cite[Theorem~3.1]{KLPZ26}}]\label{thm:vol20}
Let $X$ be a $\Qq$-Gorenstein smoothable K-semistable \textup{(}weak\textup{)} $\Qq$-Fano threefold with $(-K_X)^3\geq 20$. Then the following hold.
\begin{enumerate}[(i)]
\item $X$ is Gorenstein canonical, and a general member $S\in|-K_X|$ is a K3 surface with at worst Du Val singularities.
\item If $D$ is a $\Qq$-Cartier Weil divisor on $X$ that deforms to a $\Qq$-Cartier Weil divisor on a $\Qq$-Gorenstein smoothing of $X$, then $D$ is Cartier.
\item If $-K_X$ is ample and $(-K_X)^3=20$, then $-K_X$ is very ample.
\end{enumerate}
\end{thm}

\subsection{Specialization of Picard groups}

We will frequently use the following specialization lemma for weak Fano families.

\begin{lem}\label{lem:pic-specialization}
\begin{enumerate}[(i)]
\item Every small projective birational morphism $h\colon V\to X$ from a normal variety $V$ to a $\Qq$-factorial normal variety $X$ is an isomorphism.
\item Let $\pi\colon\Xx\to T$ be a projective $\Qq$-Gorenstein family of weak Fano varieties over a smooth pointed curve $(T,0)$, with smooth geometric generic fibre $X_{\bar\eta}$ and central fibre $X$. After an \'etale localization, any finite collection of line bundles on $X$ extends to $\Xx$. Over a fixed strict henselian local base, extension and restriction induce an injection $\Pic(X)\hookrightarrow\Pic(X_{\bar\eta})$. If $\Pic(X_{\bar\eta})\cong\ZZ^r$, then $\Pic(X)$ is free and maps isomorphically to $N^1(X)$, with $\rho(X)\leq r$.
\end{enumerate}
\end{lem}

\begin{proof}
(i) Choose an $h$-ample Cartier divisor $D$ on $V$. Since $X$ is $\Qq$-factorial, $m\,h_*D$ is Cartier for some integer $m\geq 1$. Because $h$ is small and $V$ is normal, the Cartier divisors $mD$ and $h^*(m\,h_*D)$ agree in codimension~$1$ and are therefore equal. Hence $D$ has degree $0$ on every curve contracted by $h$, contradicting $h$-ampleness unless $h$ is quasi-finite. By Zariski's main theorem, a finite birational morphism between normal varieties is an isomorphism.

(ii) The extension statement is \cite[Lemma~2.9]{KLPZ26}, using $H^1(X,\Oo_X)=H^2(X,\Oo_X)=0$ by Kawamata--Viehweg vanishing. For uniqueness over the local base, the difference of two extensions is trivial on $X$; since $H^1(X,\Oo_X)=0$, cohomology and base change lift the section $1$ after shrinking, and the lift is nowhere vanishing near $X$ by properness. Choosing a common pointed \'etale neighbourhood for any finite collection is therefore compatible with tensor products, defining the claimed homomorphism once a geometric generic point is fixed.

If an extension becomes trivial on $X_{\bar\eta}$, it is already trivial on the generic fibre by flat base change applied to global sections of the bundle and its inverse. The total space over the local base is normal by flatness and geometric normality of the fibres, so a generic trivializing section has vertical divisor, necessarily a multiple of the irreducible principal central fibre. Dividing by the corresponding power of a uniformizer shows that the original bundle on $X$ is trivial, proving injectivity. Finally, if $\Pic(X_{\bar\eta})\cong\ZZ^r$, then its subgroup $\Pic(X)$ is free of rank at most~$r$. Any numerically trivial line bundle $M$ on $X$ has $\chi(X,M)=\chi(X,\Oo_X)=1$ (by Riemann--Roch on a resolution and rational singularities) and vanishing higher cohomology (by Kawamata--Viehweg vanishing since $M-K_X$ is nef and big). The resulting nonzero global section has zero divisor of degree $0$ against an ample class, hence trivializes $M$.
\end{proof}

\subsection{Two filtrations and a residual order}

We recall an elementary fact about pairs of finite filtrations, following \cite[Lemma~3.1]{AZ22}. A basis of a finite-dimensional vector space $V$ is \emph{adapted} to a filtration if every filtration subspace is spanned by a subset of the basis. For a finite decreasing filtration $V=F^0\supseteq F^1\supseteq\cdots$ terminating at $0$, we have
\begin{equation}\label{eq:filt-la}
w(F):=\sum_{i\geq 1}\dim F^i=\sum_{i\geq 0}i\dim\gr_F^i V=\max_{\mathcal B}\sum_{s\in\mathcal B}\ord_F(s),
\end{equation}
since at most $\dim F^i$ elements of any basis lie in $F^i$, and an adapted basis achieves equality at every step.

If $G^\bullet$ is a second finite decreasing filtration on $V$, it induces on each graded piece $E_i:=F^i/F^{i+1}$ the filtration $G_i^\ell:=\operatorname{im}(F^i\cap G^\ell\to E_i)$. Choosing a basis of $E_i$ adapted to $G_i^\bullet$ and lifting each vector of order $\ell$ to $F^i\cap G^\ell$ produces a basis of $V$ adapted to $F$ by descending induction on $i$. For each $\ell$, the lifts of order at least $\ell$ lie in $G^\ell$ and their number is
\begin{equation}\label{eq:two-flags}
\sum_i\dim G_i^\ell=\sum_i\bigl(\dim(F^i\cap G^\ell)-\dim(F^{i+1}\cap G^\ell)\bigr)=\dim G^\ell,
\end{equation}
so the basis is simultaneously adapted to $G$. Although a third filtration on $E_i$ need not be split by this basis, we only require the dimensions of the third filtration, which allows us to give a direct proof of the following estimate.

\begin{lem}[Two-filtration estimate by inversion of adjunction]\label{lem:two-filtration}
Let $X$ be a $\Qq$-Fano threefold and let $\mu\colon W\to X$ be a projective birational morphism from a normal variety $W$. Let $S\subset W$ be a prime Cartier divisor and let $C\subset S$ be an integral curve such that $W$ and $S$ are smooth at the generic point $\eta_C$ of $C$. Let $\nu=\ord_P$ be a divisorial valuation over $X$ with centre $C$ on $W$, and set $a:=A_X(\nu)$ and $b:=\nu(S)$.

For sufficiently divisible integers $m>0$, put $L_m:=\mu^*(-mK_X)$, $V_m:=H^0(W,L_m)$, and $N_m:=\dim V_m$. Filter $V_m$ by $F^i:=H^0(W,L_m-iS)$, and set
\[
E_i:=\gr_S^i V_m=\operatorname{im}\bigl(H^0(W,L_m-iS)\longrightarrow H^0(S,(L_m-iS)|_S)\bigr).
\]
Let $C_i^r\subset E_i$ be the subspace of leading restrictions vanishing to order at least $r$ along $C$, measured in the discrete valuation ring $\Oo_{S,\eta_C}$, and define
\begin{equation}\label{eq:UC-def}
U_C:=\limsup_m\frac{1}{mN_m}\sum_{i\geq 0}\sum_{r\geq 1}\dim C_i^r=\limsup_m\frac{1}{mN_m}\sum_{i\geq 0}\sum_{r\geq 1}r\dim\gr_C^r E_i,
\end{equation}
where the limits run over the sufficiently divisible multiples $m$. Whenever $U_C<\infty$, the following bounds hold.
\begin{enumerate}[(i)]
\item If $\mu$ is crepant near $\eta_C$, then $a>b>0$ and
\[
S_X(\nu)\leq b\,S_X(S)+(a-b)\,U_C.
\]
\item If $\mu$ factors as $W\xrightarrow{\sigma} W_0\to X$, where $W_0\to X$ is crepant near $\sigma(\eta_C)$ and $\sigma$ is the blow-up of a smooth curve in $(W_0)_{\mathrm{reg}}$ with exceptional divisor $S$, then $a>2b>0$ and
\[
S_X(\nu)\leq b\,S_X(S)+(a-2b)\,U_C.
\]
\end{enumerate}
\end{lem}

\begin{proof}
The pair $(W,S)$ is plt near $\eta_C$. Since $\Center_W(\nu)=C\subsetneq S$, we have $c:=A_{W,S}(\nu)=A_W(\nu)-b>0$. In case~(i) we have $A_W(\nu)=a$ and hence $c=a-b$; in case~(ii) the discrepancy formula $K_W=\sigma^*K_{W_0}+S$ gives $A_W(\nu)=a-b$ and therefore $c=a-2b$.

For any $s\in F^i\setminus F^{i+1}$, put $D':=\Div(s)-iS$ and let $j:=\ord_C(D'|_S)$ be the order of its nonzero image in $E_i$. If $j=0$, then $D'$ misses $\eta_C$. If $j>0$, then $(D'|_S)/j$ coincides with the reduced curve $C$ near $\eta_C$, so the restricted pair $(S,(D'|_S)/j)$ is log canonical at $\eta_C$. By inversion of adjunction \cite{Kaw07}, the pair $(W,S+D'/j)$ is log canonical at $\eta_C$, which implies $\nu(D')\leq jc$. In either case,
\begin{equation}\label{eq:one-section}
\nu(\Div(s))\leq ib+jc.
\end{equation}

Let $G^\ell$ denote the $\nu$-filtration on $V_m$. We can sum \eqref{eq:one-section} directly without choosing a common basis: any nonzero element of $G_i^\ell$ admits a lift of $S$-order exactly $i$ and $\nu$-order at least $\ell$, so \eqref{eq:one-section} implies
\[
G_i^\ell\subseteq C_i^{\max\{0,\lceil(\ell-ib)/c\rceil\}}.
\]
All filtrations here terminate at $0$ because $V_m$ is finite-dimensional and every nonzero section has finite order. Applying \eqref{eq:two-flags} and counting the positive integers $\ell\geq 1$ satisfying $\ell\leq ib+rc$, we obtain
\begin{align}
mN_m S_m(-K_X;\nu)
&=\sum_{i\geq 0}\sum_{\ell\geq 1}\dim G_i^\ell \notag\\
&\leq\sum_{i,r\geq 0}\lfloor ib+rc\rfloor\dim\gr_C^r E_i \notag\\
&\leq b\,mN_m S_m(-K_X;\ord_S)+c\sum_{i\geq 0}\sum_{r\geq 1}\dim C_i^r. \label{eq:finite-flag}
\end{align}
Since $H^0(W,L_m)=H^0(X,-mK_X)$ by normality and the projection formula, dividing \eqref{eq:finite-flag} by $mN_m$ and passing to the limit via \eqref{eq:UC-def} and \cite[Lemma~3.5 and Corollary~3.6]{BJ20} yields both assertions.
\end{proof}

We will apply Lemma~\ref{lem:two-filtration}(i) to the exceptional ruled surface in Proposition~\ref{prop:double-tc-kps} and to two surfaces pulled back from lines in Proposition~\ref{prop:emb-curves}, while the third curve in Proposition~\ref{prop:emb-curves} requires the blow-up in Lemma~\ref{lem:two-filtration}(ii) (with its exceptional valuation computed separately).

\subsection{The inverse image of a reduced centre}

We conclude this section with a short criterion identifying the scheme-theoretic inverse image of a reduced centre and recognizing a blow-up.

\begin{lem}\label{lem:reduced-centre}
Let $g\colon Y\to X$ be a projective birational morphism between normal varieties, let $F\subset Y$ be a reduced effective Cartier divisor, and set $B:=g(F)_{\mathrm{red}}$. If $\Oo_Y(-F)$ is generated over $X$, then
\[
\Ii_B\Oo_Y=\Oo_Y(-F)\qquad\text{and}\qquad Y\times_X B=F.
\]
In particular, the generation hypothesis holds whenever $g^*M-F$ is globally generated for some line bundle $M$ on $X$. If in addition $-F$ is $g$-ample and $\Bl_B X$ is normal, then $g$ is isomorphic to $\Bl_B X\to X$.
\end{lem}

\begin{proof}
Since $g_*\Oo_Y=\Oo_X$, the sheaf $g_*\Oo_Y(-F)$ consists of regular functions on $X$ whose pullbacks vanish along $F$; because $F$ and $B$ are reduced, this identifies $g_*\Oo_Y(-F)$ with $\Ii_B$. The natural evaluation map $g^*g_*\Oo_Y(-F)\to\Oo_Y(-F)$ has image $\Ii_B\Oo_Y$, so relative generation of $\Oo_Y(-F)$ yields $\Ii_B\Oo_Y=\Oo_Y(-F)$ and hence $Y\times_X B=F$. Twisting by a pullback preserves relative generation by the projection formula. Finally, the universal property of blowing up induces a projective birational morphism $Y\to\Bl_B X$ pulling back the tautological line bundle to $\Oo_Y(-F)$. Relative ampleness of $-F$ rules out any contracted curve, so this morphism is finite and therefore an isomorphism when $\Bl_B X$ is normal.
\end{proof}

\section{A K-stable rank-one counterexample}\label{sec:counterexample}

In this section we prove Theorem~\ref{thm:examples}(i) independently of Sections~\ref{sec:blowup}--\ref{sec:rigidity}.

\subsection{Construction and anticanonical contraction}

On the Segre quadric $Q=\Pp^1_u\times\Pp^1_v\subset\Pp^3$, set
\begin{equation}\label{eq:C-def}
f_\pm(s,t):=s^4\pm s^2t^2+t^4,\qquad
C:=\{u_0^2f_+(v_0,v_1)+u_1^2f_-(v_0,v_1)=0\}\subset Q.
\end{equation}
Both $f_+$ and $f_-$ are square-free (neither vanishes at $[1:0]$, and $f_\pm(s,1)=s^4\pm s^2+1$ have simple roots at primitive $3$rd/$6$th and $12$th roots of unity) and have disjoint zero loci. Solving for $(u_0/u_1)^2=-f_-(v)/f_+(v)$ (and passing to the reciprocal coordinate at its poles) shows that the second projection $C\to\Pp^1_v$ is a double cover branched over eight simple points. Hence $C$ is smooth and connected, of bidegree $(2,4)$ on $Q$, degree $6$ in $\Pp^3$, and genus~$3$.

\begin{prop}\label{prop:ex1-geom}
Let $p\colon Y=\Bl_C\Pp^3\to\Pp^3$ be the blow-up of $C$ with exceptional divisor $E$, set $H:=p^*\Oo_{\Pp^3}(1)$, and let $F$ be the strict transform of $Q$. Then the following hold.
\begin{enumerate}[(i)]
\item $F\cong Q$, $F\sim 2H-E$, $-K_Y\sim 4H-E=2H+F$, $F|_F\sim(0,-2)$, and $(-K_Y)|_F\sim(2,0)$.
\item $|-K_Y|$ is base-point-free and birational, and its anticanonical contraction $g\colon Y\to X=\Amod{Y}$ contracts precisely the fibres of the first projection $F\to\Pp^1_u$ to a curve $B=g(F)$ that maps isomorphically onto a smooth conic in the anticanonical image. Moreover, $Y\times_X B=F$ as schemes.
\item $X$ is a $\Qq$-factorial Gorenstein canonical Fano threefold of volume $(-K_X)^3=20$ with $\Sing(X)=B$, $g$ is crepant, and
\[
\Cl(X)=\ZZ\bar H\qquad (\bar H:=g_*H),\qquad -K_X\sim 2\bar H,\qquad \Pic(X)=\ZZ[-K_X].
\]
\item $\rho(X)=1$, and $X$ admits no birational morphism to $\Pp^3$.
\end{enumerate}
\end{prop}

\begin{proof}
(i) Since $C$ is an effective Cartier divisor on the smooth surface $Q$, its strict transform $F=\Bl_C Q$ is isomorphic to $Q$. The linear equivalences $F\sim 2H-E$ and $-K_Y\sim 4H-E=2H+F$ are immediate, and from $H|_F=(1,1)$ and $E|_F=C=(2,4)$ we obtain $F|_F=(0,-2)$ and $(-K_Y)|_F=(2,0)$. In particular, $H^3=1$, $H^2F=2$, $HF^2=-2$, and $F^3=0$, which yield
\begin{equation}\label{eq:ex1-ints}
(-K_Y)^3=20,\qquad (-K_Y)^2F=0,\qquad (-K_Y)F^2=-4.
\end{equation}

(ii) Since $p$ is the blow-up of a smooth curve in $\Pp^3$, we have $R^ip_*\Oo_Y=0$ for $i>0$, and therefore $H^1(Y,2H)=H^1(\Pp^3,\Oo_{\Pp^3}(2))=0$. Consequently, the short exact sequence
\[
0\longrightarrow\Oo_Y(2H)\longrightarrow\Oo_Y(-K_Y)\longrightarrow\Oo_F(2,0)\longrightarrow 0
\]
remains exact on global sections. Thus $|-K_Y|$ is globally generated on $F$ by $|\Oo_F(2,0)|$ and off $F$ by $F+|2H|$, and the latter subsystem also establishes birationality on $Y\setminus(F\cup E)$. For any irreducible curve $\Gamma\not\subset F$, if $H\cdot\Gamma>0$ then $(-K_Y)\cdot\Gamma=(2H+F)\cdot\Gamma\geq 2H\cdot\Gamma>0$, whereas if $H\cdot\Gamma=0$ then $\Gamma$ is a fibre of $E\to C$ and $(-K_Y)\cdot\Gamma=-E\cdot\Gamma=1$. On $F$, we have $(-K_Y)\cdot\Gamma=0$ if and only if $\Gamma$ is a fibre of the first projection $F\to\Pp^1_u$.

Let $Y\xrightarrow{g}X\xrightarrow{\psi}\phi_{|-K_Y|}(Y)$ be the Stein factorization of $\phi_{|-K_Y|}$. Then $X=\Amod{Y}$ is normal, $\psi$ is finite, and $-K_Y=g^*M$ for the ample Cartier divisor $M:=\psi^*\Oo(1)$. Because $\psi$ is finite, $g$ contracts the same curves as $\phi_{|-K_Y|}$. Every point of a positive-dimensional irreducible component of a fibre lies on a projective curve in that component, so the intersection calculation above shows that every positive-dimensional fibre component is contained in $F$. On $F$, since restriction on global sections is surjective, $\phi_{|-K_Y|}|_F$ is the first projection followed by the quadratic Veronese embedding; in particular, no fibre contains two distinct rulings. Thus $g|_F$ factors through the first projection to give a morphism $\Pp^1_u\to X$ whose composition with $\psi$ is a closed immersion. Because the target of $\psi$ is separated, $\Pp^1_u\to X$ is itself a closed immersion, and its image $B:=g(F)$ is a smooth conic with respect to~$M$.

Every fibre of $g$ over $B$ therefore has a single ruling as its entire positive-dimensional part; any additional isolated point would disconnect the fibre, contradicting connectedness of the fibres of $g$. Hence $g^{-1}(B)_{\mathrm{red}}=F$, and $g$ restricts away from $B$ to a proper, quasi-finite, birational morphism onto a normal variety, hence an isomorphism. Moreover, $F$ is reduced and $g^*M-F\sim 2H$ is globally generated, so Lemma~\ref{lem:reduced-centre} gives $Y\times_X B=F$ as schemes; in particular, every scheme-theoretic fibre over $B$ is the corresponding reduced ruling.

(iii) Pushing forward $-K_Y\sim g^*M$ gives $-K_X\sim M$, so $K_X$ is Cartier. The difference $K_Y-g^*K_X$ is linearly trivial and supported on $F$; intersecting with a contracted ruling $\ell$ (for which $F\cdot\ell=-2$) forces $K_Y=g^*K_X$. Hence $g$ is crepant, $X$ is canonical, and $A_X(F)=1$. In particular, $X$ is Cohen--Macaulay and therefore Gorenstein. Because $X\setminus B$ is smooth (and hence terminal), the centre of the discrepancy-zero divisor $F$ must lie in $\Sing(X)$, so $\Sing(X)=B$ set-theoretically.

For the class group, excision of $F$ gives
\[
\Cl(X)=\Pic(Y)/\ZZ[F]=(\ZZ H\oplus\ZZ E)/\ZZ(2H-E)=\ZZ\bar H,
\]
with $-K_X=g_*(4H-E)=2\bar H$. Thus $X$ is $\Qq$-factorial and $\rho(X)=1$. Since $\bar H^3=\frac{1}{8}(-K_X)^3=\frac{5}{2}\notin\ZZ$, the divisor $\bar H$ is not Cartier and $\Pic(X)=\ZZ[-K_X]$.

(iv) If $\phi\colon X\to\Pp^3$ were a birational morphism, then $\phi^*\Oo_{\Pp^3}(1)$ would be a nonzero nef and big Cartier divisor, hence ample because $\rho(X)=1$. Then $\phi$ would be finite and birational onto $\Pp^3$, hence an isomorphism by Zariski's main theorem, contradicting $(-K_X)^3=20\neq 64$.
\end{proof}

\subsection{A Gorenstein smoothing in family~$\fmm$}

\begin{prop}\label{prop:ex1-smooth}
The Fano threefold $X$ of Proposition~\ref{prop:ex1-geom} admits a Gorenstein smoothing $\pi_\Xx\colon\Xx\to T$ over a smooth pointed curve $(T,0)$ whose fibres $X_t$ \textup{(}$t\neq 0$\textup{)} are smooth Fano threefolds in Mori--Mukai family~$\fmm$, together with a projective small resolution $f\colon\Yy\to\Xx$ whose central restriction is $g\colon Y\to X$.
\end{prop}

\begin{proof}
The normal bundle exact sequence for $C\subset Q\subset\Pp^3$ is
\[
0\longrightarrow\Oo_C(2,4)\longrightarrow N_{C/\Pp^3}\longrightarrow\Oo_C(2,2)\longrightarrow 0.
\]
The outer line bundles have degrees $16$ and $12$, both exceeding $2g(C)-2=4$, so $H^1(C,N_{C/\Pp^3})=0$ and Riemann--Roch gives $h^0(C,N_{C/\Pp^3})=(16+1-3)+(12+1-3)=24$. Hence the Hilbert scheme $\operatorname{Hilb}_{6n-2}(\Pp^3)$ is smooth of dimension $24$ at $[C]$.

From $0\to\Oo_{\Pp^3}\to\Ii_C(2)\to\Oo_Q(0,-2)\to 0$ we see that $Q$ is the unique quadric containing $C$. Choose a smooth irreducible open neighbourhood $\mathcal{U}$ of $[C]$ in $\operatorname{Hilb}_{6n-2}(\Pp^3)$ parametrizing smooth connected curves, and consider the incidence locus
\[
\mathcal{D}:=\{([C'],[q'])\in\mathcal{U}\times\Pp^9\mid q'|_{C'}=0\}.
\]
Since $h^1(C',\Oo_{C'}(2))=0$ and $h^0(C',\Oo_{C'}(2))=10$ for every $[C']\in\mathcal{U}$, pushing forward along the universal curve represents the restriction of the tautological quadric as a section of a vector bundle, so $\mathcal{D}$ is closed and its projection to $\mathcal{U}$ is proper. Because $[C]$ does not lie in the closed image of the part of $\mathcal{D}$ over the discriminant of singular quadrics, we may shrink $\mathcal{U}$ to avoid that locus. On any smooth quadric $Q'$, the degree and genus equations $a+b=6$ and $(a-1)(b-1)=3$ force $(a,b)\in\{(2,4),(4,2)\}$, each complete linear system having dimension $3\cdot 5-1=14$. Thus the image of $\mathcal{D}$ in $\mathcal{U}$ has dimension at most $9+14=23<24$. Choosing a smooth pointed curve $(T,0)$ in $\mathcal{U}$ through $[C]$ whose tangent direction leaves the tangent cone of this image, and shrinking $T$ around~$0$, we obtain a family of smooth curves $C_t$ with $H^0(\Pp^3,\Ii_{C_t}(2))=0$ for all $t\neq 0$.

For each $t\neq 0$, the ideal sheaf $\Ii_{C_t}$ is $3$-regular: indeed, $H^1(C_t,\Oo_{C_t}(1))=0$ and $h^0(C_t,\Oo_{C_t}(2))=10=h^0(\Pp^3,\Oo_{\Pp^3}(2))$ by Riemann--Roch, so the absence of quadrics containing $C_t$ yields $H^1(\Pp^3,\Ii_{C_t}(2))=0$, while $H^2(\Pp^3,\Ii_{C_t}(1))=H^3(\Pp^3,\Ii_{C_t})=0$ are immediate. Therefore the saturated ideal of $C_t$ is generated by four cubics. Together with linear normality ($h^0(C_t,\Oo_{C_t}(1))=4$), connectedness, and negative-degree vanishing, this gives $H^1(\Pp^3,\Ii_{C_t}(n))=0$ for all $n\in\ZZ$, so $C_t$ is arithmetically Cohen--Macaulay. By the Hilbert--Burch theorem \cite[Theorem~20.15]{Eis95}, $\Ii_{C_t}$ is resolved by a $4\times 3$ matrix of linear forms whose shifts are fixed by the Hilbert polynomial.

Locally along $C_t$, the ideal is generated by a regular sequence $(f,g)$, hence is of linear type: the kernel of $R[U,V]\to R[ft,gt]$ is generated by $gU-fV$ (as is seen by reducing a homogeneous relation modulo $f$, subtracting a multiple of $gU-fV$, cancelling $U$, and inducting; see also \cite[Tag~\stackstag{052P}]{Stacks}). Consequently, the three bilinear syzygies cut out the blow-up $\Bl_{C_t}\Pp^3$ inside $\Pp^3\times\Pp^3$ as a smooth complete intersection of type $(1,1)^3$, which belongs to Mori--Mukai family~$\fmm$ \cite{MM81,CLMP24}.

Let $\mathcal{C}\subset\Pp^3\times T$ be the pullback of the universal curve. We record the following local argument in a form that also applies later when the central fibre is a nonreduced locally complete intersection. At any point of the central curve, let $R$ be the regular local ring of $\Pp^3\times T$, let $I\subset R$ be the ideal of $\mathcal{C}$, and let $t$ be a uniformizer at~$0$. Flatness of $R/I$ over $T$ gives $I/tI\hookrightarrow R/tR$. Lifting a regular sequence of length~$2$ generating the fibre ideal to elements $f,g\in I$, Nakayama's lemma gives $I=(f,g)$, and $t,f,g$ is a regular sequence by reduction modulo~$t$. Permuting this regular sequence shows that $(f,g)$ is regular in $R$, so each $I^k/I^{k+1}\cong\Sym^k_{R/I}(I/I^2)$ is free over $R/I$ \cite[Tags~\stackstag{062Z}, \stackstag{0638}]{Stacks}. By induction on $k$, every $R/I^k$ is flat over $T$ and $I^k/tI^k=(I_0)^k$ inside $R/tR$. This establishes base change for the Rees algebra and hence for the blow-up, which is flat over $T$ because its affine Rees charts are torsion-free over~$T$.

In the present setting $\mathcal{C}$ is smooth over $T$, so the blow-up $\pi_\Yy\colon\Yy=\Bl_{\mathcal{C}}(\Pp^3\times T)\to T$ is smooth with fibres $Y_t=\Bl_{C_t}\Pp^3$ and $Y_0=Y$. Every fibre has base-point-free, nef, and big anticanonical divisor, so Kawamata--Viehweg vanishing gives $H^i(\Yy_t,-mK_{\Yy_t})=0$ for all $i>0$ and $m\geq 0$. By cohomology and base change, all direct images $(\pi_\Yy)_*\Oo_\Yy(-mK_{\Yy/T})$ are locally free and commute with base change, and evaluation in degree~$1$ is surjective fibrewise and hence on $\Yy$. Relative semiampleness implies finite generation, so
\[
\Xx:=\Proj_T\bigoplus_{m\geq 0}(\pi_\Yy)_*\Oo_\Yy(-mK_{\Yy/T})
\]
is projective and flat over $T$ (each degree-$0$ homogeneous localization being torsion-free over the smooth curve $T$), with fibres $X_t=Y_t$ for $t\neq 0$ and $\Xx_0=\Amod{Y}=X$. Because every fibre of $\pi_\Xx\colon\Xx\to T$ is Gorenstein and $T$ is smooth, $\Xx$ is Gorenstein, making $\pi_\Xx$ a Gorenstein smoothing of $X$. The induced morphism $f\colon\Yy\to\Xx$ is an isomorphism over $T\setminus\{0\}$ and contracts only the surface $F\subset Y$ of codimension~$2$ in the fourfold $\Yy$, so $f$ is small.
\end{proof}

\subsection{K-stability of the limit $X$}

Consider the finite group $G\subset\PGL_4$ generated on $Q=\Pp^1_u\times\Pp^1_v$ by the four automorphisms
\begin{equation}\label{eq:G-ex1}
\begin{aligned}
a&\colon(u,v)\longmapsto([-u_0:u_1],v),&
b&\colon(u,v)\longmapsto(u,[-v_0:v_1]),\\
c&\colon(u,v)\longmapsto(u,[v_1:v_0]),&
d&\colon(u,v)\longmapsto([u_1:u_0],[iv_0:v_1]),
\end{aligned}
\end{equation}
where $i^2=-1$. Each generator acts linearly on $\Pp^3=\Pp(U\otimes V)$ via the Segre embedding and preserves the defining equation \eqref{eq:C-def} of $C$ (since $d$ exchanges $f_+$ and $f_-$). Thus $G$ lifts to $Y$ and descends to $X$. In $\PGL_4$, the elements $a,b,c$ generate an elementary abelian subgroup $(\ZZ/2\ZZ)^3$ of order~$8$ (the lifts of $b$ and $c$ anticommute in $\mathrm{GL}_4$, hence commute in $\PGL_4$). Moreover, projectively we have $d^2=b$, $dad^{-1}=a$, $dbd^{-1}=b$, and $dcd^{-1}=bc$. Since $d$ exchanges the two $u$-coordinates while no element of $\langle a,b,c\rangle$ does, this subgroup has index~$2$, so $|G|=16$.

\begin{lem}\label{lem:ex1-no-inv}
No closed point and no integral rational curve on $Y$ is $G$-invariant.
\end{lem}

\begin{proof}
We first show that $\Pp^3=\Pp(U\otimes V)$ contains no proper nonempty $G$-invariant projective linear subspace. Let $W\subset U\otimes V$ be a subspace stable under lifts $\tilde a,\tilde b,\tilde c,\tilde d\in\mathrm{GL}(U\otimes V)$. Since $\tilde a$ is diagonal with eigenvalues $-1,-1,1,1$, the subspace $W$ decomposes into its intersections with the two $2$-dimensional eigenspaces of $\tilde a$. On each summand, $\tilde b$ and $\tilde c$ act as $\operatorname{diag}(-1,1)$ and coordinate exchange, which share no eigenline; hence each intersection has dimension $0$ or~$2$. Because $\tilde d$ exchanges the two eigenspaces of $\tilde a$, either $W=0$ or $W=U\otimes V$. (By duality, the same holds under the quotient convention for $\Pp^3$.)

Next, suppose $\Gamma\subset\Pp^3$ is a $G$-invariant integral rational curve. Its linear span is a nonempty $G$-invariant linear subspace, hence all of $\Pp^3$. Any $h\in G$ fixing $\Gamma$ pointwise acts by scalars on its span (as $\Gamma$ is irreducible and the fixed locus of $h$ is a union of projective eigenspaces), so $h=1$ in $\PGL_4$. Thus $G$ acts faithfully on the normalization $\widetilde{\Gamma}\cong\Pp^1$, embedding $(\ZZ/2\ZZ)^3$ into $\PGL_2$. However, any elementary abelian $2$-subgroup $K\subset\PGL_2$ containing $z\mapsto -z$ lies in its normalizer $\{z\mapsto\lambda z\}\cup\{z\mapsto\lambda/z\}$, and $K$ meets the scaling subgroup in at most $\{z\mapsto\pm z\}$. Thus each coset contains at most two elements of $K$, forcing $|K|\leq 4$, a contradiction.

Finally, if $Z_0\subset Y$ were a $G$-invariant closed point or integral rational curve, then $p(Z_0)\subset\Pp^3$ would be a $G$-invariant closed point or integral rational curve, which we have just excluded.
\end{proof}

\begin{prop}\label{prop:ex1-kstable}
The Fano threefold $X$ of Proposition~\ref{prop:ex1-geom} is K-stable.
\end{prop}

\begin{proof}
We first establish K-polystability. Since $G$ is finite and hence reductive, if $X$ were not K-polystable, then Theorem~\ref{thm:val-crit} would produce a $G$-invariant special prime divisor $P$ over $X$ with $\beta_X(P)\leq 0$. By Theorem~\ref{thm:special-nadel}(i) (see also Remark~\ref{rem:special-from-complement}), there exists an effective $\Qq$-divisor $\Delta\sim_{\Qq} t(-K_X)$ with $0<t<1$ such that $(X,\Delta)$ is log canonical and $P$ is its unique log canonical place.

Set $\Delta_Y:=g^*\Delta\geq 0$. Since $g\colon Y\to X$ is crepant, we have
\[
K_Y+\Delta_Y=g^*(K_X+\Delta),\qquad -(K_Y+\Delta_Y)\sim_{\Qq}(1-t)(-K_Y),
\]
and $P$ is the unique log canonical place of $(Y,\Delta_Y)$. Let $W:=\Center_Y(P)$ with its reduced structure. On a log resolution $\mu\colon\widetilde{Y}\to Y$ extracting $P$, the coefficient of any prime divisor $E'$ on $\widetilde{Y}$ in $K_{\widetilde{Y}/Y}-\lfloor\mu^*\Delta_Y\rfloor$ equals $\lceil A_{Y,\Delta_Y}(E')-1\rceil$, which is $-1$ for $E'=P$ and nonnegative (and supported on $\Exc(\mu)$) for every $E'\neq P$. Therefore a regular function $f$ on an open subset $U\subset Y$ meeting $W$ lies in $\Jj(Y,\Delta_Y)(U)=\mu_*\Oo_{\widetilde{Y}}(K_{\widetilde{Y}/Y}-\lfloor\mu^*\Delta_Y\rfloor)(U)$ if and only if $\ord_P(f)\geq 1$, i.e., if and only if $f$ vanishes along $W\cap U$. Thus $\Jj(Y,\Delta_Y)=\Ii_W$.

Applying Nadel vanishing (Theorem~\ref{thm:special-nadel}(ii)) on the smooth threefold $Y$ with $L=-K_Y$ (so that $L-\Delta_Y\sim_{\Qq}(1-t)(-K_Y)$ is nef and big), we obtain $H^j(Y,\Ii_W)=0$ for all $j>0$. Since $H^j(Y,\Oo_Y)=0$ for $j>0$, the exact sequence $0\to\Ii_W\to\Oo_Y\to\Oo_W\to 0$ implies $H^1(W,\Oo_W)=0$. If $\dim W=1$, its normalization $\widetilde{W}$ also satisfies $H^1(\widetilde{W},\Oo_{\widetilde{W}})=0$, so $W$ is an integral rational curve. Because $P$ is $G$-invariant and $g$ is $G$-equivariant, $W=\Center_Y(P)$ is $G$-invariant (even though $\Delta$ need not be). Lemma~\ref{lem:ex1-no-inv} therefore rules out $\dim W\in\{0,1\}$, forcing $P$ to be a prime divisor on~$Y$.

We now compute $S_X(P)$ in the two remaining cases:
\begin{itemize}
\item If $P\neq F$, then $D:=g(P)$ is a prime divisor on $X$. By Proposition~\ref{prop:ex1-geom}(iii), $D\sim k\bar H\sim_{\Qq}\frac{k}{2}(-K_X)$ for an integer $k\geq 1$, whence
\[
S_X(P)=\int_0^{2/k}\left(1-\frac{kx}{2}\right)^3 dx=\frac{1}{2k}\leq\frac{1}{2}<1=A_X(P).
\]
\item If $P=F$, then for $0\leq x\leq 1$ the divisor $-K_Y-xF=(1-x)(-K_Y)+2xH$ is nef, so \eqref{eq:ex1-ints} yields $\vol_Y(-K_Y-xF)=20-12x^2$. For $1\leq x\leq 2$, writing $-K_Y-xF=(4-2x)H+(x-1)E$ and noting that positive multiples of the $p$-exceptional divisor $E$ contribute no sections over smooth $\Pp^3$, we get $\vol_Y(-K_Y-xF)=(4-2x)^3$ (for rational $x$, and hence for all $x\in[1,2]$ by continuity). For $x\geq 2$ the pushforward to $\Pp^3$ has nonpositive degree, so the volume vanishes. Integrating gives
\[
S_X(F)=\frac{1}{20}\left(\int_0^1(20-12x^2)\,dx+\int_1^2(4-2x)^3\,dx\right)=\frac{16+2}{20}=\frac{9}{10}<1=A_X(F).
\]
\end{itemize}
Both cases contradict $\beta_X(P)\leq 0$, proving that $X$ is K-polystable.

Finally, we show that $\Aut(X)$ is finite. Every $\sigma\in\Aut(X)$ preserves $-K_X=2\bar H$ in the torsion-free group $\Cl(X)=\ZZ\bar H$, and therefore fixes $\bar H$. Since $X\setminus B\cong Y\setminus F$ has complement of codimension~$2$ in the normal variety $X$, we have
\[
H^0(X,\Oo_X(\bar H))=H^0(Y\setminus F,\Oo_Y(H))=\bigcup_{j\geq 0}H^0(Y,\Oo_Y(H+jF))=H^0(Y,\Oo_Y(H)),
\]
where the last equality follows by induction on $j\geq 1$ because $(H+jF)|_F=(1,1-2j)$ has no nonzero global sections. On the smooth locus $X_{\mathrm{reg}}=Y\setminus F$, the rational map defined by $H^0(X,\Oo_X(\bar H))$ is $p|_{Y\setminus F}\colon Y\setminus F\to\Pp^3$, whose positive-dimensional fibres lie precisely over $C$ (the fibre over $x\in\Pp^3$ is $\bA^1$ for $x\in C$, empty for $x\in Q\setminus C$, and a single point for $x\notin Q$). By birationality of $p$, this induces an injective homomorphism $\Aut(X)\hookrightarrow\Aut(\Pp^3,C)$. Since $C$ is a smooth nondegenerate curve of genus~$3$, $\Aut(\Pp^3,C)\hookrightarrow\Aut(C)$ is finite. Thus $\Aut(X)$ is finite, and $X$ is K-stable.
\end{proof}

\subsection{Small and crepant modifications of $X$}

\begin{prop}\label{prop:ex1-models}
Let $X$ and $Y$ be as in Proposition~\ref{prop:ex1-geom}.
\begin{enumerate}[(i)]
\item Every normal projective crepant birational morphism $h\colon Y'\to X$ is isomorphic over $X$ either to $\mathrm{id}_X$ or to $g\colon Y\to X$.
\item Up to $\PGL_4$, the morphism $p\colon Y\to\Pp^3$ is the unique birational morphism from $Y$ to $\Pp^3$, and any one-dimensional closed subscheme $Z'\subset\Pp^3$ with $Y\cong\Bl_{Z'}\Pp^3$ via $p$ satisfies $\Supp(Z')=C$.
\item We have $H^0(\Pp^3,\Ii_C(3))=q\,H^0(\Pp^3,\Oo_{\Pp^3}(1))$, where $Q=V(q)$. In particular, every cubic vanishing on $C$ vanishes on the entire quadric $Q$.
\end{enumerate}
\end{prop}

\begin{proof}
(i) Because $Y$ is smooth and $g\colon Y\to X$ is crepant with unique exceptional divisor $F$, the valuation $\ord_F$ is the unique exceptional valuation over $X$ of discrepancy~$0$. Let $h\colon Y'\to X$ be any normal projective crepant birational morphism. If $h$ extracts no divisor, then $h$ is small and hence an isomorphism by Lemma~\ref{lem:pic-specialization}(i), since $X$ is $\Qq$-factorial. Otherwise, $h$ extracts precisely the prime divisor $F'$ corresponding to $\ord_F$. Choose an $h$-ample Cartier divisor $D'$ on $Y'$, and write $D'=h^*h_*D'+aF'$ with $a\in\Qq$ using $\Qq$-factoriality of $X$. By the negativity lemma, $a<0$, so $-F'$ is $\Qq$-Cartier and $h$-ample. On $Y$, the divisor $-F=2H-(-K_Y)$ is likewise $g$-ample because $p$ is finite on every ruling of $F$. For a sufficiently divisible integer $m>0$, normality of $Y,Y',X$ identifies both $h_*\Oo_{Y'}(-kmF')$ and $g_*\Oo_Y(-kmF)$ with the valuation ideal sheaf $\{s\in\Oo_X\mid\ord_F(s)\geq km\}$ for all $k\geq 0$. Taking $\Proj_X$ yields $Y'\cong Y$ over~$X$.

(ii) Since $\rho(Y)=2$ and the numerically independent nef classes $H$ and $-K_Y$ each contract curves, they span the two extremal rays of $\operatorname{Nef}(Y)$. Any birational morphism $p'\colon Y\to\Pp^3$ pulls back $\Oo_{\Pp^3}(1)$ to a big, nef, non-ample Cartier divisor (as $Y\not\cong\Pp^3$), which must lie on one of these two rays. Since the $(-K_Y)$-ray contracts $Y$ to $X\not\cong\Pp^3$, the morphism $p'$ contracts the same curves as $p$ and hence agrees with $p$ up to $\PGL_4$ by uniqueness of contractions with connected fibres. If $Y\cong\Bl_{Z'}\Pp^3$ via $p$ for a one-dimensional closed subscheme $Z'$, then $\Ii_{Z'}$ fails to be invertible at every point of $\Supp(Z')$ (which has codimension at least~$2$ in $\Pp^3$), forcing $\Supp(Z')=C$.

(iii) The exact sequence $0\to\Oo_{\Pp^3}(1)\xrightarrow{\cdot q}\Ii_C(3)\to\Oo_Q(1,-1)\to 0$ yields $H^0(\Pp^3,\Ii_C(3))=q\,H^0(\Pp^3,\Oo_{\Pp^3}(1))$, whose zero locus is $Q$. On $Y$, the residual linear system is $|3H-E|=F+|H|$.
\end{proof}

\begin{rem}\label{rem:quartic-k3}
Proposition~\ref{prop:ex1-models} highlights two subtle features of family~$\fmm$. First, although the fourfold total space $\Xx$ admits the small $\Qq$-factorialization $f\colon\Yy\to\Xx$, its restriction $g\colon Y\to X$ to the central fibre is divisorial, whereas every small $\Qq$-factorialization of the threefold $X$ itself is trivial. Second, a general quartic surface $S\subset\Pp^3$ containing $C$ is a \emph{smooth} K3 surface: from $0\to\Oo_{\Pp^3}(2)\xrightarrow{\cdot q}\Ii_C(4)\to\Oo_Q(2,0)\to 0$ we see that $\Ii_C(4)$ is globally generated, so $S$ is smooth off $C$ by Bertini's theorem and smooth along $C$ because a general global section of the globally generated rank-$2$ bundle $N_{C/\Pp^3}^\vee(4)$ is nowhere vanishing on the curve $C$. The residual curve $C_1:=Q\cap S-C$ has bidegree $(2,0)$ on $Q$, so $C_1=L_1+L_2$ is a union of two disjoint ruling lines of $Q$, with self-intersection $C_1^2=(-2)+(-2)=-4$ on $S$. In particular, the lower bound $C_1^2\geq -2$ for irreducible curves on K3 surfaces does not prevent a curve $C$ of degree $6$ and genus $3$ from lying on a smooth quadric.
\end{rem}

\section{Projection models and blow-up recovery}\label{sec:blowup}

From this section through Section~\ref{sec:rank1}, let $X$ be a K-semistable $\Qq$-Fano threefold admitting a $\Qq$-Gorenstein smoothing $\pi_\Xx\colon\Xx\to T$ over a smooth pointed curve $(T,0)$ to smooth members $X_t$ ($t\neq 0$) of Mori--Mukai family~$\fmm$.

Since the anticanonical volume is constant in a $\Qq$-Gorenstein smoothing, we have $(-K_X)^3=20$ by \eqref{eq:general-ints} below. By Theorem~\ref{thm:vol20}, $X$ is Gorenstein canonical and $-K_X$ is very ample, and $\Xx$ is Gorenstein near $X$ by flatness. Since $X$ has klt (hence rational) singularities, Kawamata--Viehweg vanishing gives $H^1(X,\Oo_X)=H^2(X,\Oo_X)=0$, and Lemma~\ref{lem:pic-specialization}(ii) yields $1\leq\rho(X)\leq 2$.

\subsection{Extending the projection classes to a small total-space model}

On a smooth fibre $X_t$ ($t\neq 0$), the two hyperplane pullbacks $H_t,L_t$ from the $(1,1)^3$ complete intersection realization in $\Pp^3\times\Pp^3$ generate $\Pic(X_t)\cong\ZZ^2$ by the Lefschetz hyperplane theorem and satisfy
\begin{equation}\label{eq:general-ints}
-K_{X_t}=H_t+L_t,\qquad H_t^3=L_t^3=1,\qquad H_t^2L_t=H_tL_t^2=3,\qquad (-K_{X_t})^3=20.
\end{equation}

\begin{prop}\label{prop:total-space}
After a finite base change and shrinking $T$ around~$0$ so that the two projections are marked over $T^\circ:=T\setminus\{0\}$, choose one projection class $H_t$ and let $\Hh_\Xx$ be the Zariski closure of a general effective representative on $\Xx$. Then there exists a projective small birational morphism $f\colon\Yy\to\Xx$ over $T$, isomorphic over $T^\circ$, with the following properties \textup{(}setting $Y:=f^*X$, $g:=f|_Y\colon Y\to X$, $\Hh:=f_*^{-1}\Hh_\Xx$, and $\Ll:=-K_{\Yy/T}-\Hh$\textup{)}.
\begin{enumerate}[(i)]
\item $(\Yy,Y)$ is plt, $Y$ is a normal irreducible reduced Gorenstein canonical weak Fano threefold, $g$ is crepant, and $X=\Amod{Y}$.
\item $\Hh$ is $f$-ample, and both $\Hh$ and $\Ll$ are Cartier near $Y$, with restrictions $H:=\Hh|_Y$ and $L:=\Ll|_Y$ satisfying $H+L=-K_Y$ and the triple intersection numbers \eqref{eq:general-ints}.
\item Over the local base $\Spec\Oo_{T,0}$, $\Yy$ is factorial with $\Cl(\Yy)=\Pic(\Yy)=\ZZ\Hh\oplus\ZZ\Ll\cong\Cl(\Xx)$, and $\Pic(Y)=\ZZ H\oplus\ZZ L$.
\item $\rho(X)=2$ if and only if $g$ is an isomorphism \textup{(}equivalently, $f$ is an isomorphism near $Y$\textup{)}.
\item Over $\Spec\Oo_{T,0}$, the only nontrivial projective small $\Qq$-factorializations of $\Xx$ are the relative ample models associated to $\Hh$ and $\Ll$.
\end{enumerate}
\end{prop}

\begin{proof}
Over the geometric generic point of $T$, the two projections and a general hyperplane in each target are defined by finitely many coefficients, hence descend after a finite extension of the function field. Normalizing $T$ in this extension, picking a closed point above~$0$, and shrinking yields a base where the two projections are marked over $T^\circ$; in particular, the chosen hyperplane has a horizontal Weil closure $\Hh_\Xx$ on $\Xx$. The base-changed total space $\Xx$ is normal (by flatness and normality of the geometric fibres) and Gorenstein near~$X$. By inversion of adjunction for a normal Cartier divisor with klt singularities \cite[Theorem~5.50]{KM98}, the pair $(\Xx,X)$ is plt, so $\Xx$ is klt.

Let $\theta\colon\widetilde{\Yy}\to\Xx$ be a projective small $\Qq$-factorialization \cite{BCHM10}. Then $\widetilde{\Yy}$ is klt and of Fano type over $\Xx$: indeed, $-K_{\widetilde{\Yy}}$ is relatively trivial and big by birationality, so a small perturbation via a relative Kodaira decomposition produces a klt boundary with relatively ample negative log canonical divisor. Following \cite[\S4.2]{LZ25}, we take $f\colon\Yy\to\Xx$ to be the relative ample model over $\Xx$ of the strict transform of $\Hh_\Xx$, which exists by the relative minimal model program for varieties of Fano type \cite{BCHM10}. Since every divisor on $\widetilde{\Yy}$ dominates a divisor on $\Xx$, no divisor is contracted over $\Xx$; hence $f\colon\Yy\to\Xx$ is small, $\Hh:=f_*^{-1}\Hh_\Xx$ is $\Qq$-Cartier and $f$-ample, and $f$ is an isomorphism over $T^\circ$ by Lemma~\ref{lem:pic-specialization}(i).

(i) The integral variety $\Yy$ dominates the smooth curve $T$ and is therefore flat over $T$. Because $f$ is small and crepant, $(\Yy,Y)$ is plt with $Y=f^*X=f_*^{-1}X$ irreducible and of generic multiplicity~$1$. Since $Y$ is Cartier in the klt (hence Cohen--Macaulay) fourfold $\Yy$, it is reduced. By plt adjunction, $Y$ is normal and klt. Moreover, $-K_Y=(-K_{\Yy/T})|_Y=g^*(-K_X)$ is Cartier, nef, and big, so $Y$ is a Gorenstein canonical weak Fano threefold, $g$ is crepant, and $X=\Amod{Y}$.

(ii) Along the smooth locus $Y_{\mathrm{reg}}$ (whose complement has codimension at least~$2$ in $Y$), the total space $\Yy$ is smooth because $Y\subset\Yy$ is Cartier; hence $\Hh$ is Cartier along $Y_{\mathrm{reg}}$ and restricts to an integral Cartier divisor there. Taking its closure defines an integral $\Qq$-Cartier Weil divisor $H:=\Hh|_Y$ on $Y$ deforming to $\Hh$ on the Gorenstein smoothing $\Yy\to T$. Since $Y$ has anticanonical volume $20$ and is K-semistable in the weak Fano sense (its anticanonical model being $X$), and $H$ extends to a $\Qq$-Cartier Weil divisor on this smoothing, Theorem~\ref{thm:vol20}(ii) implies that $H$ is Cartier on $Y$.

By \cite[Corollary~5.25]{KM98} applied to the $\Qq$-Cartier integral Weil divisor $\Hh$, the divisorial sheaf $\Oo_\Yy(\Hh)$ is Cohen--Macaulay on the klt fourfold $\Yy$. Since $Y$ is Cartier, $\Oo_\Yy(\Hh)\otimes_{\Oo_\Yy}\Oo_Y$ is Cohen--Macaulay of dimension~$3$, hence torsion-free and $(S_2)$, hence reflexive on normal $Y$. As it coincides with $\Oo_Y(H)$ on $Y_{\mathrm{reg}}$, we obtain $\Oo_\Yy(\Hh)\otimes_{\Oo_\Yy}\Oo_Y\cong\Oo_Y(H)$. Since $H$ is Cartier, Nakayama's lemma implies that $\Oo_\Yy(\Hh)$ is locally $1$-generated (and torsion-free of rank~$1$, hence invertible) at every point of $Y$. Thus $\Hh$ is Cartier near $Y$, and so is $\Ll=-K_{\Yy/T}-\Hh$. Flatness preserves the triple intersection numbers \eqref{eq:general-ints}.

(iii) Work over the local base $T_0:=\Spec\Oo_{T,0}$ with generic fibre $Y_\eta$. By descent of triviality along $\mathbb{C}(T)\hookrightarrow\overline{\mathbb{C}(T)}$ (flat base change preserves $h^0=1$ for $M$ and $M^{-1}$), the pullback $\Pic(Y_\eta)\to\Pic(Y_{\bar\eta})=\ZZ H_{\bar\eta}\oplus\ZZ L_{\bar\eta}$ is injective. Since $H_\eta,L_\eta\in\Pic(Y_\eta)$, we have $\Pic(Y_\eta)=\ZZ H_\eta\oplus\ZZ L_\eta$. Because $Y$ is irreducible and principal on $\Yy$, the localization sequence $\ZZ[Y]\to\Cl(\Yy)\to\Cl(Y_\eta)=\Pic(Y_\eta)\to 0$ gives $\Cl(\Yy)=\ZZ[\Hh]\oplus\ZZ[\Ll]$. As both $\Hh$ and $\Ll$ are Cartier over $T_0$, every global Weil divisor on $\Yy$ is Cartier; since every height-$1$ prime ideal in $\Oo_{\Yy,y}$ is the restriction of its Zariski closure in $\Yy$, it is principal, so $\Yy$ is factorial over $T_0$. Smallness of $f$ identifies $\Cl(\Xx)\cong\Cl(\Yy)$.

The intersection numbers \eqref{eq:general-ints} show that $H$ and $L$ are numerically independent on $Y$. Because $Y$ is klt weak Fano, Kawamata--Viehweg vanishing gives $H^1(Y,\Oo_Y)=H^2(Y,\Oo_Y)=0$, so Lemma~\ref{lem:pic-specialization}(ii) embeds $\Pic(Y)\hookrightarrow\Pic(Y_{\bar\eta})=\ZZ H_{\bar\eta}\oplus\ZZ L_{\bar\eta}$. Since $H,L\in\Pic(Y)$ map to the generators, $\Pic(Y)=\ZZ H\oplus\ZZ L$.

(iv) If $g$ is an isomorphism, then $\rho(X)=\rho(Y)=2$. Conversely, suppose $\rho(X)=2$. Pullback along a surjective projective morphism is injective on numerical divisor spaces (every curve downstairs is dominated by a curve upstairs, obtained by slicing a dominating component of its preimage with general hyperplanes), so $g^*N^1(X)_\Rr=N^1(Y)_\Rr$ by~(iii). Any curve contracted by $g$ would then have intersection number $0$ with every Cartier divisor on the projective variety $Y$, contradicting ampleness. Thus $g$ is finite and birational, hence an isomorphism by normality of $X$. Since $f$ is already an isomorphism away from $X$, the same finiteness argument shows that $f$ is an isomorphism near~$Y$.

(v) Let $f'\colon\Yy'\to\Xx$ be any projective small $\Qq$-factorialization over $T_0$, and let $\mathcal{D}'$ be an $f'$-ample Cartier divisor. Since $\Cl(\Xx)=\ZZ\Hh_\Xx\oplus\ZZ(-K_{\Xx/T})$, we may write $f'_*\mathcal{D}'\sim a\Hh_\Xx+b(-K_{\Xx/T})$ for some $a,b\in\ZZ$. Set $\Ll_\Xx:=-K_{\Xx/T}-\Hh_\Xx$. By normality and smallness, $f'_*\Oo_{\Yy'}(k\mathcal{D}')=\Oo_\Xx(kf'_*\mathcal{D}')$ for every $k\geq 0$, as both sheaves impose the same conditions at height-$1$ points. If $a=0$, then $\mathcal{D}'\sim f'^*(-bK_{\Xx/T})$ is $f'$-trivial, so $f'$ is an isomorphism. If $a>0$, twisting by the Cartier divisor $-K_{\Xx/T}$ and passing to the $a$-th Veronese subalgebra gives $\Yy'\cong\Proj_\Xx\bigoplus_{k\geq 0}\Oo_\Xx(k\Hh_\Xx)=\Yy$. If $a<0$, writing $a\Hh_\Xx+b(-K_{\Xx/T})=(-a)\Ll_\Xx+(a+b)(-K_{\Xx/T})$ similarly recovers the relative ample model for $\Ll_\Xx$.
\end{proof}

\subsection{The morphism to $\Pp^3$}

We now prove that $|H|$ is base-point-free and defines a birational morphism $p\colon\Yy\to\Pp^3_T$. Throughout this subsection, write $A:=-K_Y=H+L$, so that $A^3=20$, $A^2H=A^2L=10$, and $AH^2=AL^2=4$.

\begin{lem}\label{lem:no-pencil}
For both $D=H$ and $D=L$, we have $h^0(Y,D)\geq 4$, and the linear system $|D|$ is not composed with a pencil.
\end{lem}

\begin{proof}
Upper semicontinuity in the flat family $\Yy\to T$ gives $h^0(Y,D)\geq h^0(Y_t,D_t)=4$. Suppose for contradiction that $|D|$ is composed with a pencil, so its rational image in $\Pp^r$ ($r:=h^0(Y,D)-1\geq 3$) is a nondegenerate curve $C_0$ of degree $e\geq r\geq 3$. Resolve the rational map on a smooth birational model $\mu\colon W\to Y$, put $A_W:=\mu^*A$, and let $M$ be a general smooth fibre of the induced morphism $W\to\widetilde{C}_0$ to the normalization of $C_0$ (allowing $M$ to be disconnected). Since $g\circ\mu\colon W\to X$ is birational, the complement of its isomorphism locus over $X$ has only finitely many surface components, of which only the vertical ones can appear in fibres over $\widetilde{C}_0$. Avoiding their finitely many images ensures that every connected component $P$ of $M$ dominates a prime divisor on $X$, giving $A_X(P)=1$ and $A_W^2P>0$.

Pulling back a general hyperplane of $\Pp^r$ gives $\mu^*D\equiv eM+F_0$ with $F_0\geq 0$. By nefness of $A_W$,
\[
0<d:=A_W^2M\leq\frac{A_W^2\mu^*D}{e}=\frac{A^2D}{e}=\frac{10}{e}\leq\frac{10}{3},
\]
so $d\in\{1,2,3\}$. Choose a connected component $P$ of $M$. Since $\Oo_M(M)\cong\Oo_M$, successive restriction along $M$ yields, for all $m\geq 1$ and $j\geq 0$,
\[
h^0(W,mA_W-jP)\geq h^0(W,mA_W-jM)\geq h^0(W,mA_W)-j\,h^0(M,mA_W|_M).
\]
Because $A_W|_M$ is semiample and big on every component of $M$, we have $h^0(M,mA_W|_M)=\frac{d}{2}m^2+O(m)$, while $h^0(W,mA_W)=\frac{20}{6}m^3+O(m^2)$. Setting $j=\lceil mx\rceil$ and letting $m\to\infty$ gives $\vol_W(A_W-xP)\geq\max(20-3dx,0)$, and hence
\[
S_X(P)\geq\frac{1}{20}\int_0^{20/(3d)}(20-3dx)\,dx=\frac{20}{6d}\geq\frac{10}{9}>1=A_X(P),
\]
contradicting K-semistability of $X$ (Theorem~\ref{thm:val-crit}(i)).
\end{proof}

\begin{prop}\label{prop:p3-morphism}
We have $h^0(Y,H)=h^0(Y,L)=4$ and $h^0(Y,-K_Y)=13$. The linear system $|H|$ is base-point-free and defines a birational morphism $p\colon Y\to\Pp^3$ that extends, after shrinking $T$, to a fibrewise birational morphism $p\colon\Yy\to\Pp^3_T$. Moreover, if $g$ is an isomorphism, then $|L|$ is likewise base-point-free and defines a birational morphism $Y\to\Pp^3$.
\end{prop}

\begin{proof}
Let $S\in|A|$ be a general member and let $\sigma\colon\widetilde{S}\to S$ be its minimal resolution. By Theorem~\ref{thm:vol20}(i), $\widetilde{S}$ is a smooth K3 surface. Write $a,h,l$ for the pullbacks of $A,H,L$ to $\widetilde{S}$; then
\[
a=h+l,\qquad a^2=20,\qquad h^2=l^2=4,\qquad ah=al=10.
\]
We claim first that for both $D=H$ and $D=L$, the restriction of $|D|$ to $\widetilde{S}$ has two-dimensional image. By Lemma~\ref{lem:no-pencil}, $\dim\phi_{|D|}(Y)\in\{2,3\}$. If $\dim\phi_{|D|}(Y)=3$, then a general hyperplane section $S=g^*S_X$ ($S_X\in|-K_X|$) meets the dense locus where $g$ is an isomorphism and $\phi_{|D|}$ is generically finite in a surface, so the restricted image has dimension~$2$. If $\dim\phi_{|D|}(Y)=2$, resolve the graph of $\phi_{|D|}$; a general moving fibre curve meets the locus where both birational maps to $Y$ and $X$ are isomorphisms, hence has positive anticanonical degree on $X$. Consequently, the pullback of a general $S_X$ dominates the image surface, and has no exceptional components since a general hyperplane avoids the finitely many exceptional images; thus the strict transform of $S$ dominates the image surface.

Next we show that $h$ is nef and big on $\widetilde{S}$. Set $w:=2h-a$, so that $aw=0$ and $w^2=-4$. Let $R\subset\widetilde{S}$ be any integral curve and put $n:=aR\geq 0$.
\begin{itemize}
\item If $n=0$, then either $R$ is $\sigma$-exceptional (so $hR=0$) or $\sigma(R)$ is contracted by $g$ (so $hR=H\cdot\sigma_*(R)>0$ by $g$-ampleness of $H$).
\item If $n\geq 1$, applying the Hodge index theorem on $a^\perp$ to $w$ and $R-\frac{n}{20}a$, and using adjunction $R^2=2p_a(R)-2\geq -2$ on the smooth K3 surface $\widetilde{S}$, we obtain
\[
(2hR-n)^2\leq(-w^2)\left(\frac{n^2}{20}-R^2\right)\leq\frac{n^2}{5}+8.
\]
If $hR\leq -1$, then $(2hR-n)^2\geq(n+2)^2>\frac{n^2}{5}+8$ for every $n\geq 1$, a contradiction.
\end{itemize}
Thus $h$ is nef, and $h^2=4>0$ shows that $h$ is big.

For both $D=H$ and $D=L$, we have $A^2(D-A)=-10<0$ with $A$ nef, so $H^0(Y,D-A)=0$ and restriction $H^0(Y,D)\hookrightarrow H^0(\widetilde{S},\sigma^*(D|_S))$ is injective. Removing the fixed part of the restricted linear system yields a movable class $M$ on $\widetilde{S}$, which is nef (having no fixed curves) and big (having two-dimensional image). By the Hodge index theorem, nefness of $a$, Kawamata--Viehweg vanishing, and Riemann--Roch on $\widetilde{S}$,
\[
M^2\leq\frac{(aM)^2}{20}\leq\frac{(A^2D)^2}{20}=5,
\qquad
4\leq h^0(Y,D)\leq h^0(\widetilde{S},M)=2+\frac{M^2}{2}.
\]
Since $M^2$ is even, this forces $M^2=4$ and $h^0(Y,D)=h^0(\widetilde{S},M)=4$. In particular, $h^0(Y,H)=h^0(Y,L)=4$.

Specializing to $D=H$, both $h$ and $M$ are nef and big of square $4$ with $h-M\geq 0$, so the Hodge index theorem and nefness of $h$ give $4\leq hM\leq h^2=4$. Hence $(h-M)^2=0$ and $h(h-M)=0$, whence $h-M\equiv 0$ by the Hodge index theorem; since $h-M$ is effective, $M=h$. Thus the restricted system on $\widetilde{S}$ is the complete linear system $|h|$ with no fixed components, which is base-point-free by \cite[Corollary~3.2]{SD74}. Since $\sigma_*\Oo_{\widetilde{S}}=\Oo_S$, $|H|$ restricts to a base-point-free linear system on $S$. Every irreducible curve $\Gamma\subset Y$ not contracted by $g$ meets the base-point-free divisor $S$, hence is not contained in $\Bs|H|$ and satisfies $H\cdot\Gamma\geq 0$; every curve contracted by $g$ satisfies $H\cdot\Gamma>0$ by $g$-ampleness. Therefore $H$ is nef.

Since $H^3=1$ and $H-K_Y=H+A$ is nef and big on klt $Y$, the Kawamata--Shokurov base-point-free theorem implies that $H$ is semiample. On a smooth resolution $\mu\colon W\to Y$ of $|H|$, write $P:=\mu^*H=N+D_0$ with $|N|$ base-point-free and $D_0\geq 0$. Nefness of $P$ and $N$ yields
\[
1=P^3\geq P^2N\geq PN^2\geq N^3.
\]
If $\phi_{|H|}(Y)\subset\Pp^3$ were a surface, it would be nondegenerate of degree at least~$2$, and a general fibre curve of $W\to\phi_{|H|}(Y)$ would meet the locus where the birational morphism defined by $|mP|$ ($m\gg 0$) is an isomorphism, hence would have positive integral $P$-degree; this would give $PN^2\geq 2$, a contradiction. Thus $\phi_{|H|}$ is dominant, and $1\geq N^3\geq 1$ forces $N^3=1$, so $\phi_{|H|}$ is birational.

For every $m\geq 0$, $mH-K_Y=mH+A$ is nef and big on klt $Y$, so Kawamata--Viehweg vanishing gives $H^i(Y,mH)=0$ for all $i>0$. By constancy of the Euler characteristic in $\Yy\to T$, we have $h^0(Y,mH)=h^0(Y_t,mH_t)=\binom{m+3}{3}$. Dominance of $\phi_{|H|}$ implies that $\Sym^m H^0(Y,H)\to H^0(Y,mH)$ is injective, hence an isomorphism for every $m\geq 0$. Since $|mH|$ is base-point-free for $m\gg 0$, $|H|$ itself is base-point-free. By cohomology and base change, after shrinking $T$ to trivialize $(\pi_\Yy)_*\Oo_\Yy(\Hh)$, the linear system $|\Hh|$ defines a morphism $p\colon\Yy\to\Pp^3_T$ that is birational on every fibre.

Likewise, Kawamata--Viehweg vanishing gives $h^0(Y,A)=\chi(Y_t,-K_{Y_t})=13$. Finally, if $g$ is an isomorphism, no curves are contracted by $g$, so the entire proof for $H$ applies verbatim to~$L$.
\end{proof}

\subsection{Recovering the ordinary blow-up and all ideal powers}

\begin{prop}\label{prop:recover-blowup}
Let $p\colon\Yy\to\Pp^3_T$ be the morphism of Proposition~\ref{prop:p3-morphism}, and let $\Ee:=K_{\Yy/T}-p^*K_{\Pp^3_T/T}\sim 4\Hh-(-K_{\Yy/T})$ be its relative canonical divisor defined by the Jacobian, with restriction $E:=\Ee|_Y\sim 4H-(-K_Y)=3H-L$. Let $t$ be a uniformizer at the marked point~$0\in T$. Set $\Ii:=p_*\Oo_\Yy(-\Ee)\subset\Oo_{\Pp^3_T}$, $\Zz:=V(\Ii)\subset\Pp^3_T$, and $Z:=\Zz_0\subset\Pp^3$. Then the following hold.
\begin{enumerate}[(i)]
\item $\Ee$ and $E$ are effective exceptional Cartier divisors, and $E$ is the relative canonical divisor of $p|_Y\colon Y\to\Pp^3$.
\item For every $m\geq 1$, $p_*\Oo_\Yy(-m\Ee)=\Ii^m$, and $\Yy\cong\Bl_\Zz\Pp^3_T$.
\item For every $m\geq 1$, the quotient $\Oo_{\Pp^3_T}/\Ii^m$ is flat over $T$, the restriction $\Ii^m/t\Ii^m\hookrightarrow\Oo_{\Pp^3}$ identifies with $p_*\Oo_Y(-mE)=\Ii_Z^m$, and $Y\cong\Bl_Z\Pp^3$.
\item $Z$ has Hilbert polynomial $P_Z(n)=6n-2$, and $H^0(\Pp^3,\Ii_Z(3))=H^0(Y,L)$, $H^0(\Pp^3,\Ii_Z(4))=H^0(Y,-K_Y)$.
\end{enumerate}
\end{prop}

\begin{proof}
(i) The relative smooth locus $U\subset\Yy$ of $\pi_\Yy\colon\Yy\to T$ has complement of codimension at least~$2$ on every fibre (since $Y$ is normal and $Y_t$ is smooth for $t\neq 0$). On $U$, the Jacobian $\det(dp)\colon p^*\omega_{\Pp^3_T/T}|_U\to\omega_{\Yy/T}|_U$ defines a section of $\Oo_\Yy(4\Hh-(-K_{\Yy/T}))$ that extends uniquely to $\Yy$ by normality and restricts on $U\cap Y=Y_{\mathrm{reg}}$ to $\det(d(p|_Y))$. Because $p$ is fibrewise birational, this section is nonzero on every fibre and invertible outside the exceptional locus. Hence $\Ee$ and $E=\Ee|_Y$ are effective exceptional Cartier divisors, and $E$ is the relative canonical divisor of $p|_Y$.

(ii) Set $\Mm:=\Oo_\Yy(-\Ee)\cong\Oo_\Yy(-K_{\Yy/T})\otimes p^*\Oo_{\Pp^3_T}(-4)$. Since $-K_{\Yy_t}$ is globally generated with $H^i(\Yy_t,-K_{\Yy_t})=0$ ($i>0$) for all $t\in T$, cohomology and base change imply that $-K_{\Yy/T}$ is relatively globally generated over $T$, so $\Mm$ is $p$-generated. Moreover, $-K_{\Yy/T}=f^*(-K_{\Xx/T})$ with $-K_{\Xx/T}$ ample over $T$ and $\Hh$ $f$-ample, so $-K_{\Yy/T}+\varepsilon\Hh$ is ample over $T$ for $0<\varepsilon\ll 1$; since $\Mm\equiv_p -K_{\Yy/T}+\varepsilon\Hh$, the line bundle $\Mm$ is $p$-ample.

We claim that
\begin{equation}\label{eq:rel-van}
R^ip_*\Mm^k=0\qquad\text{for all }i>0\text{ and }k\geq -1,
\end{equation}
both on $\Yy$ and on the central fibre $Y$. Indeed, $-k\Ee-K_{\Yy/T}\sim (k+1)(-K_{\Yy/T})-4k\Hh\equiv_p(k+1)(-K_{\Yy/T})$ is $p$-ample for $k\geq 0$ and $p$-trivial (hence $p$-nef and $p$-big by birationality of $p$) for $k=-1$. Relative Kawamata--Viehweg vanishing on the klt spaces $\Yy$ and $Y$ (or relative Grauert--Riemenschneider vanishing for $k=-1$) therefore yields \eqref{eq:rel-van}.

Every fibre of $p\colon\Yy\to\Pp^3_T$ lies properly inside a threefold fibre of $\pi_\Yy$, hence has dimension at most~$2$; thus $R^ip_*\Ff=0$ for all $i\geq 3$ and every coherent sheaf $\Ff$. Over an affine open subset $W_0\subset\Pp^3_T$, choose a finite-dimensional subspace $V\subset (p_*\Mm)(W_0)$ generating $\Mm|_{p^{-1}(W_0)}$. The Koszul complex of the surjection $V\otimes\Oo\twoheadrightarrow\Mm$ is locally split exact; twisting by $\Mm^{m+1}$ ($m\geq 1$) gives an exact sequence ending in
\[
\bigwedge^3 V\otimes\Mm^{m-2}\longrightarrow\bigwedge^2 V\otimes\Mm^{m-1}\longrightarrow V\otimes\Mm^m\longrightarrow\Mm^{m+1}\longrightarrow 0.
\]
Writing $K_j:=\bigwedge^j V\otimes\Mm^{m+1-j}$ and $B_j:=\operatorname{im}(K_j\to K_{j-1})$, we have short exact sequences $0\to B_{j+1}\to K_j\to B_j\to 0$. Using \eqref{eq:rel-van} and the fibre-dimension bound, we obtain
\[
R^1p_*B_2\hookrightarrow R^2p_*B_3\hookrightarrow R^3p_*B_4=0.
\]
Since $B_1=\Mm^{m+1}$, this shows that $V\otimes p_*\Mm^m\to p_*\Mm^{m+1}$ is surjective. As $p_*\Oo_\Yy=\Oo_{\Pp^3_T}$, we have $\Ii\cdot p_*\Mm^m\subseteq p_*\Mm^{m+1}\subseteq\Oo_{\Pp^3_T}$ with equality by surjectivity. By induction, $p_*\Mm^m=\Ii^m$ for all $m\geq 1$. Since $\Mm$ is $p$-ample, taking $\Proj_{\Pp^3_T}$ gives $\Yy\cong\Bl_\Zz\Pp^3_T$.

(iii) Applying $p_*$ to $0\to\Mm^m\xrightarrow{\cdot t}\Mm^m\to\Oo_Y(-mE)\to 0$ and using $R^1p_*\Mm^m=0$ from \eqref{eq:rel-van} yields
\[
\Ii^m/t\Ii^m\xrightarrow{\ \sim\ }p_*\Oo_Y(-mE)\hookrightarrow p_*\Oo_Y=\Oo_{\Pp^3}.
\]
This inclusion is compatible with $\Ii^m\hookrightarrow\Oo_{\Pp^3_T}$ because the Jacobian section restricts to the Jacobian section on $Y$. Hence $\operatorname{Tor}_1^{\Oo_T}(\Oo_{\Pp^3_T}/\Ii^m,k(0))=0$. The same argument at every other closed point of $T$ shows that $\Oo_{\Pp^3_T}/\Ii^m$ is flat over $T$ for every $m\geq 1$, and the image of $\Ii^m/t\Ii^m$ in $\Oo_{\Pp^3}$ is the ordinary power $\Ii_Z^m$. Thus $p_*\Oo_Y(-mE)=\Ii_Z^m$ for all $m\geq 1$, and taking $\Proj_{\Pp^3}$ yields $Y\cong\Bl_Z\Pp^3$.

(iv) On a smooth fibre $Y_t$ ($t\neq 0$), $\Ii_t$ is the ideal of a smooth sextic curve of genus~$3$, so flatness of $\Zz\to T$ implies $P_Z(n)=6n-2$. Finally, the projection formula gives $\Ii_Z(3)=p_*\Oo_Y(3H-E)=p_*\Oo_Y(L)$ and $\Ii_Z(4)=p_*\Oo_Y(4H-E)=p_*\Oo_Y(-K_Y)$, establishing the claimed identifications on global sections.
\end{proof}

\section{Syzygies and the rank-two dichotomy}\label{sec:rank2}

We retain the notation of Section~\ref{sec:blowup}. In particular, $h^0(\Pp^3,\Ii_Z(3))=4$ and $h^0(\Pp^3,\Ii_Z(4))=13$ by Propositions~\ref{prop:p3-morphism} and~\ref{prop:recover-blowup}.

\begin{prop}\label{prop:coprime-cubics}
\begin{enumerate}[(i)]
\item Conditions~\textup{(a)}, \textup{(b)}, \textup{(c)}, \textup{(d)}, and~\textup{(f)} of Theorem~\ref{thm:main}\textup{(ii)} are equivalent.
\item When these conditions hold, $Z$ has one of the two forms~\textup{(1)} or~\textup{(2)} of Theorem~\ref{thm:main}\textup{(iii)}.
\end{enumerate}
\end{prop}

\begin{proof}
The equivalence (a)$\Leftrightarrow$(b) was proved in Proposition~\ref{prop:total-space}(iv). The implication (b)$\Rightarrow$(f) is immediate via $p\colon Y\to\Pp^3$, and (f)$\Rightarrow$(a) follows by the argument of Proposition~\ref{prop:ex1-geom}(iv): if $\rho(X)=1$, any birational morphism $X\to\Pp^3$ pulls back $\Oo_{\Pp^3}(1)$ to an ample divisor, forcing an isomorphism and contradicting $(-K_X)^3=20$.

Next, if $\Ii_Z(3)$ is globally generated, then the surjection $\Oo_{\Pp^3}(-3)^4\twoheadrightarrow\Ii_Z$ induces a graded surjection $\Sym^\bullet(\Oo_{\Pp^3}(-3)^4)\twoheadrightarrow\bigoplus_{m\geq 0}\Ii_Z^m$, embedding $Y=\Bl_Z\Pp^3$ as a closed subscheme (the graph) in $\Pp^3\times\Pp^3$ with $\Oo(1,0)|_Y=H$ and $\Oo(0,1)|_Y=3H-E=L$. Hence $-K_Y=H+L=\Oo(1,1)|_Y$ is ample, so $g$ is an isomorphism. This proves (d)$\Rightarrow$(b).

Conversely, if $g$ is an isomorphism, then $|L|$ is base-point-free by Proposition~\ref{prop:p3-morphism}. If the four cubics in $H^0(\Pp^3,\Ii_Z(3))=H^0(Y,L)$ shared a non-constant common factor $h$, then the strict transform of $V(h)\subset\Pp^3$ (which shares no component with the $p$-exceptional divisor $E$) would be a fixed surface of $|L|$, a contradiction. This proves (b)$\Rightarrow$(c).

It remains to show (c)$\Rightarrow$(d) and classify the centre. Set $R:=\mathbb{C}[x_0,\dots,x_3]$ and $K:=\operatorname{Frac}(R)$, and let $f=(f_0,\dots,f_3)^t$ be a basis of $H^0(\Pp^3,\Ii_Z(3))$ with $\gcd(f_0,\dots,f_3)=1$. The multiplication map
\[
R_1\otimes H^0(\Pp^3,\Ii_Z(3))\longrightarrow H^0(\Pp^3,\Ii_Z(4))
\]
has source dimension $16$ and target dimension $13$, so its kernel has dimension at least~$3$. Choose three $\mathbb{C}$-linearly independent syzygies in this kernel as the columns of a $4\times 3$ matrix $M$ of linear forms satisfying $f^tM=0$. Here we analyze $\rk_K M$ over the fraction field $K$; pointwise ranks $\rk M(x)$ will enter only in Section~\ref{sec:rigidity}.

We will repeatedly use the following consequence of unique factorization in $R$: if $u$ is a primitive polynomial vector and $(a/b)u$ has polynomial entries with $\gcd(a,b)=1$, then $b$ divides every entry of $u$ and is therefore a unit; in particular, if $(a/b)u$ and $u$ are homogeneous of the same degree, then $a/b\in\mathbb{C}^*$.

\medskip
\noindent\emph{Case 1: $\rk_K M=3$.}
The vector $\Delta$ of signed $3\times 3$ maximal minors of $M$ is a nonzero element of the one-dimensional left kernel of $M$ over $K$, so $\Delta=\lambda f$ over $K$. By primitivity of $f$ and equality of degrees, $\lambda\in\mathbb{C}^*$. The ideal $I_3(M)=(f_0,\dots,f_3)$ has height~$2$: any height-$1$ prime containing it would divide all four $f_i$, while its zero scheme contains the one-dimensional part of $Z$. By the Hilbert--Burch theorem \cite[Theorem~20.15]{Eis95}, the pure arithmetically Cohen--Macaulay scheme $Z':=V(I_3(M))$ has minimal free resolution \eqref{eq:hb-res} and Hilbert polynomial
\[
P_{Z'}(n)=\binom{n+3}{3}-4\binom{n}{3}+3\binom{n-1}{3}=6n-2.
\]
The kernel of $\Oo_{Z'}\twoheadrightarrow\Oo_Z$ has zero Hilbert polynomial and therefore vanishes. Thus $Z=Z'$, and the four cubics generate $\Ii_Z(3)$.

\medskip
\noindent\emph{Case 2: $\rk_K M=1$.}
Write $M=uv^t$ with $u\in R^4$ primitive and homogeneous of degree $d\in\{0,1\}$ and $v\in R^3$ homogeneous of degree $1-d$. If $d=0$, then $u\in\mathbb{C}^4\setminus\{0\}$ satisfies $f^tu=0$, contradicting linear independence of $f_0,\dots,f_3$. If $d=1$, then $v\in\mathbb{C}^3$ is constant, contradicting $\mathbb{C}$-linear independence of the columns of $M$. Thus $\rk_K M=1$ is impossible.

\medskip
\noindent\emph{Case 3: $\rk_K M=2$.}
Take two $K$-linearly independent rows of $M$ and divide their cross product by the greatest common divisor of its entries to obtain a primitive homogeneous polynomial vector $r\in R^3\setminus\{0\}$ satisfying $Mr=0$ and $\deg r\in\{0,1,2\}$.
\begin{itemize}
\item If $\deg r=0$, then $r\in\mathbb{C}^3\setminus\{0\}$ contradicts $\mathbb{C}$-linear independence of the columns of $M$.
\item Suppose $\deg r=2$. For any two rows $m_i,m_j$ of $M$, the cross product $m_i\times m_j$ lies in the right kernel of $M$ and has quadratic entries, so $m_i\times m_j=c_{ij}r$ with $c_{ij}\in\mathbb{C}$. Choosing two independent columns $a,b$ of $M$ and letting $d$ be the remaining column index, their Pl\"ucker coordinates as $0\leq i<j\leq 3$ varies are
\[
M_{ia}M_{jb}-M_{ib}M_{ja}=\pm c_{ij}r_d,
\]
with a uniform sign across all pairs $(i,j)$. Since at least one minor is nonzero, the resulting point of $\operatorname{Gr}(2,4)$ is constant, so the column span of $M$ is defined over $\mathbb{C}$. Any nonzero constant vector in this $2$-plane gives a nontrivial $\mathbb{C}$-linear relation among the $f_i$, a contradiction.
\item Hence $\deg r=1$. Primitivity excludes a one-dimensional span of the entries of $r$. If their span has dimension~$2$, constant column operations and a linear change of coordinates give $r=(x_0,x_1,0)^t$. Denoting the columns of $M$ by $M_1,M_2,M_3$, the relation $x_0M_1=-x_1M_2$ forces $x_1\mid M_1$ entrywise; since both columns are linear, $M_1=x_1v$ and $M_2=-x_0v$ for some nonzero constant vector $v\in\mathbb{C}^4$, yielding $f^tv=0$, again a contradiction.
\end{itemize}
Consequently, after a linear change of coordinates we may assume $r=u:=(x_0,x_1,x_2)^t$. In each row of $M$, the relation $m_i\cdot u=0$ forces the coefficient of $x_3$ to vanish and the coefficients of $x_0,x_1,x_2$ to form a skew-symmetric $3\times 3$ matrix. Hence the rows of $M$ are Koszul relations, i.e., $M^ty=u\times(Ny)$ for a constant $3\times 4$ matrix $N$. Substituting $y=f$ gives $u\times(Nf)=0$. If $Nf=0$, then linear independence of the $f_i$ would force $N=0$ and hence $M=0$; therefore $Nf=qu$ over $K$ for a nonzero $q$, which lies in $R$ by primitivity of $u$ and has degree $3-1=2$. Since $x_0q,x_1q,x_2q$ are linearly independent, $\rk N=3$. Changing the basis of $H^0(\Pp^3,\Ii_Z(3))$ therefore puts the ideal $J:=(f_0,\dots,f_3)$ in the form
\[
J=(x_0q,x_1q,x_2q,c),\qquad \gcd(q,c)=1,\qquad b:=[0:0:0:1],
\]
where $c$ is a cubic. The complete intersection $V(q,c)$ has Hilbert polynomial $6n-3$, and by coprimality of $q$ and $c$ the quotient $(q,c)/J$ is generated by $q$ with annihilator $(x_0,x_1,x_2,c)$. If $c(b)\neq 0$, then the sheafified quotient vanishes and $V(J)=V(q,c)$ has Hilbert polynomial $6n-3$, contradicting $Z\subseteq V(J)$ and $P_Z(n)=6n-2$. Thus $c(b)=0$, the surjection $\Oo_{V(J)}\twoheadrightarrow\Oo_{V(q,c)}$ has length-$1$ kernel $k(b)$, and $P_{V(J)}(n)=6n-2=P_Z(n)$. Hence $Z=V(J)$ as schemes, and $\Ii_Z(3)=\widetilde{J}(3)$ is globally generated.

Because $\Ii_Z(3)$ is globally generated, $g$ is an isomorphism, and Proposition~\ref{prop:p3-morphism} implies that the cubic rational map $\phi\colon[x_0:x_1:x_2:x_3]\mapsto[x_0q:x_1q:x_2q:c]$ is birational. Since $\phi$ induces the identity on the direction plane $[x_0:x_1:x_2]$, its restriction to the generic line through $b$ is a birational map of projective lines over the function field of that plane. On a general line $\ell_u=\{[\lambda u:\mu]\}$ through $b$, the binary cubics $\lambda q(\lambda u,\mu)$ and $c(\lambda u,\mu)$ have no common zero away from $\lambda=0$ (as $V(q,c)$ is a curve), so birationality requires their ratio to have degree~$1$. Thus the exact power of $\lambda$ cancelled is~$2$, which forces
\[
q(b)=0\qquad\text{and}\qquad c\in\mathfrak{m}_b^2\text{ locally at }b
\]
(with either $\ord_b q=1$ or $\ord_b c=2$). In particular, $b\in V(q,c)$ is an embedded point of $Z$, placing us in case~(2) of Theorem~\ref{thm:main}(iii).
\end{proof}

\begin{prop}\label{prop:qfact-excludes-emb}
If $\rho(X)=2$ and $X$ is $\Qq$-factorial, then case~\textup{(2)} of Theorem~\ref{thm:main}\textup{(iii)} cannot occur.
\end{prop}

\begin{proof}
Suppose $Z=V(x_0q,x_1q,x_2q,c)$ as in Theorem~\ref{thm:main}(iii), case~(2). Denote by $x_i$ and $y_i$ the homogeneous coordinates of the two projections $p,q'\colon X=Y\to\Pp^3$. On $X$, the three ratios $y_i/x_i$ ($0\leq i\leq 2$) agree as a nonzero rational section $\sigma$ of $L-H$. Since $\sigma$ is regular outside $\{x_i=0\}$ for each $i=0,1,2$, its polar locus is contained in $\{x_0=x_1=x_2=0\}=p^{-1}(b)$. If $\sigma$ had no polar divisor, normality of $X$ would make $\sigma\in H^0(X,L-H)$ a nonzero regular section, contradicting $(-K_X)^2(L-H)=10-10=0$, ampleness of $-K_X$, and $L\not\equiv H$.

Hence $\sigma$ has a pole along some prime Weil divisor $D\subset p^{-1}(b)$. Because $p(D)=\{b\}$, we have $H|_D\cong\Oo_D$, so $H^2D=HLD=0$. If $X$ were $\Qq$-factorial, then $D\equiv aH+b'L$ for some $a,b'\in\Qq$ (since $\rho(X)=2$). Intersecting with $H^2$ and $HL$ via \eqref{eq:general-ints} gives $a+3b'=3a+3b'=0$, whence $a=b'=0$ and $(-K_X)^2D=0$, contradicting ampleness of $-K_X$.
\end{proof}

\section{The rank-one classification}\label{sec:rank1}

Throughout this section we assume $\rho(X)=1$, and keep the notation $A:=-K_Y=H+L$. By Proposition~\ref{prop:coprime-cubics}, the four cubics in $H^0(\Pp^3,\Ii_Z(3))$ share a non-constant greatest common divisor of degree $1$ or~$2$.

\subsection{Excluding a linear common factor}

\begin{prop}\label{prop:quadric-gcd}
Suppose $\rho(X)=1$. Then the greatest common divisor of $H^0(\Pp^3,\Ii_Z(3))$ is a quadric $q$, and
\[
H^0(\Pp^3,\Ii_Z(3))=q\,H^0(\Pp^3,\Oo_{\Pp^3}(1)),\qquad H^0(\Pp^3,\Ii_Z(2))=\mathbb{C}\,q.
\]
Moreover, letting $Q:=V(q)$ and letting $F\in|2H-E|$ be the divisor of the corresponding section of $H^0(Y,2H-E)=H^0(\Pp^3,\Ii_Z(2))$, we have:
\begin{enumerate}[(i)]
\item $F\sim 2H-E=A-2H$, with $H^2F=2$, $AHF=2$, $A^2F=0$, $AF^2=-4$, and $F^3=0$;
\item $\Supp(F)=\Exc(g)$;
\item $F$ is reduced.
\end{enumerate}
In particular, condition~\textup{(e)} of Theorem~\ref{thm:main}\textup{(ii)} is equivalent to the other five conditions.
\end{prop}

\begin{proof}
Suppose first that the greatest common divisor is a linear form $\ell$. Dividing by $\ell$ yields four linearly independent quadrics with no common factor. Resolve their base ideal on a smooth model $\mu\colon W\to Y$; denote by $D$ the strict transform of the plane $V(\ell)$ and by $N$ the base-point-free moving system of the four quadrics (as well as its divisor class), and continue to write $A,H,L$ for their pullbacks to $W$. Then $H\geq D$ and $L\geq D+N$ up to linear equivalence: the cubic system on $W$ is obtained from the total transform of $V(\ell)$ plus the system of quadrics by subtracting $\mu^*E$, which is fixed in every total transform of these cubics and does not contain $D$, so the moving system remains $N$ and the fixed part still contains $D$. Since $D$ is the strict transform of a prime divisor on $Y$ and $g$ is crepant, $A_X(D)=1$.

A general line in $\Pp^3$ avoids $Z$ and the codimension-$\geq 2$ base locus of the four quadrics, so $H^2N=2$. The rational map defined by $|N|$ coincides with that of $|L|$, hence has image of dimension $2$ or $3$ by Lemma~\ref{lem:no-pencil}. If the image is a surface in $\Pp^3$, it is nondegenerate of degree at least~$2$, and a general fibre curve has positive integral $H$-degree by birationality of $p\circ\mu$, giving $HN^2\geq 2$. If the image has dimension~$3$, then $N^3\geq 1$, so the Khovanskii--Teissier inequality gives $(HN^2)^2\geq(H^2N)N^3\geq 2$, again forcing $HN^2\geq 2$ by integrality.

Set $U:=H+N$. Then $U$ is nef with $U^3=H^3+3H^2N+3HN^2+N^3\geq 1+6+6=13$. By the Khovanskii--Teissier inequalities for the nef classes $A$ and $U$,
\[
A^2U\geq (20^2\cdot 13)^{1/3}>17,\qquad AU^2\geq (20\cdot 13^2)^{1/3}>15
\]
(since $17^3=4913<5200$ and $15^3=3375<3380$). Since $A-D=H+L-D\geq U$, monotonicity of volume yields
\begin{align*}
\int_0^1\vol_W(A-xD)\,dx
&\geq\int_0^1\big((1-x)A+xU\big)^3 dx\\
&=\frac{A^3+A^2U+AU^2+U^3}{4}>\frac{20+17+15+13}{4}=\frac{65}{4}.
\end{align*}
For $1\leq x\leq 2$, we have $A-xD=(A-D)-(x-1)D\geq H+N-(x-1)H=(2-x)H+N$, which is nef. Substituting $u=2-x$ gives
\[
\int_1^2\vol_W(A-xD)\,dx\geq\int_0^1(u^3+6u^2+6u)\,du=\frac{1}{4}+2+3=\frac{21}{4}.
\]
Adding the two intervals gives $\int_0^\infty\vol_W(A-xD)\,dx>\frac{86}{4}>20$, so $S_X(D)>1=A_X(D)$, contradicting K-semistability.

Hence the greatest common divisor is a quadric $q$, and a dimension count gives $H^0(\Pp^3,\Ii_Z(3))=q\,H^0(\Pp^3,\Oo_{\Pp^3}(1))$. Dividing by a nonvanishing coordinate on each standard affine chart shows that $q\in H^0(\Pp^3,\Ii_Z(2))$, so $H^0(\Pp^3,\Ii_Z(2))=\mathbb{C}\,q$. Conversely, any nonzero quadric in $H^0(\Pp^3,\Ii_Z(2))$ produces a common factor of $H^0(\Pp^3,\Ii_Z(3))$, establishing the equivalence of condition~(e) in Theorem~\ref{thm:main}(ii).

By the projection formula, $H^0(Y,2H-E)=H^0(\Pp^3,\Ii_Z(2))=\mathbb{C}\,q$, defining a unique effective Cartier divisor $F\in|2H-E|$. Since $E=4H-A$, we have $F\sim A-2H$, and the intersection numbers in~(i) follow immediately from \eqref{eq:general-ints}. Since $A$ is nef and $A^2F=0$, every component of $F$ is contracted by $g$. Conversely, any curve $\Gamma$ contracted by $g$ satisfies $H\cdot\Gamma>0$ (by $g$-ampleness) and $A\cdot\Gamma=0$, hence $F\cdot\Gamma=-2H\cdot\Gamma<0$ and $\Gamma\subset\Supp(F)$, proving~(ii).

For~(iii), suppose some prime component $D_1$ of $F$ had multiplicity at least~$2$ in $F$. On a resolution $\mu\colon W\to Y$ with strict transform $D_1'$, we have $\mu^*F\geq 2D_1'$. For $0\leq t\leq 1$, the divisor $A-tF=(1-t)A+2tH$ is nef with cube $(A-tF)^3=20-12t^2$ by~(i). Setting $t=x/2$ for $0\leq x\leq 2$ gives
\[
S_X(D_1)\geq\frac{1}{20}\int_0^2\vol_Y(A-xF/2)\,dx=\frac{1}{20}\int_0^2(20-3x^2)\,dx=\frac{32}{20}>1=A_X(D_1),
\]
contradicting K-semistability. Thus $F$ is generically reduced; being a Cartier divisor on a Cohen--Macaulay variety, it has no embedded components and is therefore reduced.
\end{proof}

\subsection{Local and global structure of the rank-one contraction}

\begin{lem}[The local double cover]\label{lem:index-two}
Let $x$ be a closed point of a K-semistable Gorenstein Fano threefold $X$ of volume~$20$. If a Weil divisor $T$ on $X$ has Cartier index~$2$ at~$x$, then analytically the pair consisting of the germ $(X,x)$ and the non-Cartier locus of $T$ is isomorphic to
\[
\bigl(\{uv=w^2\}\times\mathbb{C},\ \{u=v=w=0\}\bigr).
\]
\end{lem}

\begin{proof}
Shrink around $x$ and trivialize $\Oo_X(2T)$. Setting $\Ll:=\Oo_X(T)$, the trivialization of $\Ll^{[2]}$ equips $\Oo_X\oplus\Ll$ with the structure of a finite $\Oo_X$-algebra. In codimension~$1$ this is the algebra of a square root of a unit, hence \'etale. At $x$, every product of two local sections of $\Ll$ lands in the maximal ideal $\mathfrak{m}_x$: otherwise a unit product would make one of the factors a local generator of $\Ll$ (as is seen upon embedding $\Ll$ into the fraction field), contradicting that $T$ is not Cartier at~$x$. Thus the fibre of the cover over $x$ is supported at a single point $\tilde x$. The algebra $\Oo_X\oplus\Ll$ is $(S_2)$ by reflexivity and regular in codimension~$1$ by \'etaleness, hence normal. It therefore defines a connected Galois double cover of germs $\pi\colon(\widetilde{X},\tilde x)\to(X,x)$ that is \'etale in codimension~$1$, with klt source by the ramification formula \cite[Proposition~5.20]{KM98}. By Theorem~\ref{thm:local-vol}(i)--(iii),
\[
\widehat{\vol}(\tilde x,\widetilde{X})=2\widehat{\vol}(x,X)\geq 2\left(\frac{3}{4}\right)^3\cdot 20=\frac{135}{8}>16,
\]
so $(\widetilde{X},\tilde x)$ is smooth.

Choose a basis of eigenvectors of the covering involution on the cotangent space at $\tilde x$, and lift each to a local analytic coordinate by averaging a lift with the corresponding sign; by the inverse function theorem, these form linearizing analytic coordinates. The involution is nontrivial, and a single negative eigenvalue would fix a divisor. Three negative eigenvalues would act by $-1$ on the canonical fibre at $\tilde x$, whereas the pullback of a local generator of the Cartier canonical bundle downstairs is an invariant volume form that is nowhere vanishing by quasi-\'etaleness and extension across codimension~$2$. The eigenvalues are therefore $(-,-,+)$. The invariant coordinates are the squares and product of the first two coordinates together with the third, yielding the equation $uv=w^2$. The anti-invariant module $\Ll$ is generated by the first two coordinates and requires both generators precisely along the fixed axis $\{u=v=w=0\}$, while being invertible elsewhere. By faithful flatness of completion, the non-Cartier locus of $T$ is analytically this axis.
\end{proof}

\begin{prop}\label{prop:rank1-contraction}
Suppose $\rho(X)=1$, and set $B:=g(F)_{\mathrm{red}}\subset X$. Then the following hold.
\begin{enumerate}[(i)]
\item Along $B$, $X$ has analytically $A_1\times\mathbb{C}$ singularities.
\item $g\colon Y\to X$ is the blow-up of the reduced curve $B$, $Y$ is smooth near $F$, $B$ is an irreducible smooth anticanonical conic, and $F$ is irreducible with $F\cong\mathbb{F}_e$ for $e\in\{0,2\}$.
\item The quadric $Q=V(q)$ is irreducible and reduced, $F$ is the strict transform of $Q$, and $p|_F\colon F\to Q$ is defined by the complete linear system $\lvert H|_F\rvert=|s+(1+e/2)r|$, yielding either the Segre quadric \textup{(}$e=0$\textup{)} or the minimal resolution of a quadric cone \textup{(}$e=2$\textup{)}.
\end{enumerate}
\end{prop}

\begin{proof}
(i) Choose a representative $H$ and put $T_X:=g_*H$. Since $2H+F\sim A$ and $F$ is $g$-exceptional, $2T_X\sim -K_X$ is Cartier, and in fact
\[
g^*(2T_X)=2H+F
\]
as Cartier divisors (their difference is principal and $g$-exceptional, so the corresponding rational function has trivial divisor on normal projective $X$ and is constant). For every $x\in B$, some component of $F$ meets $g^{-1}(x)$; if $T_X$ were Cartier near $x$, the displayed equality would force the coefficient of that component in $F$ to be even, contradicting Proposition~\ref{prop:quadric-gcd}(iii). Outside $B$, $g$ is an isomorphism and $H$ is Cartier. Thus the non-Cartier locus of $T_X$ is precisely $B$, and $T_X$ has Cartier index~$2$ at every point of $B$. Lemma~\ref{lem:index-two} now proves~(i) and shows that $B$ is a disjoint union of smooth curves $B_1,\dots,B_k$.

(ii) In the local analytic coordinates of Lemma~\ref{lem:index-two}, blowing up the reduced axis $\{u=v=w=0\}$ yields the product of the minimal resolution of $uv=w^2$ with a line (covered by the two charts $(w,v)=(u\alpha,u\alpha^2)$ and $(w,u)=(v\beta,v\beta^2)$), so $\Bl_B X$ is smooth near its exceptional locus and normal everywhere. By Proposition~\ref{prop:quadric-gcd}, $F$ is reduced; since $g^*(-K_X)-F\sim 2H$ is globally generated and $H$ is $g$-ample, $\Oo_Y(-F)$ is $g$-generated and $g$-ample. Lemma~\ref{lem:reduced-centre} therefore gives $Y\cong\Bl_B X$ and $F=Y\times_X B$.

Consequently, $Y$ is smooth near $F$, and each exceptional component $F_i\to B_i$ has fibres $\ell_i\cong\Pp^1$ with $F\cdot\ell_i=-2$, whence $H\cdot\ell_i=1$ because $A\cdot\ell_i=0$. Thus the relative degree-$1$ line bundle $H|_{F_i}$ identifies each $F_i$ with the projectivization of a rank-$2$ vector bundle over $B_i$. Since $A|_{F_i}\equiv(\deg_{-K_X}B_i)\ell_i$, we have
\[
\sum_{i=1}^k\deg_{-K_X}B_i=\sum_{i=1}^k AHF_i=AHF=2.
\]
Because $-K_X$ is very ample (Theorem~\ref{thm:vol20}(iii)), each $B_i$ is a line or a smooth conic, so $B_i\cong\Pp^1$ and $K_{F_i}^2=8$. By adjunction on the smooth locus of $Y$ near $F_i$, $K_{F_i}=(-A+F)|_{F_i}=-2H|_{F_i}$, so $4H^2F_i=K_{F_i}^2=8$, i.e., $H^2F_i=2$ for every~$i$. Since $\sum_i H^2F_i=H^2F=2$, we must have $k=1$. Therefore $B$ is an irreducible smooth conic and $F\cong\mathbb{F}_e$ is irreducible.

(iii) On $F\cong\mathbb{F}_e$ with minimal section $s$ ($s^2=-e$) and ruling $r$, the relations $H\cdot r=1$ and $(H|_F)^2=2$ force $H|_F=s+(1+e/2)r$, while $A|_F=2r$. Integrality and nefness ($H|_F\cdot s=1-e/2\geq 0$) give $e\in\{0,2\}$. Since $F=p^*Q-E$ is irreducible and reduced while $E$ is $p$-exceptional, $Q=p_*F$ is irreducible and reduced and $F$ is its strict transform, so $p|_F\colon F\to Q$ is birational. In both cases $e=0,2$, we have $h^0(F,H|_F)=4$. Since $Q\subset\Pp^3$ is nondegenerate, $p|_F$ is given by the complete linear system $\lvert H|_F\rvert$, yielding the Segre quadric for $e=0$ and the minimal resolution of a quadric cone for $e=2$.
\end{proof}

\subsection{Excluding the quadric cone and proof of Theorem~\ref{thm:main}}

\begin{prop}\label{prop:no-cone}
In Proposition~\ref{prop:rank1-contraction}, the quadric $Q$ cannot be a cone \textup{(}$e=2$\textup{)}. Consequently, $Q$ is smooth, $p|_F\colon F\xrightarrow{\sim}Q$ is an isomorphism, and $Z$ is a Cartier divisor of bidegree $(2,4)$ on~$Q$.
\end{prop}

\begin{proof}
Suppose for contradiction that $Q$ is a quadric cone with vertex $v$. Since $q\in H^0(\Pp^3,\Ii_Z(2))$, we have $Z\subset Q$ scheme-theoretically. On the normal surface $Q$, $\Cl(Q)=\Pic(\mathbb{F}_2)/\ZZ[s]=\ZZ[r]$ is generated by a ruling line $r$, with hyperplane class $H|_Q=2[r]$. Quotienting $\Oo_Z$ by its maximal finite-length subsheaf leaves a pure one-dimensional Weil divisor $Z_1\subset Q$ of degree~$6$, so $Z_1\sim 6[r]=3H|_Q$ is Cartier with ideal sheaf $\Ii_{Z_1/Q}=(\Ii_{Z/Q})^{\vee\vee}=\Oo_Q(-3)$. By surjectivity of $H^0(\Pp^3,\Oo_{\Pp^3}(3))\to H^0(Q,\Oo_Q(3))$, there is a cubic $c$ coprime to $q$ cutting out $Z_1=V(q,c)$ on $Q$. Comparing the Hilbert polynomials $P_Z(n)=6n-2$ and $P_{Z_1}(n)=6n-3$ shows that $\Ii_{Z_1/Q}/\Ii_{Z/Q}$ has length~$1$. Because $\Ii_{Z_1/Q}=c\,\Oo_Q(-3)$ is invertible, we obtain
\[
\Ii_{Z/Q}=c\,\Ii_{b/Q}
\]
for a unique closed point $b\in Q$. By the strict transform property of blow-ups \cite[Tag~\stackstag{080C}]{Stacks} (an invertible factor in the ideal does not change the blow-up), the strict transform $F$ of $Q$ in $Y=\Bl_Z\Pp^3$ is isomorphic to $\Bl_{\Ii_{Z/Q}}Q\cong\Bl_b Q$. Since $p|_F\colon F\to Q$ resolves the vertex $v$ and is an isomorphism away from $v$, we must have $b=v$. Moreover, $c(v)=0$: otherwise $\Ii_{Z,v}=(q,x_0c,x_1c,x_2c)=\mathfrak{m}_v$, so near $v$ the blow-up $Y$ would be the point blow-up of $\Pp^3$, whose relative canonical divisor has coefficient~$2$ along the exceptional $\Pp^2$ whereas $\Ii_Z\Oo_Y=\Oo_Y(-E)$ has coefficient~$1$, contradicting Proposition~\ref{prop:recover-blowup}(i)--(iii).

Choose affine coordinates $x=(x_0,x_1,x_2)$ centred at $v$, so that $q(x)$ is a nondegenerate homogeneous quadratic form and $c(x)=c_1(x)+c_2(x)+c_3(x)$ has no constant term. Locally at $v$, $\Ii_{Z,v}=(q,x_0c,x_1c,x_2c)$. Embed $\Bl_{\Ii_{Z,v}}\bA^3$ in $\bA^3_x\times\Pp^3_{[w:y_0:y_1:y_2]}$ via $[w:y_0:y_1:y_2]=[q:x_0c:x_1c:x_2c]$. Any prime divisor $D\subset p^{-1}(v)$ meets $\{y_0\neq 0\}\cup\{y_1\neq 0\}\cup\{y_2\neq 0\}$, since $\{y_0=y_1=y_2=0\}$ is a single point. On the chart $y_0\neq 0$, write $u=(1,u_1,u_2)=(1,y_1/y_0,y_2/y_0)$, $z=w/y_0$, and $s=x_0$, so that $x=su$. On the graph away from $Z$, we have $z=q(su)/(s\,c(su))$, giving the hypersurface equation
\begin{equation}\label{eq:cone-chart}
q(u)=z\big(c_1(u)+s c_2(u)+s^2 c_3(u)\big).
\end{equation}
After inverting $s$, the substitution $x=su$ is a change of coordinates on $\{x_0\neq 0\}$, so the coefficients of \eqref{eq:cone-chart} are coprime there because $\gcd(q,c)=1$; they also have no common factor $s$ because $q(u)\neq 0$ as a polynomial. Being primitive and linear in $z$, equation \eqref{eq:cone-chart} defines the integral graph chart. Setting $s=0$ yields $q(u)=zc_1(u)$, so the three $y_i$-charts cover the open subset $\{y\neq 0\}$ of the quadric
\[
q(y)-wc_1(y)=0.
\]
This quadratic form has rank at least~$3$ (as is seen by restricting to $w=0$), hence is irreducible. The entire fibre $p^{-1}(v)$ lies in this quadric even at the remaining coordinate point: writing $c=\sum x_ib_i(x)$, the relation $q(y)=w\sum y_ib_i(x)$ holds on the graph. Thus there is a unique prime divisor $D$ over $v$, with reduced support this quadric. Its generic point lies in a chart where $s=0$ cuts it with multiplicity~$1$, so $\ord_D(\mathfrak{m}_v\Oo_Y)=1$. Since $H|_D$ is trivial and $\Oo_Y(-E)$ restricts to the tautological hyperplane bundle on the fibre, $A^2D=2$. In particular, $g(D)$ is a divisor on $X$ and $A_X(D)=1$.

Let $\mu\colon W\to Y$ be a smooth resolution of the projection from $v$ composed with $p$. Write $A,H,F$ also for their pullbacks to $W$, let $N$ be the base-point-free moving part of the planes through $v$, and let $D'$ be the strict transform of $D$. Because $D$ is the unique prime divisor on $Y$ over $v$ and $\ord_D(\mathfrak{m}_v\Oo_Y)=1$, we have
\[
H=N+D'+R,\qquad R\geq 0\text{ is }\mu\text{-exceptional}.
\]
Since $A^2R=0$, we obtain $A^2N=A^2H-A^2D'=10-2=8$, and clearly $N^3=0$. A general fibre $\Phi$ of the resolved projection $W\to\Pp^2$ is the strict transform of a general line $\ell_u=\{x=tu\}$ through $v$ (no $(p\circ\mu)$-exceptional surface can have $1$-dimensional general fibres over the $2$-dimensional base $\Pp^2$). Because $Q$ is a cone with vertex $v$, $\ell_u$ meets $Z\subset Q$ only at $v$, where $q(tu)=t^2q(u)$ has exact order~$2$ and $x_ic(tu)$ has order at least~$2$ (since $c(v)=0$). Thus $E\cdot\Phi=2$ and $AN^2=A\cdot\Phi=4H\cdot\Phi-E\cdot\Phi=4-2=2$.

Using $A=2H+F$ and $H=N+D'+R$, for $0\leq x\leq 2$ we have
\[
A-xD'=\left(1-\frac{x}{2}\right)A+xN+\frac{x}{2}F+xR\geq\left(1-\frac{x}{2}\right)A+xN.
\]
Since $\left(1-\frac{x}{2}\right)A+xN$ is nef, monotonicity of volume yields
\[
S_X(D)\geq\frac{1}{20}\int_0^2\left(\left(1-\frac{x}{2}\right)A+xN\right)^3 dx=\frac{20+2\cdot 8+4\cdot 2}{40}=\frac{11}{10}>1=A_X(D),
\]
contradicting K-semistability.

Therefore $Q$ is smooth and $p|_F\colon F\xrightarrow{\sim}Q$ is an isomorphism. Since $E$ is an effective Cartier divisor on $Y$ containing no component of the integral surface $F$, the natural map $\Oo_F(-E|_F)=\Oo_Y(-E)\otimes_{\Oo_Y}\Oo_F\to\Oo_F$ is injective, with image $(p|_F)^*\Ii_{Z/Q}=\Ii_{Z/Q}$ under $F\cong Q$. Hence $Z$ is the Cartier divisor $E|_F=(4H-A)|_F=(4,4)-(2,0)=(2,4)$ on~$Q$.
\end{proof}

We also record the class group presentation and projection-independence in the rank-one case.

\begin{prop}\label{prop:rank1-classgroup}
Assume $\rho(X)=1$, and write $Z=\sum_{i=1}^r m_i Z_i$ on the smooth quadric $Q$, where $Z_1,\dots,Z_r$ are distinct integral curves and $m_i\geq 1$.
\begin{enumerate}[(i)]
\item Letting $E_i$ denote the reduced $p$-exceptional prime divisor over $Z_i$, we have
\[
\Cl(X)=\frac{\ZZ H\oplus\bigoplus_{i=1}^r\ZZ E_i}{\ZZ\big(2H-\sum_{i=1}^r m_i E_i\big)}.
\]
In particular, $X$ is $\Qq$-factorial if and only if $\Supp(Z)$ is irreducible, in which case either $Z$ is an integral $(2,4)$ curve or $Z=2R$ for a smooth twisted cubic $R\subset Q$ of bidegree $(1,2)$.
\item For a fixed marked smoothing $\Xx\to T$, interchanging the two projection classes produces the same central diagram \eqref{eq:central-diagram} up to $\PGL_4$.
\end{enumerate}
\end{prop}

\begin{proof}
(i) Since $Z\subset Q\subset\Pp^3$ is a Cartier divisor on the smooth surface $Q$, the embedding $Z\hookrightarrow\Pp^3$ is a regular immersion of codimension~$2$, so the exceptional scheme of $p\colon Y=\Bl_Z\Pp^3\to\Pp^3$ is a $\Pp^1$-bundle over $Z$. Thus its prime components are precisely $E_1,\dots,E_r$, with $E=\sum_{i=1}^r m_i E_i$ as a cycle, and pushing down to $\Pp^3$ gives $\Cl(Y)=\ZZ H\oplus\bigoplus_{i=1}^r\ZZ E_i$. Excising $F=2H-E$ yields the displayed presentation of $\Cl(X)$. Since $\rk\Cl(X)=r$ and $\rho(X)=1$, $X$ is $\Qq$-factorial if and only if $r=1$. In that case $m_1\mid\gcd(2,4)=2$, so either $Z$ is integral of bidegree $(2,4)$ or $Z=2R$ with $R$ integral of bidegree $(1,2)$ (hence of degree~$3$, arithmetic genus~$0$, and nondegenerate in $\Pp^3$, thus a smooth twisted cubic).

(ii) Let $\Hh_\Xx$ and $\Ll_\Xx$ be the Weil closures of the two marked projection classes on $\Xx$, and denote by $T_H,T_L\in\Cl(X)$ their specializations to $X$ (obtained by restricting away from the codimension-$2$ indeterminacy locus of each small model). On $\Xx$, we have $\Hh_\Xx+\Ll_\Xx\sim -K_{\Xx/T}$, whence $T_H+T_L\sim -K_X$ in $\Cl(X)$. On the other hand, Proposition~\ref{prop:rank1-contraction} gives $2T_H\sim -K_X$ in $\Cl(X)$. Subtracting directly (without dividing by~$2$, so that the argument remains valid even when $\Cl(X)$ has $2$-torsion) yields
\[
T_L\sim -K_X-T_H\sim 2T_H-T_H=T_H\qquad\text{in }\Cl(X).
\]
Hence both choices determine the same non-Cartier locus $B\subset X$ and the same blow-up $g\colon Y=\Bl_B X\to X$ with exceptional divisor $F$. On $Y$, the two hyperplane classes $H_1,H_2\in\Pic(Y)$ satisfy $2H_1=-K_Y-F=2H_2$. Since $\Pic(Y)$ is free abelian (Proposition~\ref{prop:total-space}(iii)), $H_1\sim H_2$, so the two morphisms $Y\to\Pp^3$ (and hence their centres via Proposition~\ref{prop:recover-blowup}) agree up to $\PGL_4$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:main}]
Gorenstein canonical singularities and very ampleness of $-K_X$ follow from Theorem~\ref{thm:vol20}, and $1\leq\rho(X)\leq 2$ follows from Lemma~\ref{lem:pic-specialization}(ii). Part~(i) is proved in Propositions~\ref{prop:total-space}, \ref{prop:p3-morphism}, and~\ref{prop:recover-blowup}. Part~(ii) is established in Propositions~\ref{prop:coprime-cubics}(i) and~\ref{prop:quadric-gcd}. Part~(iii) follows from Propositions~\ref{prop:coprime-cubics}(ii) and~\ref{prop:qfact-excludes-emb}. Part~(iv) follows from Propositions~\ref{prop:quadric-gcd}, \ref{prop:rank1-contraction}, and~\ref{prop:no-cone} (since terminal threefold singularities are isolated, a terminal $X$ cannot have $A_1\times\mathbb{C}$ singularities along $B$, so $\rho(X)=2$).
\end{proof}

\section{Rigidity of four-cubic presentations and purity}\label{sec:rigidity}

In this section we prove Theorem~\ref{thm:crepant-rigidity} and Theorem~\ref{thm:examples}(v).

\subsection{Comparing the Jacobian and blow-up divisors}

Let $X$ satisfy the hypotheses of Theorem~\ref{thm:main}, and let $\eta\colon V\to X$ be a projective crepant birational morphism from a normal variety $V$ such that $\tau\colon V=\Bl_W\Pp^3\to\Pp^3$ for a closed subscheme $W\subset\Pp^3$ of Hilbert polynomial $6n-2$ cut out scheme-theoretically by four cubics. Set
\[
P:=\tau^*\Oo_{\Pp^3}(1),\qquad \Ii_W\Oo_V=\Oo_V(-J),\qquad D:=K_V-\tau^*K_{\Pp^3},\qquad A_V:=\eta^*(-K_X)=4P-D.
\]
The divisor $U:=4P-J$ is ample and globally generated via the graph embedding $V\hookrightarrow\Pp^3\times\Pp^3$ induced by the four cubics. Because $\eta$ is crepant over the Gorenstein canonical threefold $X$, the divisor $A_V=-K_V$ is globally generated with $h^0(V,A_V)=h^0(X,-K_X)=13$, and $D$ is an effective exceptional Cartier divisor (the Jacobian $\det(d\tau)$ defines a section of the relative canonical bundle on $V_{\mathrm{reg}}$ which extends across codimension~$2$ by normality, and $\tau$ is an isomorphism over the generic point of every divisor in $\Pp^3$).

\begin{lem}\label{lem:U-sections}
With the notation above, $h^0(V,U)\geq h^0(\Pp^3,\Ii_W(4))\geq 13$. Consequently, whenever $D\leq J$, we have $D=J$.
\end{lem}

\begin{proof}
Since the four cubics cutting out $W$ scheme-theoretically cannot share a non-constant common factor (as $\dim W=1$), two general cubics in their span define a $(3,3)$ complete intersection curve $K\supset W$. The kernel of $\Oo_K(4)\twoheadrightarrow\Oo_W(4)$ has support of dimension at most~$1$ (hence vanishing $H^2$), and $H^1(K,\Oo_K(4))=0$ by Serre duality on the Gorenstein curve $K$ (as $\omega_K\cong\Oo_K(2)$) or from the Koszul resolution of $K$. Thus $H^1(W,\Oo_W(4))=0$, giving $h^0(W,\Oo_W(4))=P_W(4)=22$. Since the natural map $\Ii_W\to\tau_*\Oo_V(-J)$ is injective (both being subsheaves of $\Oo_{\Pp^3}$ with $\Ii_W\Oo_V=\Oo_V(-J)$), we obtain
\[
h^0(V,U)\geq h^0(\Pp^3,\Ii_W(4))\geq h^0(\Pp^3,\Oo_{\Pp^3}(4))-h^0(W,\Oo_W(4))=35-22=13.
\]
If $D\leq J$, then $A_V=U+(J-D)$ yields an inclusion $H^0(V,U)\hookrightarrow H^0(V,A_V)$ into a $13$-dimensional space, which must be an equality. Since $A_V$ is globally generated, its fixed component $J-D$ vanishes.
\end{proof}

\begin{lem}\label{lem:pure-DJ}
If $W$ is pure one-dimensional, then $D\leq J$ \textup{(}and hence $D=J$\textup{)}.
\end{lem}

\begin{proof}
Every local ring $\Oo_{W,x}=R/I$ of a pure one-dimensional subscheme in smooth $\Pp^3$ is Cohen--Macaulay of codimension~$2$ in the regular local ring $R=\Oo_{\Pp^3,x}$. By the Hilbert--Burch theorem \cite[Theorem~20.15]{Eis95}, $I$ is minimally generated by the signed $(r-1)\times(r-1)$ maximal minors $f_1,\dots,f_r$ of an $r\times(r-1)$ matrix $M$ with entries in~$R$.

On the affine blow-up chart corresponding to $f_1$, inside $U_1:=\Spec R[t_2,\dots,t_r]$ with row vector $t=(1,t_2,\dots,t_r)$, the $r-1$ entries $g_1,\dots,g_{r-1}$ of $tM$ vanish on $V\cap U_1$. Let $v\in V_{\mathrm{reg}}\cap U_1$ be a smooth point, and choose local defining equations $h_1,\dots,h_{r-1}$ of $V$ in $U_1$ near $v$ so that $dh_1,\dots,dh_{r-1}$ frame the conormal bundle $N^*_{V/U_1}$ at $v$. Writing $g_j=\sum_k a_{jk}h_k$ and setting $\delta:=\det(a_{jk})|_V\in\Oo_{V,v}$, we have
\[
(dg_1\wedge\cdots\wedge dg_{r-1})|_V=\delta\cdot(dh_1\wedge\cdots\wedge dh_{r-1})|_V\qquad\text{in }\Omega^{r-1}_{U_1}|_V.
\]
Wedging both sides with the base volume form $dx_1\wedge dx_2\wedge dx_3$ eliminates all $dx$-terms in $dg_j=\sum_{i=2}^r M_{ij}\,dt_i+\cdots$, leaving the $(r-1)\times(r-1)$ minor $\det(M_{\hat 1})=\pm f_1$ times an ambient volume form $\Omega_{U_1}$ on the left. On the right, the conormal exact sequence $0\to N^*_{V/U_1}\to\Omega^1_{U_1}|_V\to\Omega^1_V\to 0$ identifies $(dh_1\wedge\cdots\wedge dh_{r-1})\wedge(dx_1\wedge dx_2\wedge dx_3)$ with a unit times $\operatorname{Jac}(\tau)\,\Omega_{U_1}$. Hence
\[
\pm f_1=(\text{unit})\cdot\delta\cdot\operatorname{Jac}(\tau)\qquad\text{in }\Oo_{V,v}.
\]
Because $V$ is normal, the generic point of every prime divisor on $V\cap U_1$ lies in $V_{\mathrm{reg}}\cap U_1$. Since $\delta$ is regular and $f_1$ generates $\Oo_V(-J)$ on this chart, we obtain $D\leq J$ on $V\cap U_1$. Repeating the argument for each generator $f_i$ yields $D\leq J$ globally on~$V$.
\end{proof}

\begin{lem}\label{lem:point-DJ}
If $W$ is not pure one-dimensional, then $D=J$.
\end{lem}

\begin{proof}
We divide the argument into five steps.

\medskip
\noindent\emph{Step 1: The residual curve.}
Let $\mathcal{T}\subset\Oo_W$ be the maximal finite-length subsheaf, set $a:=h^0(\mathcal{T})>0$, and put $\Oo_{W_0}:=\Oo_W/\mathcal{T}$, so that $P_{W_0}(n)=6n-2-a$. Let $K$ be a $(3,3)$ complete intersection containing $W$ as in Lemma~\ref{lem:U-sections}, and define the residual curve $R\subset K$ by linkage \cite{PS74}, via the ideal sheaf
\[
\Ii_{R/K}:=\mathcal{H}\!om_K(\Oo_{W_0},\Oo_K)=\omega_{W_0}(-2),
\]
where the second equality is finite duality using $\omega_K\cong\Oo_K(2)$. Explicitly, at any closed point $x\in K$ with $A:=\Oo_{K,x}$ and $I:=\Ii_{W_0/K,x}$, both $I$ and $A/I$ are maximal Cohen--Macaulay modules over the one-dimensional Gorenstein ring $A$, on which duality $(-)^*:=\Hom_A(-,A)$ is exact and biduality holds. Dualizing $0\to I\to A\to A/I\to 0$ identifies $A/\operatorname{Ann}(I)$ with $I^*$, showing that $R$ is pure one-dimensional, and dualizing back yields the double-annihilator identity, so linkage recovers $W_0$ from $R$. By Serre duality,
\[
\chi(\omega_{W_0}(n-2))=-\chi(\Oo_{W_0}(2-n))=6n-10+a,\qquad P_R(n)=9n-9-(6n-10+a)=3n+1-a.
\]

\medskip
\noindent\emph{Step 2: Planarity of $R$.}
Suppose for contradiction that $R$ is nonplanar. Let $A_R$ be its saturated homogeneous coordinate ring and let $h$ be a general linear nonzerodivisor. Its Hilbert function satisfies
\[
H_{A_R}(n)-H_{A_R}(n-1)=H_{A_R/hA_R}(n),\qquad H_{A_R/hA_R}(1)=4-1=3.
\]
The quotient $A_R/hA_R$ surjects onto the homogeneous coordinate ring of the scheme-theoretic plane section $R\cap V(h)$, which has length~$3$. We claim that this plane section has Hilbert function equal to~$3$ in every degree $n\geq 2$. Indeed, choosing a line missing its support and dehomogenizing into an affine plane, the subspaces of its length-$3$ coordinate algebra spanned by polynomials of degrees at most $0,1,2,\dots$ start at dimension~$1$; if two consecutive subspaces coincide, then they are stable under multiplication by both affine coordinates and hence already equal the entire algebra, so degree~$2$ suffices (even if the section is nonreduced). Summing the first differences yields $H_{A_R}(n)\geq 1+3n$, contradicting $P_R(n)=3n+1-a$ with $a>0$ for $n\gg 0$.

Therefore $R$ lies in a plane $V(\ell)$. Since a pure curve in a smooth plane is an effective Cartier divisor, $R$ is a plane cubic and $a=1$. The two cubics defining $K$ restrict on $V(\ell)$ to scalar multiples of the same cubic, with at least one nonzero since they are coprime. Changing basis gives $K=V(c_0,\ell q)$ with $R=V(c_0,\ell)$. Since $\ell$ is a nonzerodivisor modulo $c_0$, the colon ideal $(\ell q):(\ell)$ in $\mathbb{C}[x_0,\dots,x_3]/(c_0)$ equals $(q)$. By double linkage, $W_0=V(q,c_0)$ is a $(2,3)$ complete intersection.

\medskip
\noindent\emph{Step 3: A global cubic and the point contribution.}
Since $a=1$, we have $\Ii_{W_0}/\Ii_W\cong k(b)$ for a unique closed point $b\in\Pp^3$. After trivializing twists at $b$, the class of $q$ in this one-dimensional quotient must be nonzero: otherwise $c_0$ would have nonzero class, and the decomposition
\[
H^0(\Pp^3,\Ii_{W_0}(3))=q\,H^0(\Pp^3,\Oo_{\Pp^3}(1))\oplus\mathbb{C}\,c_0
\]
would force every cubic vanishing on $W$ to be divisible by~$q$, impossible. Choosing a linear form $\ell'$ with prescribed value at $b$ so that $c:=c_0-\ell' q$ maps to~$0$ in $k(b)$, we obtain a global cubic $c\in H^0(\Pp^3,\Ii_W(3))$ with $W_0=V(q,c)$. At $b$, a germ $\alpha q+\beta c$ lies in $\Ii_{W,b}$ if and only if $\alpha(b)=0$, while away from $b$ the ideals of $W$ and $W_0$ coincide. Hence
\begin{equation}\label{eq:nonpure-ideal}
\Ii_W=(q\Ii_b,c),\qquad c(b)=0,\qquad h^0(\Pp^3,\Ii_W(4))=13,
\end{equation}
where the last equality follows because the Koszul resolution gives $h^0(\Pp^3,\Ii_{W_0}(4))=10+4=14$ and $q$ times a quadric nonvanishing at $b$ surjects onto $k(b)$. Note that this argument accommodates both an isolated point and an embedded point at~$b$.

\medskip
\noindent\emph{Step 4: The blow-up charts and comparison in codimension~$1$.}
Away from $b$, $\Ii_W$ is locally generated by the regular sequence $(q,c)$. On the chart $c-wq=0$, we have $\partial(c-wq)/\partial w=-q$ and $q$ generates $\Oo_V(-J)$ (and symmetrically on the other chart), so hypersurface adjunction gives $D=J$ outside~$b$.

Choose affine coordinates $x=(x_0,x_1,x_2)$ centred at $b$, and set $k:=\min(\ord_b c,1+\ord_b q)\geq 1$. The local generators of $\Ii_{W,b}$ are $x_0q,x_1q,x_2q,c$. Over $b$, the complement of the three $x_iq$-charts in the graph is at most the single point $[0:0:0:1]$, so the generic point of any prime divisor over $b$ lies in one of these three charts. On the first chart, put
\[
s:=x_0,\qquad u:=(1,u_1,u_2)=(1,x_1/x_0,x_2/x_0),\qquad w:=c/(x_0q).
\]
Its coordinate ring is the subalgebra of $\mathbb{C}(x_0,x_1,x_2)$ generated by $x_0,x_1,x_2,u_1,u_2,w$; since $x=su$, this is the image of $\mathbb{C}[s,u_1,u_2,w]$. We claim that the kernel of this surjection is principal, generated by
\begin{equation}\label{eq:point-chart}
G:=\frac{c(su)}{s^k}-w\,\frac{sq(su)}{s^k}.
\end{equation}
Indeed, the two coefficients in $w$ share no factor of $s$ by definition of $k$, and after inverting $s$ they are coprime because $x=su$ is an invertible change of coordinates there and $\gcd(c,q)=1$. Since $G$ generates the kernel over $\mathbb{C}(s,u_1,u_2)$, Gauss's lemma implies that $(G)$ is the entire kernel, so \eqref{eq:point-chart} defines the ordinary Rees chart without normalization or extraneous components.

The dualizing sheaf of this hypersurface chart is free, with residue frame represented rationally by $(ds\wedge du_1\wedge du_2)/G_w$. Since the pullback of the base volume form is $s^2\,ds\wedge du_1\wedge du_2$, its coefficient in this frame is
\[
s^2G_w=-s^{2-k}\bigl(sq(su)\bigr).
\]
Because $sq(su)$ generates $\Oo_V(-J)$, for every prime divisor $E'$ over $b$ meeting this chart we obtain
\begin{equation}\label{eq:jac-order}
\ord_{E'}D-\ord_{E'}J=(2-k)\ord_{E'}s
\end{equation}
in the height-$1$ discrete valuation ring $\Oo_{V,E'}$. Permuting coordinates gives the same identity on the other two charts. When $k\geq 2$, \eqref{eq:jac-order} yields $D\leq J$, and Lemma~\ref{lem:U-sections} gives $D=J$.

\medskip
\noindent\emph{Step 5: The case $k=1$.}
Suppose $k=1$; then \eqref{eq:jac-order} gives $D\geq J$. If no prime divisor lies over $b$, we already have $D=J$. Otherwise, pick a prime divisor $E'$ over $b$ and a chart as above. Any section of $U=4P-J$ pushes down via $\tau_*\Oo_V=\Oo_{\Pp^3}$ to a quartic $F_0\in H^0(\Pp^3,\Oo_{\Pp^3}(4))$. Away from $b$, the exceptional scheme of the locally complete intersection blow-up is a $\Pp^1$-bundle over $W_0$, so pushing forward $0\to\Oo_V(-J)\to\Oo_V\to\Oo_J\to 0$ identifies $\tau_*\Oo_V(-J)$ off $b$ with $\Ii_{W_0}$; hence $F_0|_{W_0}$ is supported at $b$, and therefore vanishes identically by purity of $W_0$. Thus $F_0\in H^0(\Pp^3,\Ii_{W_0}(4))$.

Locally at $b$, write $F_0=\alpha q+\beta c$. Since $c=wsq$ on our chart, we have
\[
\ord_{E'}c\geq\ord_{E'}(sq)=\ord_{E'}J>\ord_{E'}q.
\]
If $\alpha(b)\neq 0$, then the first term has strictly smaller order than the second, forcing $\ord_{E'}F_0=\ord_{E'}q<\ord_{E'}J$, a contradiction. Therefore $\alpha(b)=0$, which implies $F_0\in H^0(\Pp^3,\Ii_W(4))$ by \eqref{eq:nonpure-ideal}. It follows that $h^0(V,U)=13$. Now $U=A_V+(D-J)$ embeds $H^0(V,A_V)$ into $H^0(V,U)$ between spaces of the same dimension~$13$, so global generation of $U$ forces $D-J=0$.
\end{proof}

\subsection{Uniqueness of projections and the $\Qq$-factorial rank-two case}

\begin{prop}\label{prop:rank2-unique-proj}
Assume $\rho(X)=2$, so that $X=Y$.
\begin{enumerate}[(i)]
\item Every birational morphism $\tau\colon X\to\Pp^3$ agrees with one of the two projections $p,q'\colon X\to\Pp^3$ up to $\PGL_4$.
\item In any four-cubic blow-up presentation $\tau\colon X\cong\Bl_W\Pp^3\to\Pp^3$ with $P_W(n)=6n-2$, the centre $W$ coincides with the flat-limit centre $Z$ of Theorem~\ref{thm:main} for that projection.
\item If one projection lies in the embedded-point case~\textup{(2)} of Theorem~\ref{thm:main}\textup{(iii)}, then so does the other.
\item In the pure ACM case~\textup{(1)} of Theorem~\ref{thm:main}\textup{(iii)}, the three $(1,1)$-equations coming from the $4\times 3$ Hilbert--Burch matrix $M(x)$ cut out $X$ scheme-theoretically as a complete intersection in $\Pp^3\times\Pp^3$. In the embedded-point case~\textup{(2)}, the space of bilinear equations vanishing on $X$ has dimension~$3$, spanned by $x_iy_j-x_jy_i=0$ \textup{(}$0\leq i<j\leq 2$\textup{)}, whose common zero locus has dimension~$4$.
\end{enumerate}
\end{prop}

\begin{proof}
(i) Since $\rho(X)=2$ and both numerically independent nef classes $H,L$ contract curves, they span the two extremal rays of $\operatorname{Nef}(X)$. For any birational morphism $\tau\colon X\to\Pp^3$, the pullback $P:=\tau^*\Oo_{\Pp^3}(1)$ is nef, big, and non-ample (since $X\not\cong\Pp^3$), hence $P\equiv\lambda H$ or $\lambda L$ for some $\lambda\in\Qq_{>0}$. Taking cubes gives $\lambda^3=1$, so $\lambda=1$. Because $\Pic(X)=N^1(X)$ is torsion-free (Proposition~\ref{prop:total-space}(iii)), $P\sim H$ or $P\sim L$. Since $h^0(X,H)=h^0(X,L)=4$, $\tau$ is defined by the complete linear system $|H|$ or $|L|$, hence coincides with one of the two projections up to $\PGL_4$.

(ii) By Lemmas~\ref{lem:pure-DJ} and~\ref{lem:point-DJ}, $J=D=E$. Using Proposition~\ref{prop:recover-blowup}(iii), we have $\Ii_W\subseteq\tau_*\Oo_X(-J)=\tau_*\Oo_X(-E)=\Ii_Z$. Equality of Hilbert polynomials $P_W(n)=6n-2=P_Z(n)$ forces $W=Z$.

(iii) In the embedded-point case, the three symmetric bilinear relations $x_iy_j-x_jy_i=0$ ($0\leq i<j\leq 2$) vanish on $X\subset\Pp^3_x\times\Pp^3_y$. Viewed from the second projection, they provide three linearly independent linear syzygies of matrix rank~$2$ among the four cubics defining the second centre $Z'$. If $Z'$ were pure ACM with resolution \eqref{eq:hb-res}, its space of linear syzygies would be $3$-dimensional of matrix rank~$3$, a contradiction. Thus $Z'$ also lies in case~(2).

(iv) In the pure ACM case, let $V_M:=V(y^tM(x))\subset\Pp^3_x\times\Pp^3_y$. Over $\Pp^3_x\setminus Z$, we have $\rk M(x)=3$ and the fibre is a point. Over $Z$ ($\dim Z=1$), the fibres have dimension~$1$ where $\rk M(x)=2$ and dimension~$2$ where $\rk M(x)=1$. The linear locus $\{\rk M(x)=0\}\subset\Pp^3_x$ is finite or empty: if it contained a line, all entries of $M(x)$ would depend on at most two linear forms and the $3\times 3$ minors would map $\Pp^3$ onto a curve, contradicting birationality. Hence $\dim V_M\leq 3$, so $V_M$ is a complete intersection of pure dimension~$3$ and Chow class $(H_1+H_2)^3$. By \eqref{eq:general-ints}, the embedded graph $X\subset V_M$ already has class $H_1^3+3H_1^2H_2+3H_1H_2^2+H_2^3=(H_1+H_2)^3$, so $V_M$ has no residual component and generic multiplicity~$1$ along $X$. Being Cohen--Macaulay (unmixed), $V_M=X$ scheme-theoretically.

In the embedded-point case, the bilinear forms vanishing on $X$ form the kernel of $H^0(\Pp^3,\Oo_{\Pp^3}(1))\otimes H^0(\Pp^3,\Ii_Z(3))\to H^0(\Pp^3,\Ii_Z(4))$. From $\Ii_Z=(x_0q,x_1q,x_2q,c)$, the products span $(q\Ii_b)_4\oplus c\,H^0(\Pp^3,\Oo_{\Pp^3}(1))$ of dimension $9+4=13=h^0(\Pp^3,\Ii_Z(4))$, so the kernel has dimension $16-13=3$ and is spanned by $x_iy_j-x_jy_i$ ($0\leq i<j\leq 2$), whose common zero locus in $\Pp^3_x\times\Pp^3_y$ has dimension~$4$.
\end{proof}

\begin{prop}\label{prop:rank2-qfact}
Assume $\rho(X)=2$. Then $X$ is $\Qq$-factorial if and only if the centre of one \textup{(}equivalently, either\textup{)} projection is an irreducibly supported locally complete intersection curve.

More precisely, in the pure case let $r$ be the number of irreducible components of $Z_{\mathrm{red}}$ and let $s$ be the number of points of $Z$ where the Hilbert--Burch matrix has rank~$1$. Then $s$ is finite and
\begin{equation}\label{eq:rank2-class}
\Cl(X)\cong\ZZ^{1+r+s}.
\end{equation}
If $X$ is $\Qq$-factorial, then for either projection one of the following holds:
\begin{enumerate}[(i)]
\item $Z$ is integral; or
\item $Z$ is a double structure on a smooth twisted cubic $T\cong\Pp^1$ with nilpotent ideal $\mathcal{N}\subset\Oo_Z$ satisfying $\mathcal{N}^2=0$ and $\mathcal{N}\cong\Oo_{\Pp^1}(-4)$, in which case $X$ has transverse $A_1$ singularities along a curve over~$T$.
\end{enumerate}
\end{prop}

\begin{proof}
If $X$ is $\Qq$-factorial, the embedded-point case is excluded by Proposition~\ref{prop:qfact-excludes-emb}, and an embedded-point centre is never a locally complete intersection. In the pure case, Proposition~\ref{prop:rank2-unique-proj}(iv) identifies the fibre of $p\colon X\to\Pp^3$ over $x$ with the projective kernel of $M(x)^t$. Rank~$0$ cannot occur, since a $3$-dimensional fibre would fill the integral threefold $X$. Rank~$1$ occurs at only finitely many points, since a curve of rank-$1$ points would produce a $3$-dimensional closed subset over $Z$. At a rank-$2$ point, an invertible $2\times 2$ minor reduces $M$ locally to an identity block and a column of two entries generating $\Ii_Z$, whereas at a rank-$1$ point the fibre is a $\Pp^2$, which is impossible for a $2$-generated ideal. Thus $s=0$ is precisely the locally complete intersection condition.

Over the generic point of each irreducible component of $Z_{\mathrm{red}}$, the fibre is a $\Pp^1$, yielding one exceptional prime divisor over each component and one additional exceptional prime divisor over each of the $s$ rank-$1$ points; these exhaust all $p$-exceptional prime divisors. Their classes together with the hyperplane pullback $H$ freely generate $\Cl(X)$: pushing a Weil divisor down to $\Pp^3$ and subtracting its pullback gives generation, while in any principal relation the coefficient of $H$ vanishes by pushforward and the corresponding rational function has trivial divisor on $\Pp^3$, hence is constant. This proves \eqref{eq:rank2-class}. Since $\Pic(X)$ has rank~$2$, its inclusion into $\Cl(X)$ has torsion cokernel if and only if $r=1$ and $s=0$, establishing the $\Qq$-factoriality criterion for each projection.

Assume now that $X$ is $\Qq$-factorial, and set $T:=Z_{\mathrm{red}}$. Let $m\geq 1$ be the generic multiplicity of $Z$ along $T$, so $m\cdot\deg T=\deg Z=6$ and $m\mid 6$. If $m=1$, purity precludes any nilpotent ideal supported at finitely many points, so $Z$ is integral. Suppose $m>1$. At a general smooth point $x\in T$, choose regular coordinates $(u,v,t)$ on $\Pp^3$ with $T=\{u=v=0\}$, and write $\Ii_{Z,x}=(g_1,g_2)$. We cannot have both $g_1,g_2\in(u,v)^2$, since otherwise the blow-up hypersurface $y_1g_2-y_2g_1=0$ would be singular along the entire general exceptional fibre $\{u=v=0\}\times\Pp^1$, contradicting normality of $X$ in codimension~$1$. Hence one generator is a transverse parameter $u$; reducing the other modulo $u$ puts the ideal in the form $(u,v^m)$ on a dense open subset of $T$. Blowing up $(u,v^m)$ produces the transverse singularity $v^m=wu$, i.e., $A_{m-1}\times\mathbb{C}\cong\mathbb{C}^3/(\ZZ/m\ZZ)$, whose local normalized volume is $27/m$ by Theorem~\ref{thm:local-vol}(ii). Comparing with Theorem~\ref{thm:local-vol}(i) gives $27/m\geq\left(\frac{3}{4}\right)^3\cdot 20=\frac{135}{16}$, whence $m\leq\frac{16}{5}$ and therefore $m\in\{2,3\}$.

If $m=3$, then $\deg T=2$, so $T$ is a smooth conic. If $m=2$, then $\deg T=3$. In this case $T$ cannot lie in a plane $V(\ell)$: at the generic point of $T$, the length-$2$ Artinian local ring satisfies $\Ii_T^2\subseteq\Ii_Z$, so purity of $Z$ would force $\ell^2\in H^0(\Pp^3,\Ii_Z(2))$, contradicting Theorem~\ref{thm:main}(ii)(e). Thus the degree-$3$ line bundle on the normalization of $T$ has at least four independent global sections. Since a degree-$3$ divisor on a smooth curve of positive genus has at most three independent sections (subtract two points and apply the degree-$1$ bound), the normalization is $\Pp^1$ and $T\subset\Pp^3$ is a smooth twisted cubic. In both cases $T\cong\Pp^1$.

Let $\mathcal{N}\subset\Oo_Z$ be the nilpotent ideal sheaf defining $T$. We claim that $\mathcal{L}:=\mathcal{N}/\mathcal{N}^2$ is a line bundle on $T$ and $\mathcal{N}^i/\mathcal{N}^{i+1}\cong\mathcal{L}^{\otimes i}$ for $0\leq i<m$ (with $\mathcal{N}^m=0$). Fix any closed point $x\in T$, set $A:=\widehat{\Oo}_{Z,x}$ and $\mathfrak{n}:=\widehat{\mathcal{N}}_x$, and lift a uniformizer of $A/\mathfrak{n}=\widehat{\Oo}_{T,x}\cong\mathbb{C}[[t]]$ to an element $\tilde t\in\mathfrak{m}_A$, which is a nonzerodivisor by Cohen--Macaulayness. Put $R:=\mathbb{C}[[\tilde t]]$. The powers of $\mathfrak{n}$ give a finite filtration of $A$ with quotients finite over $A/\mathfrak{n}=R$ whose generic ranks sum to~$m$ (completion preserving ranks on the smooth curve $T$). Hence $A$ is finite and torsion-free, and therefore free of rank~$m$, over~$R$. Since $Z$ is locally a complete intersection (hence Gorenstein), the closed fibre $\bar A:=A/\tilde t A$ is an Artinian Gorenstein local $\mathbb{C}$-algebra of length $m\leq 3$, hence curvilinear ($\bar A\cong\mathbb{C}[\varepsilon]/(\varepsilon^m)$, since $\mathbb{C}[u,v]/(u^2,uv,v^2)$ has $2$-dimensional socle and is not Gorenstein). Because $\mathfrak{m}_A=(\tilde t)+\mathfrak{n}$, the surjection $\mathfrak{n}\twoheadrightarrow\mathfrak{m}_{\bar A}$ allows us to pick $y\in\mathfrak{n}$ lifting a generator of $\mathfrak{m}_{\bar A}$. By Nakayama's lemma, $1,y,\dots,y^{m-1}$ form a free $R$-basis of $A$. At the generic point of $T$, we have $y^m=0$ in $A\otimes_R\operatorname{Frac}(R)$, and hence $y^m=0$ in $A$ by torsion-freeness. Thus $\mathfrak{n}=yA$, $\mathfrak{n}^i=y^iA$, and multiplication $(\mathfrak{n}/\mathfrak{n}^2)^{\otimes i}\to\mathfrak{n}^i/\mathfrak{n}^{i+1}$ is an isomorphism of free $(A/\mathfrak{n})$-modules of rank~$1$ for $0\leq i<m$. By faithful flatness of $\Oo_{T,x}\to\widehat{\Oo}_{T,x}$, this proves the claim.

Computing the Euler characteristic on $T\cong\Pp^1$ yields
\[
-2=\chi(\Oo_Z)=\sum_{i=0}^{m-1}\chi(\mathcal{L}^{\otimes i})=m+\binom{m}{2}\deg\mathcal{L}.
\]
For $m=3$ this reads $3\deg\mathcal{L}=-5$, which is impossible. For $m=2$ it gives $\deg\mathcal{L}=-4$, so $\mathcal{N}=\mathcal{L}\cong\Oo_{\Pp^1}(-4)$ with $\mathcal{N}^2=0$, and $X$ has transverse $A_1$ singularities along the curve over~$T$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:crepant-rigidity}]
The implication (b)$\Rightarrow$(a) follows from Theorem~\ref{thm:main}(ii)--(iii). Conversely, assume~(a). By Lemmas~\ref{lem:pure-DJ} and~\ref{lem:point-DJ}, we have $D=J$, so $\eta^*(-K_X)=A_V=4P-D=4P-J=U$ is ample on $V$. Hence $\eta$ contracts no curves and is therefore an isomorphism by Zariski's main theorem. Thus $X\cong V$ admits the birational morphism $\tau\colon X\to\Pp^3$, which forces $\rho(X)=2$ by Theorem~\ref{thm:main}(ii)(f). This establishes (a)$\Leftrightarrow$(b).

Part~(i) follows immediately from (a)$\Leftrightarrow$(b), since any small projective birational morphism $V\to X$ is crepant, and if $V$ is $\Qq$-factorial and isomorphic to $X$, then $X$ is already $\Qq$-factorial of Picard number~$2$ (and every small modification is an isomorphism by Lemma~\ref{lem:pic-specialization}(i)). Part~(ii) is Proposition~\ref{prop:rank2-qfact}. For part~(iii), if $X$ is terminal and $\Qq$-factorial, then $\rho(X)=2$ by Theorem~\ref{thm:main}(iv), and case~(ii) of Proposition~\ref{prop:rank2-qfact} is ruled out because terminal threefold singularities are isolated; hence $Z$ is integral.
\end{proof}

\subsection{A pure centre on a non-$\Qq$-factorial threefold}

\begin{prop}\label{prop:toric}
Theorem~\ref{thm:examples}\textup{(v)} holds. In particular, purity does not imply $\Qq$-factoriality in Picard number~$2$, even for terminal K-polystable limits with reduced centres.
\end{prop}

\begin{proof}
We consider the toric degeneration of family~$\fmm$ with twelve ordinary double points (cf.~\cite[Table~2]{Gal}). Inside $\Pp^3_x\times\Pp^3_y$, define
\begin{equation}\label{eq:toric}
X_{\mathrm{tor}}:=\{x_0y_0=x_1y_1=x_2y_2=x_3y_3\}.
\end{equation}
On the open locus where the common product is nonzero, the first projection identifies $X_{\mathrm{tor}}$ with the dense torus of $\Pp^3$, and the second projection is coordinatewise inversion. On the boundary, the nonempty coordinate supports $I,J\subseteq\{0,1,2,3\}$ of $x$ and $y$ are disjoint, yielding a stratum of dimension $|I|+|J|-2\leq 2$. Thus the three $(1,1)$-equations form a complete intersection of pure dimension~$3$ whose only irreducible component is the graph closure; generic smoothness on the torus and unmixedness make $X_{\mathrm{tor}}$ integral.

In any boundary chart $x_i=y_j=1$ ($i\neq j$), two of the equations eliminate $x_j$ and $y_i$, while the third becomes $x_ky_k=x_ly_l$ for the remaining two indices $k,l$. This yields an ordinary double point at $(e_i,e_j)$ and no other singularity in the chart. All twelve nodes are Gorenstein terminal, and adjunction gives $-K_{X_{\mathrm{tor}}}=\Oo(1,1)|_{X_{\mathrm{tor}}}$. Deforming the three equations to general bilinear forms produces a Gorenstein smoothing to family~$\fmm$ (since the special equations form a regular sequence, the family is flat near~$0$ by the local criterion of flatness). The two projection classes satisfy the independent intersection numbers \eqref{eq:general-ints}, so Lemma~\ref{lem:pic-specialization}(ii) gives $\rho(X_{\mathrm{tor}})=2$.

The four cubics defining coordinatewise inversion are $f_i:=\prod_{j\neq i}x_j$, whose ideal is $\bigcap_{i<j}(x_i,x_j)$, as is checked on monomials. The linear relations $x_0f_0=x_if_i$ ($1\leq i\leq 3$) yield the Hilbert--Burch matrix
\[
\begin{pmatrix}
x_0 & x_0 & x_0\\
-x_1 & 0 & 0\\
0 & -x_2 & 0\\
0 & 0 & -x_3
\end{pmatrix},
\]
whose signed maximal minors equal the four cubics up to a common sign. Hence $X_{\mathrm{tor}}$ is the blow-up of $\Pp^3$ along the reduced pure ACM curve consisting of the six coordinate lines, with resolution \eqref{eq:hb-res} (and symmetrically for the other projection). The matrix drops to rank~$1$ precisely at the four coordinate vertices.

Finally, the reductive group $G:=((\mathbb{C}^*)^4/\mathbb{C}^*)\rtimes\mathfrak{S}_4$ acts on $X_{\mathrm{tor}}$ by inverse diagonal scalings on the two factors together with simultaneous coordinate permutations. Any proper $G$-invariant integral subvariety of $X_{\mathrm{tor}}$ must miss the dense torus orbit, hence must satisfy $x_iy_i=0$ identically for every~$i$. Irreducibility forces either $x_0$ or $y_0$ to vanish identically, and permutation symmetry then forces an entire coordinate vector to vanish, which is impossible. Consequently, there is no $G$-invariant proper centre on $X_{\mathrm{tor}}$ for any prime divisor over $X_{\mathrm{tor}}$, so Theorem~\ref{thm:val-crit}(i)--(ii) implies K-polystability. By \eqref{eq:rank2-class}, $\Cl(X_{\mathrm{tor}})\cong\ZZ^{1+6+4}=\ZZ^{11}$.
\end{proof}

\section{Nonreduced K-polystable examples}\label{sec:nonreduced}

In this section we prove Theorem~\ref{thm:examples}(ii) and~(iii).

\subsection{A nonreduced rank-two $\Qq$-factorial example}

Let $U:=\Sym^3\mathbb{C}^2$ with coordinates $x=(a,b,c,d)$ representing the binary cubic $az^3+3bz^2w+3czw^2+dw^3$, and consider the $\SL_2$-invariant alternating form
\[
\omega(x,y):=ay_d-3by_c+3cy_b-dy_a.
\]
Define the closed subscheme $X_*\subset\Pp(U)\times\Pp(U)$ by the three symmetric bilinear equations
\begin{equation}\label{eq:Xstar-def}
X_*:=\{([x],[y])\in\Pp(U)\times\Pp(U)\mid \omega(\xi x,y)=0\text{ for all }\xi\in\mathfrak{sl}_2\}.
\end{equation}
Let $T\subset\Pp(U)$ be the twisted cubic parametrizing cubes of linear forms, and let
\[
d_4(a,b,c,d):=a^2d^2-6abcd+4ac^3+4b^3d-3b^2c^2
\]
be the binary cubic discriminant.

\begin{prop}\label{prop:double-tc-geom}
In this notation the following assertions hold.
\begin{enumerate}[(i)]
\item $X_*$ is an integral complete intersection of three $(1,1)$-divisors in $\Pp^3\times\Pp^3$, isomorphic via either projection to $\Bl_Z\Pp^3$, where $Z$ is the locally complete intersection double structure on $T$ cut out by the four cubic partial derivatives of $d_4$, with Hilbert polynomial $6n-2$.
\item $\Sing(X_*)$ is the diagonal copy $T_{\mathrm{diag}}\subset X_*$, along which $X_*$ has analytically $A_1\times\mathbb{C}$ singularities. In particular, $X_*$ is a $\Qq$-factorial Gorenstein canonical Fano threefold with $-K_{X_*}=\Oo(1,1)|_{X_*}$ and $(-K_{X_*})^3=20$.
\item $X_*$ admits a flat complete intersection smoothing to smooth members of Mori--Mukai family~$\fmm$, and $\rho(X_*)=2$.
\end{enumerate}
\end{prop}

\begin{proof}
(i) Evaluating on representatives $zw(z-w)$, $z^2w$, and $z^3$ of the three $\SL_2$-orbits in $\Pp(U)$ shows that the linear map $\xi\mapsto\xi x$ from $\mathfrak{sl}_2$ to $U$ has rank~$3$ outside $T$ and rank~$2$ along $T$. Hence the fibre of $\pi_1\colon X_*\to\Pp(U)$ is a single point off $T$ and a $\Pp^1$ over $T$, so $X_*$ is a complete intersection of pure dimension~$3$ whose unique irreducible component is the graph closure over $\Pp(U)\setminus T$. Being Cohen--Macaulay and generically reduced, $X_*$ is integral.

By $\SL_2$-invariance of $d_4$, we have $d(d_4)_x(\xi x)=0$ for every $\xi\in\mathfrak{sl}_2$. The nondegenerate alternating form $\omega$ identifies this covector with $y=\omega^{-1}\nabla d_4(x)$, which therefore gives the rational map whose graph closure is $X_*$. On the affine chart $a=1$, introduce coordinates $u:=c-b^2$ and $v:=d-3bc+2b^3$; in the coordinates $(b,u,v)$, the restricted discriminant takes the form $f=v^2+4u^3$. By Euler's identity and the invertibility of the coordinate change, the gradient ideal is locally
\[
(f,f_b,f_u,f_v)=(v,u^2).
\]
Since $\nabla d_4$ is nonvanishing away from $T$, transitivity of $\SL_2$ on $T$ shows that the four partial derivatives cut out a locally complete intersection double structure $Z$ everywhere along $T$. The vector of signed maximal minors of \eqref{eq:Xstar-def} and $\omega^{-1}\nabla d_4$ are proportional over the function field; both are cubic vectors with no common divisorial zero, so their ratio is a nonzero constant. As a constant invertible change of basis leaves the ideal unchanged, this identifies $X_*$ with $\Bl_Z\Pp^3$, and the Hilbert--Burch resolution gives $P_Z(n)=6n-2$. Symmetry yields the same description for the second projection.

(ii) Blowing up $(v,u^2)$ in $\bA^3_{b,u,v}$ yields one smooth chart ($v=ru^2$) and one singular chart $vr=u^2$ (with free coordinate $b$), which is analytically $A_1\times\mathbb{C}$ along $u=v=r=0$. Over $x=z^3\in T$ ($b=0$), the fibre in $X_*$ is $\Pp\langle z^3,z^2w\rangle$, and $r=0$ corresponds to the direction of $dv$, which under $\omega$ maps to $y=z^3=x$. By $\SL_2$-equivariance, $\Sing(X_*)=T_{\mathrm{diag}}$. Since $A_1\times\mathbb{C}$ is a quotient singularity, $X_*$ is $\Qq$-factorial and Gorenstein canonical. Adjunction in $\Pp^3\times\Pp^3$ gives $-K_{X_*}=\Oo(1,1)|_{X_*}$ of volume~$20$.

(iii) Deforming the three equations \eqref{eq:Xstar-def} to three general $(1,1)$-forms produces a flat Gorenstein complete intersection smoothing of $X_*$ to family~$\fmm$. Since $X_*$ has rational singularities ($H^1(X_*,\Oo_{X_*})=H^2(X_*,\Oo_{X_*})=0$), Lemma~\ref{lem:pic-specialization}(ii) gives $\rho(X_*)\leq 2$, while the two projection classes $H,L$ are numerically independent; hence $\rho(X_*)=2$.
\end{proof}

\begin{prop}\label{prop:double-tc-kps}
The Fano threefold $X_*$ of Proposition~\ref{prop:double-tc-geom} is K-polystable.
\end{prop}

\begin{proof}
Let $\Bl_T\Pp^3\to\Pp^3$ be the blow-up of $T$ with exceptional divisor $F_1$. On the chart $u=s$, $v=st$, the pullback of $(v,u^2)$ is $s(t,s)$, while on the chart $u=v\gamma$ it is principal. Thus its residual ideal defines a smooth section $\Gamma\subset F_1$ over $T$. Blow up $\Gamma$ to obtain a smooth threefold $W$, and denote by $F$ the strict transform of $F_1$, by $E$ the second exceptional divisor, and by $H$ the hyperplane pullback. The identity $\Ii_Z\Oo_W=\Oo_W(-F-2E)$ induces a crepant morphism $\mu\colon W\to X_*$, with
\[
A:=-K_W=4H-F-2E=\mu^*(-K_{X_*}),\qquad N:=2H-F-E,\qquad A-F=2N.
\]
Explicitly, the second blow-up chart $t=s\alpha$ gives $v=u^2\alpha$, which is the smooth chart of the graph $X_*$. On the singular graph chart $vr=u^2$, the remaining two charts of $W$ are
\[
(t,\beta)\longmapsto (u,v,r)=(t\beta,t^2\beta,\beta),\qquad
(v,\gamma)\longmapsto (v\gamma,v,v\gamma^2),
\]
with $b$ unchanged. These are precisely the $r$- and $v$-charts of the blow-up of $(u,v,r)$, and they cover it because the homogeneous directions satisfy the same quadratic relation. Hence $\mu$ is isomorphic to $\Bl_{T_{\mathrm{diag}}}X_*\to X_*$ with exceptional divisor $F$. In particular, the reductive group $G:=\PGL_2\times\langle\iota\rangle$, where $\iota(x,y)=(y,x)$, lifts to~$W$.

The linear system $|N|$ is the pullback of the base-point-free net of quadrics containing $T$, defining a morphism $W\to\Pp^2$. Since $\Gamma$ is Cartier on $F_1$, we have $F\cong F_1$. On $T\cong\Pp^1$, restricting the two linear syzygies of the three quadrics cutting out $T$ shows that $(\Ii_T/\Ii_T^2)(2H|_T)$ is the quotient of $\Oo_{\Pp^1}^3$ by $\Oo_{\Pp^1}(-2)$ via the three independent binary quadratics, hence splits as $\Oo_{\Pp^1}(1)^{\oplus 2}$. Dualizing gives $N_{T/\Pp^3}\cong\Oo_{\Pp^1}(5)^{\oplus 2}$, so $F\cong\Pp^1_T\times\Pp^1$ with $H|_F=(3,0)$ and $F_1|_{F_1}=(5,-1)$. Since $\mu(F)=T_{\mathrm{diag}}$ on which $\Oo(1,1)|_{T_{\mathrm{diag}}}\cong\Oo_{\Pp^1}(6)$, we obtain
\[
N|_F=(1,1),\qquad A|_F=(6,0),\qquad F|_F=(4,-2),\qquad \Gamma=E|_F=(1,1).
\]
Consequently, $A^3=20$, $A^2F=0$, $AF^2=-12$, $F^3=-16$, $N^3=0$, and $FN^2=(N|_F)^2=2$.

We classify all proper $G$-invariant integral centres on $W$:
\begin{itemize}
\item \emph{Points.} There are no $G$-fixed points because $\PGL_2$ has no fixed points on $\Pp(U)$ (its orbits have dimensions $3,2,1$).
\item \emph{Prime divisors.} The $\PGL_2$-invariant prime divisors on $W$ are $F$, $E$, and the strict transform $\widetilde{D}_4$ of the discriminant $\{d_4=0\}$. Under $\iota$, the divisor $E$ (which projects to $T$ in the first factor) is sent to the divisor projecting to $T$ in the second factor, whose first projection consists of cubics $x$ orthogonal to $\langle z^3,z^2w\rangle$ for some $[z:w]$, i.e., cubics with a double root. Thus $\iota(E)=\widetilde{D}_4$, leaving $F$ as the unique $G$-invariant prime divisor on~$W$.
\item \emph{Integral curves.} Any $G$-invariant integral curve $C\subset W$ must project onto $T$ under both projections to $\Pp(U)$ (the unique $1$-dimensional $\PGL_2$-orbit). Over $x=z^3\in T$, the fibre $\Pp\langle z^3,z^2w\rangle$ meets $T$ only at $x$, so $\mu(C)=T_{\mathrm{diag}}$ and $C\subset F$. Over $[z^3]\in T$, the Borel stabilizer in $\PGL_2$ acts on the normal space $U/\langle z^3,z^2w\rangle=\langle zw^2,w^3\rangle$ by an upper-triangular $2\times 2$ matrix with nontrivial unipotent part and distinct torus weights, leaving $\langle zw^2\rangle$ as its unique fixed line. Hence $\Gamma=F\cap E$ is the unique $\PGL_2$-invariant curve in~$F$.
\end{itemize}

We now verify $\beta_{X_*}(\nu)>0$ in the two remaining cases.
\begin{enumerate}[(1)]
\item \emph{The valuation $\nu=\ord_F$.} For $0\leq x\leq 1$, $A-xF=(1-x)A+2xN$ is nef with cube $(A-xF)^3=20-36x^2+16x^3$. For $x>1$, $(A-xF)\cdot N^2=-2(x-1)<0$ on the moving fibre class $N^2$, so $\vol_W(A-xF)=0$. Integrating yields
\[
S_{X_*}(F)=\frac{1}{20}\int_0^1(20-36x^2+16x^3)\,dx=\frac{12}{20}=\frac{3}{5}<1=A_{X_*}(F).
\]
\item \emph{Centre $\Gamma$ on $W$.} Since $W$ and $F$ are smooth, $\Gamma$ is a smooth section of $F$, and $\mu$ is crepant, the pair $(W,F)$ is plt. Thus for $a:=A_{X_*}(\nu)$ and $b:=\nu(F)>0$, we have $a-b=A_{W,F}(\nu)>0$, and Lemma~\ref{lem:two-filtration}(i) applies.

The moving class $N^2$ rules out nonzero sections of $mA-iF$ for $i>m$. In grade $i$, the leading restriction embeds into $H^0(F,\Oo_F(6m-4i,2i))$. Since $\Gamma\sim(1,1)$, the sum of the dimensions of the order-$\geq k$ subspaces of these ambient spaces is
\[
\sum_{i=0}^m\sum_{k=1}^{2i}(6m-4i-k+1)(2i-k+1)=\frac{m(m+1)(10m^2+8m-3)}{6},
\]
with no contribution for $k>2i$. From the Koszul resolution we have $N_m=(2m+1)(5m^2+5m+3)/3$, and
\[
\sum_{i=0}^m(6m-4i+1)(2i+1)-N_m=m(2m+1).
\]
This difference is the sum of the codimensions of the actual leading images inside the ambient spaces; intersecting with an order subspace reduces the dimension by at most the same codimension in each degree, so the error in the double sum is at most $2m^2(2m+1)=O(m^3)$. Dividing by $mN_m$ and letting $m\to\infty$ gives
\[
U_\Gamma=\frac{1}{2},\qquad S_{X_*}(\nu)\leq\frac{3}{5}b+\frac{1}{2}(a-b)<a.
\]
\end{enumerate}
By Theorem~\ref{thm:val-crit}, $X_*$ is K-polystable.
\end{proof}

\subsection{A nonreduced rank-one example via a double cover}

Let $R\subset Q=\Pp^1_u\times\Pp^1_v\subset\Pp^3$ be a smooth curve of bidegree $(1,2)$ (a twisted cubic), and let $Z:=2R$ as a Cartier divisor on $Q$ of bidegree $(2,4)$. Set $p\colon Y:=\Bl_Z\Pp^3\to\Pp^3$ and $g\colon Y\to X:=\Amod{Y}$.

\begin{prop}\label{prop:double-r-geom}
In this notation the following assertions hold.
\begin{enumerate}[(i)]
\item $Y$ is a Gorenstein canonical weak Fano threefold, smooth near the strict transform $F\cong Q$ of $Q$, and $g\colon Y\to X$ is a crepant contraction of $F$ along a ruling to a smooth conic on a $\Qq$-factorial Gorenstein canonical Fano threefold $X$ of volume $20$ with $\Cl(X)\cong\ZZ\oplus\ZZ/2\ZZ$ and $\rho(X)=1$.
\item $X$ admits a Gorenstein smoothing to smooth members of Mori--Mukai family~$\fmm$.
\end{enumerate}
\end{prop}

\begin{proof}
(i) In local coordinates transverse to $R$, write $Q=\{z=0\}$ and $\Ii_Z=(z,r^2)$. The blow-up has a smooth chart $z=wr^2$ containing $F=\{w=0\}$ and a singular chart $zw=r^2$ having an $A_1\times\mathbb{C}$ singularity along a smooth curve. Hence $Y$ is Gorenstein canonical and smooth near $F$. The Cartier exceptional scheme $E$ is a $\Pp^1$-bundle over $Z$ with $-E$ relatively tautological; its reduced divisor $E_0$ is the corresponding $\Pp^1$-bundle over $R$, and as a Weil cycle $E=2E_0$ (as is seen at $r=0$ in the smooth chart). Computing the local Jacobian and restricting to $F$ yields
\[
-K_Y=4H-E=2H+F,\qquad F|_F=(0,-2),\qquad (-K_Y)|_F=(2,0).
\]
Since both $Y$ and $\Pp^3$ have rational singularities, a common resolution and the Leray spectral sequence give $R^ip_*\Oo_Y=0$ for $i>0$, and hence $H^1(Y,2H)=0$. The subsystem $F+|2H|$ together with the surjectivity of restriction to $F$ implies global generation of $|-K_Y|$ and birationality away from $F\cup E$; any contracted curve not contained in $F$ would have to lie in a fibre of $p$, where $-E$ is ample. The Stein factorization argument of Proposition~\ref{prop:ex1-geom} therefore shows that $g\colon Y\to X$ is a crepant contraction of $F$ to a smooth conic with $(-K_X)^3=20$. Removing $E_0$ from $Y$ leaves $\Pp^3\setminus R$, and $E_0$ has infinite order in $\Cl(Y)$ by intersecting $E$ with a fibre of $p$. Excising the contracted divisor $F$ then gives
\[
\Cl(X)=(\ZZ H\oplus\ZZ E_0)/\ZZ(2H-2E_0)\cong\ZZ\oplus\ZZ/2\ZZ,
\]
so $X$ is $\Qq$-factorial with $\rho(X)=1$.

(ii) Since $Z\subset Q\subset\Pp^3$ are regular immersions, we have the exact normal bundle sequence
\[
0\longrightarrow\Oo_Z(2,4)\longrightarrow N_{Z/\Pp^3}\longrightarrow\Oo_Z(2,2)\longrightarrow 0.
\]
From $0\to\Oo_Q\to\Oo_Q(2,4)\to\Oo_Z(2,4)\to 0$ we obtain $H^1(Z,\Oo_Z(2,4))=0$ and $h^0(Z,\Oo_Z(2,4))=15-1=14$. From $0\to\Oo_Q(0,-2)\to\Oo_Q(2,2)\to\Oo_Z(2,2)\to 0$, using $h^0(\Oo_Q(0,-2))=0$, $h^1(\Oo_Q(0,-2))=1$, $h^2(\Oo_Q(0,-2))=0$, and $h^0(\Oo_Q(2,2))=9$, we obtain $H^1(Z,\Oo_Z(2,2))=0$ and $h^0(Z,\Oo_Z(2,2))=9+1=10$. Hence $H^1(Z,N_{Z/\Pp^3})=0$ and $h^0(Z,N_{Z/\Pp^3})=24$, so $\operatorname{Hilb}_{6n-2}(\Pp^3)$ is smooth of dimension $24$ at $[Z]$. Every neighbourhood of $[Z]$ contains smooth $(2,4)$ curves on $Q$, and hence (by the proof of Proposition~\ref{prop:ex1-smooth}) smooth curves lying on no quadric. Picking a smooth pointed curve $(T,0)$ through $[Z]$ with general point in that open set, the universal family $\Zz\subset\Pp^3\times T$ is locally cut out by a regular sequence of length~$2$ by the lifting argument in Proposition~\ref{prop:ex1-smooth}. Consequently, every quotient $\Ii_\Zz^j/\Ii_\Zz^{j+1}$ is locally free on the flat family $\Zz$, so every $\Oo_{\Pp^3\times T}/\Ii_\Zz^j$ is flat over $T$ and the central fibre of the Rees algebra coincides with the Rees algebra of $\Ii_Z$ (even though $Z$ is nonreduced). Taking the relative anticanonical model as in Proposition~\ref{prop:ex1-smooth} yields a Gorenstein smoothing of $X$ in family~$\fmm$.
\end{proof}

\begin{prop}\label{prop:double-r-kps}
The Fano threefold $X$ of Proposition~\ref{prop:double-r-geom} admits a quasi-\'etale double cover $\widehat{X}\to X$ with $\widehat{X}\cong V_5$ \textup{(}the smooth quintic del Pezzo threefold\textup{)}. In particular, $X$ is K-polystable.
\end{prop}

\begin{proof}
Write $Q=\{q(x)=0\}$ and let $\widehat{P}\subset\Pp^4_{[x_0:x_1:x_2:x_3:\tau]}$ be the smooth quadric $\tau^2=q(x)$. Projection onto $x$ defines the double cover $\sigma\colon\widehat{P}\to\Pp^3$ branched along $Q$, with $\widehat{H}:=\sigma^*\Oo_{\Pp^3}(1)=\Oo_{\widehat{P}}(1)$ and ramification surface $Q':=\{\tau=0\}\cong Q$. Blow up $R\subset Q'$ to obtain $\hat p\colon\widehat{Y}\to\widehat{P}$ with exceptional divisor $\widehat{E}$; keep the symbol $\widehat{H}$ for its pullback to $\widehat{Y}$, and denote by $\widehat{F}\sim\widehat{H}-\widehat{E}$ the strict transform of $Q'$.

Locally $z=t^2$ and the covering involution sends $t\mapsto -t$. On the chart $(r,\alpha=t/r)$ of the blow-up of $(t,r)$, the involution acts as reflection across $\alpha=0$ (which is $\widehat{F}$), with quotient coordinates $w=\alpha^2$ and $z=wr^2$. On the other chart $(t,\beta=r/t)$, the action is $(t,\beta)\mapsto(-t,-\beta)$, with invariants $z=t^2$, $r=t\beta$, $w=\beta^2$ satisfying $zw=r^2$ and fixed locus $\{t=\beta=0\}$ of codimension~$2$. These charts glue to the quotient morphism $\pi\colon\widehat{Y}\to Y$, whose unique divisorial fixed component is $\widehat{F}$ with $\pi^*F=2\widehat{F}$, giving
\[
\pi^*(-K_Y)=2\widehat{H}+2\widehat{F}=2M,\qquad M:=2\widehat{H}-\widehat{E}=\widehat{H}+\widehat{F}.
\]

From the exact sequence
\[
0\longrightarrow\Oo_{\widehat{P}}(1)\xrightarrow{\ \cdot\tau\ }\Ii_{R/\widehat{P}}(2)\longrightarrow\Oo_{Q'}(1,0)\longrightarrow 0
\]
and $H^1(\widehat{P},\Oo_{\widehat{P}}(1))=0$, we see that the full ruling pencil on $Q'$ lifts to global sections of $\Ii_{R/\widehat{P}}(2)$. Together with $\tau\,H^0(\widehat{P},\Oo_{\widehat{P}}(1))$, these lifts generate $\Ii_{R/\widehat{P}}(2)$ because both outer terms are globally generated; hence $|M|$ is base-point-free.

\medskip
\noindent\emph{Step 1: Birationality and the contraction upstairs.}
Since $\sigma_*\Oo_{\widehat{P}}=\Oo_{\Pp^3}\oplus\Oo_{\Pp^3}(-1)$, the complete linear system $|\widehat{H}|$ is $5$-dimensional:
\[
H^0(\widehat{Y},\widehat{H})=H^0(\widehat{P},\Oo_{\widehat{P}}(1))=\sigma^*H^0(\Pp^3,\Oo_{\Pp^3}(1))\oplus\mathbb{C}\tau.
\]
The four invariant sections define $\sigma\circ\hat p$, and adjoining the anti-invariant section $\tau$ recovers $\hat p$ followed by the quadric embedding $\widehat{P}\hookrightarrow\Pp^4$. Multiplication by the defining section of $\widehat{F}$ embeds $H^0(\widehat{Y},\widehat{H})$ into $H^0(\widehat{Y},M)$, leaving the ratios $x_i/x_0$ ($1\leq i\leq 3$) and $\tau/x_0$ unchanged on a dense open subset. Since these ratios generate $\mathbb{C}(\widehat{Y})$, the linear system $|M|$ is birational onto its image.

By Proposition~\ref{prop:double-r-geom}, we have $2M=(g\circ\pi)^*(-K_X)$ and $(2M)^3=2(-K_X)^3=40$. Since $\pi$ is finite and maps $\widehat{F}$ isomorphically onto $F$, the curves of $M$-degree~$0$ are precisely the rulings $\ell$ of $\widehat{F}\to\Pp^1_u$, with $M|_{\widehat{F}}=(1,0)$ and $\widehat{F}|_{\widehat{F}}=(0,-1)$. Let $\hat g\colon\widehat{Y}\to\widehat{X}$ be the connected part of the Stein factorization of $\phi_{|M|}$, with $M=\hat g^*\widehat{M}$ for an ample Cartier divisor $\widehat{M}$. Because a graded ring and its second Veronese subring have the same $\Proj$, $\hat g$ is also the connected part of the Stein factorization of $g\circ\pi$, inducing a finite double cover $\bar\pi\colon\widehat{X}\to X$ whose involution comes from the quadratic function field extension and normality. Since $|M|_{\widehat{F}}|$ is the full ruling pencil, every positive-dimensional reduced fibre of $\hat g$ is a single ruling $\ell\cong\Pp^1$; connectedness excludes additional isolated points, so $\hat g$ is an isomorphism away from $\hat g(\widehat{F})$. As in Proposition~\ref{prop:ex1-geom}, the ruling pencil embeds its base as a smooth curve $\widehat{B}\subset\widehat{X}$. Because $M-\widehat{F}\sim\widehat{H}$ is globally generated, Lemma~\ref{lem:reduced-centre} yields $\widehat{Y}\times_{\widehat{X}}\widehat{B}=\widehat{F}$; in particular, the scheme-theoretic fibre over every point of $\widehat{B}$ is the corresponding reduced ruling.

\medskip
\noindent\emph{Step 2: Smoothness of $\widehat{X}$ via the completed local ring.}
Fix a ruling $\ell$ with image $y:=\hat g(\ell)\in\widehat{B}$, and write $\mathfrak{m}:=\mathfrak{m}_y$ and $I:=\Ii_{\ell/\widehat{Y}}$. The normal bundle exact sequence
\[
0\longrightarrow\Oo_\ell\longrightarrow N_{\ell/\widehat{Y}}\longrightarrow\Oo_\ell(-1)\longrightarrow 0
\]
splits since $H^1(\ell,\Oo_\ell(1))=0$. Working over the local ring at $y$, the scheme-theoretic fibre calculation gives $\mathfrak{m}\Oo_{\widehat{Y}}=I$ (so the $\mathfrak{m}$-adic and $I$-adic filtrations coincide; note that even the reduced fibre calculation would give cofinality $I^{dn}\subseteq\mathfrak{m}^n\Oo_{\widehat{Y}}\subseteq I^n$ for a uniform $d$ by Noetherianity and quasi-compactness). Since $\hat g_*\Oo_{\widehat{Y}}=\Oo_{\widehat{X}}$, the theorem on formal functions \cite[Tag~\stackstag{02O7}]{Stacks} identifies the completed local ring $R_y:=\widehat{\Oo}_{\widehat{X},y}$ and its kernel filtration as
\[
R_y=\varprojlim_n H^0(\Oo_{\widehat{Y}}/I^n),\qquad F^nR_y:=\ker\bigl(R_y\to H^0(\Oo_{\widehat{Y}}/I^n)\bigr),
\]
with $F^0R_y:=R_y$. Because $\ell\hookrightarrow\widehat{Y}$ is a regular immersion, $I^n/I^{n+1}\cong\Sym^n(\Oo_\ell\oplus\Oo_\ell(1))$, every summand of which has vanishing $H^1$. The exact sequences of successive thickenings therefore have surjective transition maps on $H^0$, so the projections from the inverse limit are surjective as well. Hence the filtration $\{F^nR_y\}$ is complete, separated, and multiplicative, with associated graded algebra
\[
\gr_F R_y=\bigoplus_{n\geq 0}H^0\bigl(\ell,\Sym^n(\Oo_\ell\oplus\Oo_\ell(1))\bigr)\cong\mathbb{C}[x_0,x_1,x_2],
\]
where $x_0$ spans the trivial summand and $x_1,x_2$ form a basis of $H^0(\ell,\Oo_\ell(1))$.

Lifting $x_0,x_1,x_2$ to $F^1R_y$ defines a continuous homomorphism $\mathbb{C}[[X_0,X_1,X_2]]\to R_y$. The lowest nonzero homogeneous term of any power series survives in $\gr_F R_y$, proving injectivity; conversely, matching terms degree by degree and using completeness and separatedness gives surjectivity (and identifies $F^nR_y$ with the image of $(X_0,X_1,X_2)^n$). Thus $R_y$ is regular, proving that $\widehat{X}$ is smooth. In particular, $\Bl_{\widehat{B}}\widehat{X}$ is smooth; since $-\widehat{F}$ has degree~$1$ on every contracted ruling, it is $\hat g$-ample, so Lemma~\ref{lem:reduced-centre} identifies $\hat g$ with $\Bl_{\widehat{B}}\widehat{X}\to\widehat{X}$.

\medskip
\noindent\emph{Step 3: Identification with $V_5$ and K-polystability.}
Any divisorial fixed component of the involution on $\widehat{X}$ would have a divisorial strict transform on $\widehat{Y}$ distinct from $\widehat{F}$, which is excluded by the local chart calculation above; hence $\bar\pi\colon\widehat{X}\to X$ is quasi-\'etale. On $\widehat{Y}$ we have $-K_{\widehat{Y}}=3\widehat{H}-\widehat{E}=2M-\widehat{F}$, so pushing forward yields $-K_{\widehat{X}}\sim 2\widehat{M}$ with $\widehat{M}^3=M^3=5$. Pullback embeds $\Pic(\widehat{X})$ into $\Pic(\widehat{Y})=\ZZ\widehat{H}\oplus\ZZ\widehat{E}$; since $\widehat{F}\cdot\ell=-1$, the subgroup orthogonal to $\ell$ has rank~$1$, and $\widehat{M}$ is primitive because $\widehat{M}^3=5$. The exact sequence used to generate $|M|$ gives $h^0(\widehat{X},\widehat{M})=h^0(\widehat{Y},M)=5+2=7$, so $(\widehat{X},\widehat{M})$ has $\Delta$-genus $3+5-7=1$ and degree~$5$. By Fujita's classification \cite{Fuj81}, $\widehat{X}$ is isomorphic to the smooth quintic del Pezzo threefold $V_5$. For a maximal compact subgroup of $\Aut(V_5)$, the equivariant $\alpha$-invariant equals $5/6>3/4$, which yields a K\"ahler--Einstein metric by \cite[Theorems~1.10 and~1.17]{CS09} and hence K-polystability by \cite[Theorem~1.1]{Ber16}. Applying Theorem~\ref{thm:local-vol}(iv) to the Galois quasi-\'etale cover $\bar\pi\colon\widehat{X}\to X$ concludes the proof that $X$ is K-polystable.
\end{proof}

\begin{rem}\label{rem:nonreduced-fibre}
Both examples in this section illustrate the distinction between the total centre of a smoothing and its central fibre. Any flat family over a smooth integral curve with reduced generic fibre has reduced total space (any nilpotent element vanishes upon localizing at the generic point, and flatness precludes base torsion). For $X_*$, the family of maximal minors in the complete intersection smoothing has height~$2$ on both the special and general fibres, so the relative Hilbert--Burch complex resolves a flat family after shrinking the base; for the rank-one example, one uses the Hilbert family of Proposition~\ref{prop:double-r-geom}. In both cases the total space of the family of centres is reduced, while its central fibre is nonreduced.
\end{rem}

\section{A K-polystable rank-two limit with embedded points}\label{sec:embedded}

In this final section we prove Theorem~\ref{thm:examples}(iv), showing that purity of the blow-up centre can fail even for a terminal K-polystable rank-two limit once $\Qq$-factoriality is dropped.

\subsection{Geometry and smoothing of $X_\circ$}

On $\Pp^3$ with homogeneous coordinates $[X_1:X_2:X_3:t]$ and distinguished point $o:=[0:0:0:1]$, set
\begin{equation}\label{eq:Xcirc-ideal}
q:=tX_3+X_1^2,\qquad c:=tX_2^2+X_3^3,\qquad I:=(X_1q,X_2q,X_3q,c).
\end{equation}
Since $q$ is irreducible and does not divide $c$, while $q(o)=0$ and $c\in\mathfrak{m}_o^2$, the quotient calculation in the proof of Proposition~\ref{prop:coprime-cubics} shows that $V(I)$ is the $(2,3)$ complete intersection $V(q,c)$ together with an embedded point of length~$1$ at $o$, with Hilbert polynomial $6n-2$. Put $X_\circ:=\Bl_{V(I)}\Pp^3$.

To study $X_\circ$, write $u=(x,y,z)$ for homogeneous coordinates on $\Pp^2$. On two copies of $\Bl_o\Pp^3=\Pp_{\Pp^2}(\Oo\oplus\Oo(-1))$, use coordinates $[su:t]$ and $[vu:w]$, and on the smooth fourfold fibre product $\Ff:=\Bl_o\Pp^3\times_{\Pp^2}\Bl_o\Pp^3$, denote by $H,L$ the hyperplane pullbacks from the two copies of $\Pp^3$ and by $B$ the pullback of $\Oo_{\Pp^2}(1)$, so that $s,t,v,w$ have classes $H-B,H,L-B,L$, respectively. Define the hypersurface $W\in|H+L+B|$ in $\Ff$ by
\begin{equation}\label{eq:W-eq}
R:=twz+swx^2+tvy^2+svz^3=0.
\end{equation}

\begin{prop}\label{prop:emb-geom}
In this notation the following assertions hold.
\begin{enumerate}[(i)]
\item $W$ is an integral Gorenstein terminal threefold whose singular locus consists of two isolated $A_3$ hypersurface singularities \textup{(}locally $ab=z^4-y^2$\textup{)} lying over $[1:0:0]$ \textup{(}at $s=w=0$\textup{)} and $[0:1:0]$ \textup{(}at $t=v=0$\textup{)} in $\Pp^2$.
\item The natural projection $h\colon W\to\Pp^3_X\times\Pp^3_Y$ maps $W$ onto $X_\circ$, is an isomorphism away from $(o,o)$, and contracts precisely the smooth rational curve $\Gamma:=\{s=v=z=0\}\subset W_{\mathrm{reg}}$ to an ordinary double point of $X_\circ$ at $(o,o)$.
\item $X_\circ$ is a Gorenstein terminal, non-$\Qq$-factorial Fano threefold with $-K_W=H+L=h^*(-K_{X_\circ})$, $-K_{X_\circ}=\Oo(1,1)|_{X_\circ}$ very ample, and $(-K_{X_\circ})^3=20$.
\end{enumerate}
\end{prop}

\begin{proof}
(i) Rewrite \eqref{eq:W-eq} in bilinear form as
\[
R=\begin{pmatrix}t & s\end{pmatrix}\begin{pmatrix}z & y^2\\ x^2 & z^3\end{pmatrix}\begin{pmatrix}w\\ v\end{pmatrix}=0.
\]
Since the $2\times 2$ matrix never vanishes on $\Pp^2$, every fibre of $W\to\Pp^2$ is a $(1,1)$-curve in $\Pp^1\times\Pp^1$: the general fibre is smooth and integral, while over the discriminant $\Delta_{\mathrm{disc}}=\{z^4-x^2y^2=0\}$ it degenerates to a pair of lines meeting transversely. Any irreducible component lying over a proper closed subset of $\Pp^2$ would have dimension at most~$2$; hence $W$ is irreducible and generically reduced, and therefore integral by unmixedness. Near a node of a fibre, an invertible matrix entry allows row and column operations bringing the equation to the form $ab+(\text{unit})\det=0$ in local fibre coordinates $a,b$. Consequently, the only singular points of $W$ lie over the two intersection points of the conics $z^2=\pm xy$.

At $x=t=v=1$, the equation becomes $(s+z)(w+z^3)=z^4-y^2$, with isolated singularity at $s=w=y=z=0$ (and symmetrically in the other chart). These are terminal hypersurface singularities: blowing up the origin in $ab+y^2=z^4$ has discrepancy $3-2=1$ by adjunction, and its only remaining singularity lies at the vertex of the tangent quadric, where the $z$-chart has equation $a'b'+(y')^2=z^2$, an ordinary double point; blowing up this node has discrepancy~$1$ and resolves the germ, so both exceptional prime divisors have positive discrepancy.

(ii) Where the coefficients do not both vanish, solving $R=0$ gives $[v:w]=[tz+sx^2:-(ty^2+sz^3)]$. Since $X=su$, $q=s(tz+sx^2)$, and $c=s^2(ty^2+sz^3)$, this reads
\[
[vu:w]=[X_1q:X_2q:X_3q:-c]
\]
on a dense open subset. By integrality and properness, $h(W)$ is the graph closure, namely $X_\circ$. Outside $(o,o)$, at least one of $X,Y$ is nonzero and its direction regularly recovers $[x:y:z]$; these inverse morphisms glue on the overlap, so $h$ is an isomorphism away from $(o,o)$. Over $(o,o)$ we have $s=v=0$ and may set $t=w=1$, leaving $z=0$, which defines $\Gamma\cong\Pp^1_{[x:y]}$. On both direction charts along $\Gamma$, we have $\partial R/\partial z=1$, so $\Gamma\subset W_{\mathrm{reg}}$.

Near $(o,o)$ in the affine chart $t=w=1$ of $\Pp^3_X\times\Pp^3_Y$, multiplying $R=0$ by $s$ and by $v$ and using proportionality of $(X_1,X_2)$ and $(Y_1,Y_2)$ yields the three equations
\begin{gather*}
X_3+X_1^2+X_2Y_2+X_3^2Y_3=0,\qquad Y_3+X_1Y_1+Y_2^2+X_3Y_3^2=0,\\
X_1Y_2-X_2Y_1=0.
\end{gather*}
By the implicit function theorem, the first two equations analytically eliminate $X_3$ and $Y_3$, leaving the third equation as a three-dimensional ordinary double point. Since its local ring is a $3$-dimensional domain, any nonzero proper ideal would cut down the dimension; as the closed subgerm $X_\circ$ has dimension~$3$, it coincides scheme-theoretically with this ordinary double point.

(iii) Since the relative canonical class of $\Bl_o\Pp^3\to\Pp^2$ is $-2H+B$ and $K_{\Pp^2}=-3B$, we have $K_\Ff=-2H-2L-B$, and adjunction gives $-K_W=(H+L)|_W$. By~(i) and~(ii), $X_\circ$ is normal and Gorenstein terminal, and $h$ is small; pushing forward and pulling back yields $-K_{X_\circ}=\Oo(1,1)|_{X_\circ}$ (which is very ample) and $-K_W=h^*(-K_{X_\circ})$. On $\Ff$, the relations $H^2=HB$, $L^2=LB$, $B^3=0$, and $HLB^2=1$ intersected with $[W]=H+L+B$ give
\begin{equation}\label{eq:W-ints}
H^3=L^3=1,\quad H^2L=HL^2=3,\quad A^3=20,\quad A^2B=8,\quad AB^2=2,\qquad A:=H+L
\end{equation}
on $W$. Since $h$ is a nontrivial small projective birational morphism, $X_\circ$ is not $\Qq$-factorial by Lemma~\ref{lem:pic-specialization}(i).
\end{proof}

\begin{lem}[Flat closure]\label{lem:flat-closure}
Let $(T,0)$ be a smooth pointed integral curve and let $P$ be a projective variety equipped with an ample line bundle $D$. Let $\mathcal{V}^\circ\subset P\times(T\setminus\{0\})$ be a nonempty closed subscheme, flat over $T\setminus\{0\}$. Then its scheme-theoretic closure $\mathcal{V}\subset P\times T$ is flat over $T$. Moreover, if the support of $\mathcal{V}_0$ is contained in an integral closed subscheme $V\subset P$ having the same Hilbert polynomial with respect to $D$ as the general fibre, then $\mathcal{V}_0=V$ as schemes.
\end{lem}

\begin{proof}
Work locally at $0\in T$ with uniformizer $\varepsilon$. On every affine open subset, the closure ideal is the contraction of the ideal after inverting $\varepsilon$, so the quotient injects into its localization and is torsion-free over the discrete valuation ring $\Oo_{T,0}$, hence flat. Constancy of the Hilbert polynomial gives $\dim\mathcal{V}_0=\dim V$, so irreducibility of $V$ forces $(\mathcal{V}_0)_{\mathrm{red}}=V$. The kernel of $\Oo_{\mathcal{V}_0}\twoheadrightarrow\Oo_V$ has zero Hilbert polynomial with respect to $D$; since its sufficiently high twists are globally generated with vanishing higher cohomology, the kernel vanishes.
\end{proof}

\begin{prop}\label{prop:emb-smooth}
The Fano threefold $X_\circ$ admits a Gorenstein smoothing to smooth members of Mori--Mukai family~$\fmm$, satisfies $\rho(X_\circ)=2$, and has an embedded point of length~$1$ in the blow-up centre for both projections.
\end{prop}

\begin{proof}
Set $P:=\Pp^3_X\times\Pp^3_Y$ with polarization $\Oo_P(1,1)$, and write $X=(X_1,X_2,X_3)$ and $Y=(Y_1,Y_2,Y_3)$. For a general triple $G_2$ of $(1,1)$-forms, consider the pencil of triples
\begin{equation}\label{eq:perturb}
X\times Y+\varepsilon G_1+\varepsilon^2 G_2=0,\qquad G_1:=(X_1w,\,tY_2,\,tw+X_3Y_3).
\end{equation}
The locus of triples of bilinear forms cutting out a smooth $3$-dimensional complete intersection in $P$ is open, and the projective curve $[\lambda^2(X\times Y)+\lambda\mu G_1+\mu^2 G_2]$ meets it at $[\lambda:\mu]=[0:1]$. Shrinking $\bA^1_\varepsilon$ ($\varepsilon=\mu/\lambda$) to an open neighbourhood $T$ of~$0$ therefore gives a smooth family over $T^\circ:=T\setminus\{0\}$ of $(1,1)^3$ complete intersections in family~$\fmm$. Let $\Xx\subset P\times T$ be its scheme-theoretic closure; by Lemma~\ref{lem:flat-closure}, $\Xx$ is flat over $T$, so multiplication by $\varepsilon$ on $\Oo_\Xx$ is injective.

Consequently, the dot products of \eqref{eq:perturb} with $X$ and $Y$ can be divided by $\varepsilon$ on $\Xx$. Restricting to the central fibre $\Xx_0$ yields the equations
\[
X\times Y=0,\qquad X\cdot G_1=Y\cdot G_1=0.
\]
At any closed point with $(X,Y)\neq(0,0)$, writing $X=su$ and $Y=vu$ turns the two dot products into $sR$ and $vR$, respectively; whether $s=0$, $v=0$, or both are nonzero, we obtain $R=0$. The remaining point $(o,o)$ lies in $h(\Gamma)\subset X_\circ$. Hence $\Supp(\Xx_0)\subseteq X_\circ$ (without needing to analyze nilpotents at $(o,o)$).

We now compare Hilbert polynomials. Write $A=H+L$ as in \eqref{eq:W-ints}. For $m\geq 1$, push forward the short exact sequence
\[
0\longrightarrow\Oo_\Ff\bigl((m-1)(H+L)-B\bigr)\xrightarrow{\ \cdot R\ }\Oo_\Ff\bigl(m(H+L)\bigr)\longrightarrow\Oo_W(mA)\longrightarrow 0
\]
along $\pi\colon\Ff\to\Pp^2$. Since $\pi_*\Oo_\Ff(mH+mL)=\bigoplus_{i,l=0}^m\Oo_{\Pp^2}(i+l)$ (with fibre basis $s^it^{m-i}v^lw^{m-l}$), both ambient sheaves have vanishing higher direct images, and $H^1(\Pp^2,\Oo_{\Pp^2}(d))=0$ for all $d\in\ZZ$. Using $h_*\Oo_W=\Oo_{X_\circ}$, we obtain
\begin{equation}\label{eq:emb-hilb}
\begin{aligned}
h^0(X_\circ,\Oo(m,m))=h^0(W,mA)
&=\sum_{i,l=0}^m\binom{i+l+2}{2}-\sum_{i,l=0}^{m-1}\binom{i+l+1}{2}\\
&=\frac{10}{3}m^3+5m^2+\frac{11}{3}m+1.
\end{aligned}
\end{equation}
On the general fibre, the Koszul resolution twisted by $\Oo_P(m,m)$ gives the same Hilbert polynomial $\sum_{j=0}^3(-1)^j\binom{3}{j}\binom{m-j+3}{3}^2$. By Lemma~\ref{lem:flat-closure}, $\Xx_0=X_\circ$ scheme-theoretically, including at $(o,o)$. Since all fibres of the flat family $\Xx\to T$ are Gorenstein, this is a Gorenstein smoothing.

The two projection classes are numerically independent by \eqref{eq:W-ints}, while Lemma~\ref{lem:pic-specialization}(ii) gives $\rho(X_\circ)\leq 2$, hence $\rho(X_\circ)=2$. Finally, the involution
\[
([X_1:X_2:X_3:t],[Y_1:Y_2:Y_3:w])\longmapsto ([Y_2:Y_1:Y_3:w],[X_2:X_1:X_3:t]),
\]
induced by $(x,y,s,v,t,w)\mapsto(y,x,v,s,w,t)$ on $W$, exchanges the two projections, showing that both blow-up centres have the same embedded-point type.
\end{proof}

\subsection{Invariant centres and divisor estimates}

Let $G\subset\Aut(W)$ be the reductive group generated by
\begin{equation}\label{eq:G-emb}
\begin{gathered}
(x,y,t,w)\longmapsto(\lambda x,\lambda^{-1}y,\lambda^2 t,\lambda^{-2}w)\quad(\lambda\in\mathbb{C}^*),
\qquad x\longmapsto -x,\qquad y\longmapsto -y,\\
\tau\colon(x,y,s,v,t,w)\longmapsto(y,x,v,s,w,t),
\end{gathered}
\end{equation}
fixing all unlisted coordinates. Since the finite subgroup generated by the signs and $\tau$ normalizes the one-dimensional torus, $G$ is reductive. Every generator preserves $R$ and $\Gamma$ and acts on $\Pp^3_X\times\Pp^3_Y$, hence descends to $X_\circ$. Put $A:=-K_W=H+L$. For any nonzero effective Cartier divisor class $D$ on $W$, set
\[
\mathsf{J}(D):=\frac{1}{20}\int_0^\infty\vol_W(A-xD)\,dx.
\]
This invariant depends only on the numerical class of $D$, coincides with $S_{X_\circ}(\ord_D)$ for any prime Cartier divisor $D$ (since $h$ is crepant), and satisfies $\mathsf{J}(D)\leq\mathsf{J}(D')$ whenever $D-D'$ is linearly equivalent to an effective divisor.

\begin{lem}\label{lem:emb-centres}
The action of $G$ on $W$ has the following properties.
\begin{enumerate}[(i)]
\item There is no $G$-fixed point on $W$.
\item The only $G$-invariant integral curves on $W$ are the fibre $C_r$ over $r:=[0:0:1]\in\Pp^2$ and the two curves
\[
\Gamma=\{z=s=v=0\},\qquad \Gamma_0=\{z=t=w=0\}.
\]
\item Every $G$-invariant prime divisor $D$ on $W$ is Cartier of class $aA+bB$ with $a,b\in\ZZ$. At least one of $D-B$ and $D-(A-B)$ is linearly equivalent to an effective divisor, and
\[
\mathsf{J}(A-B)=\frac{3}{8}.
\]
\end{enumerate}
\end{lem}

\begin{proof}
(i)--(ii) On $\Pp^2_{[x:y:z]}$, the torus fixes $[1:0:0]$, $[0:1:0]$, and $r=[0:0:1]$, while $\tau$ swaps the first two, leaving $r$ as the unique $G$-fixed point. Its fibre $C_r=\{tw+sv=0\}\subset\Pp^1\times\Pp^1$ is a smooth $(1,1)$-curve whose two torus-fixed points ($t=v=0$ and $s=w=0$) are exchanged by $\tau$. Hence $W$ has no $G$-fixed points.

The torus-invariant integral curves in $\Pp^2$ are $\{x=0\}$, $\{y=0\}$, $\{z=0\}$, and $\{xy=\lambda_0z^2\}$ ($\lambda_0\in\mathbb{C}^*$). Since $\tau$ swaps $\{x=0\}$ and $\{y=0\}$ while $x\mapsto -x$ moves $\{xy=\lambda_0z^2\}$, the line $\{z=0\}$ is the unique $G$-invariant integral curve in $\Pp^2$. Thus any $G$-invariant integral curve $C\subset W$ either equals $C_r$ or dominates $\{z=0\}$, where $R=0$ reduces to $swx^2+tvy^2=0$. On the open subset $U_0:=\{xystvw\neq 0\}\cap\{z=0\}\cap W$, the rational function $\phi:=t^2y/(s^2x^3)$ is well-defined (invariant under $(x,y,s,t)\mapsto(\mu x,\mu y,\mu^{-1}s,t)$ and $(s,t)\mapsto(\alpha s,\alpha t)$) and constant along torus orbits. If $C$ met $U_0$, then $C\cap U_0$ would be a torus orbit on which $\phi$ takes a nonzero constant value, which is negated by $x\mapsto -x$, a contradiction. Outside $U_0$, the condition $stvw=0$ together with $swx^2+tvy^2=0$ over a general point of $\{z=0\}$ forces either $s=v=0$ ($\Gamma$) or $t=w=0$ ($\Gamma_0$).

(iii) The first projection $W\to\Bl_o\Pp^3$ is the blow-up of the complete intersection curve $C_1:=\{tz+sx^2=ty^2+sz^3=0\}\subset\Bl_o\Pp^3$. Because the matrix $\begin{psmallmatrix}z & x^2\\ y^2 & z^3\end{psmallmatrix}$ has rank~$1$ everywhere along $\Delta_{\mathrm{disc}}=Q_+\cup Q_-$ ($Q_\pm:=\{z^2=\pm xy\}$), its kernel $[t:s]$ varies regularly, identifying $C_1\xrightarrow{\sim}Q_+\cup Q_-$ with two reduced irreducible components $C_+,C_-$. Let $E_+,E_-$ be the corresponding exceptional prime divisors on $W$ (both appearing with multiplicity~$1$, with no surface fibres over $Q_+\cap Q_-$). Reading off $[v:w]=[tz+sx^2:-(ty^2+sz^3)]$ gives
\[
\Cl(W)=\ZZ H\oplus\ZZ B\oplus\ZZ E_+\oplus\ZZ E_-,\qquad L=H+2B-E_+-E_-.
\]
The involution $x\mapsto -x$ exchanges $E_+$ and $E_-$, while $\tau$ fixes $B$ and exchanges $H$ and $L$. Consequently, every $G$-invariant prime divisor $D\in\Cl(W)$ has equal coefficients on $E_+,E_-$ (hence lies in $\ZZ H\oplus\ZZ L\oplus\ZZ B$) and then equal coefficients on $H,L$, giving $D\sim a(H+L)+bB=aA+bB$ with $a,b\in\ZZ$. In particular, $D$ is Cartier everywhere on~$W$.

Intersecting $D$ with a general fibre $C_q$ of $W\to\Pp^2$ ($A\cdot C_q=2$, $B\cdot C_q=0$) gives $a\geq 0$. If $a=0$, intersecting with $A^2$ gives $b\geq 1$, so $D-B$ is linearly equivalent to an effective divisor. Assume now that $a\geq 1$. Consider the prime divisor $D_s:=\{s=0\}=\{s=0,\,wz+vy^2=0\}\subset W$, which has class $H-B$ on $W$ and class $L+B$ inside $\{s=0\}\times_{\Pp^2}\Bl_o\Pp^3\cong\Bl_o\Pp^3$ (where $wz+vy^2=0$ is integral because $z$ and $y^2$ are coprime). Since $H|_{D_s}=0$ and on $\Bl_o\Pp^3$ we have $L^3=L^2B=LB^2=1$ and $B^3=0$, it follows that $L^2D_s=LBD_s=2$. Because $\tau(D_s)=\{v=0\}\neq D_s$, the $G$-invariant prime divisor $D$ is distinct from $D_s$, so nefness of $L$ gives
\[
0\leq L\cdot D_s\cdot D=L\cdot D_s\cdot(aH+aL+bB)=2(a+b),
\]
whence $a+b\geq 0$. If $b\geq 1$, then $D-B\sim aA+(b-1)B$ is effective up to linear equivalence. If $b=-k\leq 0$ with $k\geq 1$, then $D-(A-B)\sim(a-k)A+(k-1)(A-B)$ (where $A-B\sim D_s+L$), while if $k=0$ then $D-(A-B)\sim(a-1)A+B$.

Using \eqref{eq:W-ints} together with $B^3=0$, we see that for $0\leq x\leq 1$ the divisor $A-x(A-B)=(1-x)A+xB$ is nef, whereas for $x>1$ its intersection with the moving fibre $C_q$ is $2(1-x)<0$. Therefore
\[
\mathsf{J}(A-B)=\frac{1}{20}\int_0^1\bigl((1-x)A+xB\bigr)^3 dx=\frac{20+8+2+0}{80}=\frac{3}{8}.\qedhere
\]
\end{proof}

\begin{prop}\label{prop:emb-section-count}
Let $S:=\{z=0\}\subset W$, a prime divisor of class $B$. For every $m\geq 1$ and $0\leq k\leq 2m$, the $k$-th graded piece $\gr_S^k H^0(W,mA)$ decomposes as a direct sum over $n\in[k,2m]$ of subspaces of dimension
\begin{equation}\label{eq:dmnk}
d_m(n,k):=(r_n+1)(n-k+1)-r_n\max(n-k-1,0),\qquad r_n:=\min(n,2m-n).
\end{equation}
In particular, on $\mathcal{T}:=\{(u,e)\in\Rr^2\mid 0\leq e\leq u\leq 2\}$ with limiting density $f(u,e):=u+2\min(u,2-u)-e$, we have
\begin{equation}\label{eq:emb-integrals}
\iint_{\mathcal{T}} f\,du\,de=\frac{10}{3},\qquad
\iint_{\mathcal{T}} e f\,du\,de=\frac{11}{6},\qquad
\iint_{\mathcal{T}} u f\,du\,de=\frac{13}{3},
\end{equation}
and consequently $\mathsf{J}(B)=S_{X_\circ}(S)=\frac{11}{20}<1$.
\end{prop}

\begin{proof}
Pushing forward $0\to\Oo_\Ff((m-1)A-(k+1)B)\xrightarrow{\cdot R}\Oo_\Ff(mA-kB)\to\Oo_W(mA-kB)\to 0$ to $\Pp^2$ (as in \eqref{eq:emb-hilb}) identifies $H^0(W,mA-kB)$ with $V_{m,k}/R\,V_{m-1,k+1}$, where
\[
V_{m,k}:=\bigoplus_{0\leq i,l\leq m} s^it^{m-i}v^lw^{m-l}\,H^0\bigl(\Pp^2,\Oo_{\Pp^2}(i+l-k)\bigr)
\]
(with $H^0(\Pp^2,\Oo_{\Pp^2}(d))=0$ for $d<0$). On $S=\{z=0,\,R_0=0\}\subset\Ff|_{z=0}$, where $R_0:=swx^2+tvy^2$ is irreducible, the exact sequence on $\Ff|_{z=0}$ shows that the kernel of restriction $V_{m,k}|_{z=0}\to H^0(S,(mA-kB)|_S)$ is $R_0\,V_{m-1,k+1}|_{z=0}$. Lifting any $Q_0\in V_{m-1,k+1}|_{z=0}$ trivially to $V_{m-1,k+1}$ shows that an element of $V_{m,k}$ vanishes on $S$ if and only if it belongs to $zV_{m,k+1}+R\,V_{m-1,k+1}$. Hence
\[
\gr_S^k H^0(W,mA)\cong\frac{V_{m,k}|_{z=0}}{R_0\,V_{m-1,k+1}|_{z=0}}.
\]
Since both terms of $R_0=swx^2+tvy^2$ increase $n:=i+l$ by~$1$, this quotient splits over $n\in[k,2m]$. For fixed $(n,k)$, there are $r_n+1$ pairs $(i,l)$ with $0\leq i,l\leq m$ and $i+l=n$, each multiplying a binary form in $\mathbb{C}[x,y]_{n-k}$ of dimension $n-k+1$, and $r_n$ pairs $(i',l')$ with $0\leq i',l'\leq m-1$ and $i'+l'=n-1$, each multiplying a binary form in $\mathbb{C}[x,y]_{n-k-2}$ of dimension $\max(n-k-1,0)$. Since multiplication by $R_0$ is injective, subtracting yields \eqref{eq:dmnk}.

For $k<n$ we have $d_m(n,k)=n-k+2r_n+1$, while the boundary row $k=n$ has $d_m(n,n)=r_n+1$ and contributes $O(m^2)$ to unweighted sums and $O(m^3)$ to sums with a weight of size $O(m)$. Setting $u=n/m$ and $e=k/m$ yields the limiting density $f(u,e)=u+2\min(u,2-u)-e$ on $\mathcal{T}$. Direct integration gives \eqref{eq:emb-integrals}, and dividing $\iint_{\mathcal{T}} ef$ by $\iint_{\mathcal{T}} f$ yields $\mathsf{J}(B)=\frac{11/6}{10/3}=\frac{11}{20}$.
\end{proof}

\subsection{The three curve centres and K-polystability of $X_\circ$}

\begin{prop}\label{prop:emb-curves}
For every $G$-invariant divisorial valuation $\nu$ over $X_\circ$ whose centre on $W$ is one of the curves $\Gamma_0$, $C_r$, or $\Gamma$, we have $\beta_{X_\circ}(\nu)>0$. Consequently, $X_\circ$ is K-polystable.
\end{prop}

\begin{proof}
Set $a:=A_{X_\circ}(\nu)$. We treat the three curve centres separately using Lemma~\ref{lem:two-filtration}.

\medskip
\noindent\emph{Case 1: $\Center_W(\nu)=\Gamma_0=\{z=t=w=0\}$.}
Use the prime surface $S=\{z=0\}\sim B$ of Proposition~\ref{prop:emb-section-count}. At the generic point of $\Gamma_0$, the coordinates $s,v,x,y$ are units and $R_w=sx^2\neq 0$, so $W$ and the Cartier surface $S$ are smooth with transverse parameters $z,t$ along $\Gamma_0$. Since $h$ is crepant, $(W,S)$ is plt near $\Gamma_0$ and $a-b=A_{W,S}(\nu)>0$ for $b:=\nu(S)>0$. Setting $s=v=1$ on $S$ gives $w=-(y^2/x^2)t$. Substituting into any nonzero element of the $(n,k)$-summand of $\gr_S^k H^0(W,mA)$ factors out the exact power $t^{2m-n}$ times a nonzero rational function of $(x,y)$ (whose vanishing would mean vanishing on the dense chart of $S$). Because distinct values of $n$ give distinct powers of $t$, the $\ord_{\Gamma_0}$-filtration on $\gr_S^k H^0(W,mA)$ has graded pieces precisely the $(n,k)$-summands, with order $2m-n$ and dimension $d_m(n,k)$. By \eqref{eq:emb-integrals},
\[
U_{\Gamma_0}=\frac{3}{10}\iint_{\mathcal{T}}(2-u)f(u,e)\,du\,de=\frac{3}{10}\left(\frac{20}{3}-\frac{13}{3}\right)=\frac{7}{10}.
\]
Lemma~\ref{lem:two-filtration}(i) and Proposition~\ref{prop:emb-section-count} give $S_{X_\circ}(\nu)\leq\frac{11}{20}b+\frac{7}{10}(a-b)<a$.

\medskip
\noindent\emph{Case 2: $\Center_W(\nu)=C_r$.}
Take the prime surface $S\subset W$ lying over the line $\{y=x\}\subset\Pp^2$, so that $S\sim B$ and hence $S_{X_\circ}(S)=\mathsf{J}(B)=\frac{11}{20}$. Over $\{y=x\}$, the discriminant $z^4-x^4$ has four distinct simple roots, so $S$ avoids $\Sing(W)$ and is smooth; since its generic fibre is integral and all fibres have dimension~$1$, $S$ is a prime Cartier divisor. Thus $h$ is crepant, $(W,S)$ is plt near $C_r$, and for $b:=\nu(S)>0$ we have $a-b=A_{W,S}(\nu)>0$. Under the first projection, $S$ is the blow-up of the plane $\{X_2=X_1\}\cong\Pp^2_{[X_1:X_3:t]}$ first at $o=[0:0:1]$ and then transversely at the four points $p_z=[1:z:-z^3]$ ($z^4=1$). No line through $o$ passes through two of the $p_z$, and no three of the $p_z$ are collinear (a line $aX_1+bX_3+ct=0$ with $c\neq 0$ through three fourth roots of unity would force their sum to vanish, which is impossible). Hence $S$ is a smooth del Pezzo surface of degree~$4$.

Denoting by $h_S:=H|_S$, by $e_0$ the exceptional curve over $o$, and by $e_1,\dots,e_4$ those over the four points, put $f_0:=B|_S=h_S-e_0$ (lines through $o$, with $C_r\sim f_0$) and $f_1:=2h_S-(e_1+\cdots+e_4)$ (the base-point-free pencil of conics through the four points). Then $f_0^2=f_1^2=0$, $f_0f_1=2$, $-K_S=f_0+f_1$ is ample, and restricting $A=2H+2B-E_+-E_-$ yields $A|_S=2f_0+f_1$. In grade $k=\ord_S$, the leading sections of residual order at least $j\geq 1$ along $C_r$ inject into $H^0(S,D_{m,k+j})$, where
\[
D_{m,k+j}:=mA|_S-(k+j)f_0=\alpha f_0+mf_1,\qquad \alpha:=2m-k-j.
\]
For $\alpha<0$ this space vanishes by intersection with $f_1$. For $\alpha\geq 0$, $D_{m,k+j}$ is nef, so $D_{m,k+j}-K_S=(\alpha+1)f_0+(m+1)f_1$ is ample as the sum of a nef and an ample divisor (in particular, at $k+j=2m$ it is $f_0+(m+1)f_1$ of square $4(m+1)$). Writing $D:=D_{m,k+j}$, Kodaira vanishing and Riemann--Roch on the rational surface $S$ give
\[
h^0(S,D)=1+\tfrac{1}{2}D\cdot(D-K_S)=(2m+1)\alpha+m+1,
\]
and in particular $h^0(S,mf_1)=m+1$. The sum in \eqref{eq:UC-def} counts each space of residual order \emph{at least} $j$ once; for fixed $\alpha$ there are $2m-\alpha$ pairs $(k,j)$ with $k\geq 0$ and $j\geq 1$ (so the boundary $\alpha=0$ contributes at most $2m(m+1)$). Using \eqref{eq:emb-hilb}, we obtain
\[
U_{C_r}\leq\lim_{m\to\infty}\frac{\displaystyle\sum_{\alpha=0}^{2m-1}(2m-\alpha)\bigl((2m+1)\alpha+m+1\bigr)}{mN_m}=\lim_{m\to\infty}\frac{4m^2+3m+2}{5m^2+5m+3}=\frac{4}{5}.
\]
Lemma~\ref{lem:two-filtration}(i) therefore gives $S_{X_\circ}(\nu)\leq\frac{11}{20}b+\frac{4}{5}(a-b)<a$.

\medskip
\noindent\emph{Case 3: $\Center_W(\nu)=\Gamma=\{s=v=z=0\}$.}
Let $\sigma\colon\widetilde{W}\to W$ be the blow-up of $\Gamma$, with exceptional divisor $F$. Along $\Gamma$, both $t$ and $w$ are everywhere nonzero, so $R_z=tw\neq 0$ everywhere along $\Gamma$ (including where $xy=0$). Writing $z(tw+svz^2)=-swx^2-tvy^2$ shows that $\Ii_\Gamma$ is locally generated by the regular sequence $(s,v)$ at every point of $\Gamma$, with classes $H-B$ and $L-B$. Dualizing the conormal isomorphism gives
\[
N_{\Gamma/W}\cong\Oo_\Gamma(H-B)\oplus\Oo_\Gamma(L-B)\cong\Oo_{\Pp^1}(-1)^{\oplus 2},
\]
since $H$ and $L$ restrict trivially to $\Gamma$. Hence $F=\Pp(N_{\Gamma/W})\cong\Pp^1_{x,y}\times\Pp^1_{s,v}$ with $\Oo_F(-F)=\Oo_F(1,1)$. Near $F$, $\widetilde{W}$ is smooth with $K_{\widetilde{W}}=\sigma^*K_W+F$, so crepancy of $h$ gives $A_{X_\circ}(F)=2$.

To compute the $\ord_F$-filtration on $H^0(W,mA)=V_{m,0}/R\,V_{m-1,1}$, assign weight~$1$ to $s,v,z$ and weight~$0$ to $x,y,t,w$. The minimum-weight initial form of $R=twz+swx^2+tvy^2+svz^3$ (of weight~$1$, while $svz^3$ has weight~$5$) is
\[
R_1:=twz+swx^2+tvy^2.
\]
On the chart $t=w=1$ near $\Gamma$, we have $\Ii_\Gamma=(s,v)$ and $z=-M+O((s,v)^5)$, where $M:=sx^2+vy^2$. If a multihomogeneous initial sum $P_{(j)}\in(V_{m,0})_{\mathrm{wt}\,j}$ vanishes upon setting $t=w=1$ and $z=-M$, homogeneity implies that it vanishes on the dense open chart $\{tw\neq 0\}$ of $\{R_1=0\}$. Since $R_1$ is primitive and linear in $z$ ($\gcd(tw,swx^2+tvy^2)=1$), it is irreducible, so $P_{(j)}=R_1Q_{(j-1)}$. Because $R_1$ has $(H,L,B)$-class $A+B$, the quotient $Q_{(j-1)}$ has class $(m-1)A-B$ and weight $j-1$, hence lies in $(V_{m-1,1})_{\mathrm{wt}\,j-1}$. Subtracting $RQ_{(j-1)}$ preserves the section and strictly increases its minimum weight (as $R-R_1$ has weight~$5$); this process terminates because weights in $V_{m,0}$ are bounded above by $4m$. Any surviving initial form evaluates to a nonzero homogeneous polynomial in the two transverse parameters at the generic point of $\Gamma$, giving exact order~$j$, while every multiple of $R_1$ vanishes in the leading image. Thus
\[
\gr_F^j H^0(W,mA)\cong\frac{(V_{m,0})_{\mathrm{wt}\,j}}{R_1\,(V_{m-1,1})_{\mathrm{wt}\,j-1}},
\]
with leading restriction to $F$ obtained by substituting $t=w=1$ and $z=-M$.

For each fixed weight $j$, filter $\gr_F^j H^0(W,mA)$ further by the $z$-exponent $k$ (lowest exponent first). The lowest $z$-exponent part of the principal generator $R_1$ is the nonzerodivisor $R_0=swx^2+tvy^2$, so for any multiplier $Q$ the lowest $z$-part of $R_1Q$ is $R_0$ times that of $Q$. This describes the entire initial relation space, so the associated graded pieces have dimensions $d_m(n,k)$ from \eqref{eq:dmnk} with $n+k=j$. By \eqref{eq:emb-integrals},
\[
S_{X_\circ}(F)=\frac{3}{10}\iint_{\mathcal{T}}(u+e)f(u,e)\,du\,de=\frac{3}{10}\left(\frac{13}{3}+\frac{11}{6}\right)=\frac{37}{20}<2=A_{X_\circ}(F),
\]
settling the case $\nu=\ord_F$.

Assume now that $\nu\neq\ord_F$, so $Z_F:=\Center_{\widetilde{W}}(\nu)\subsetneq F$ is a proper $G$-invariant closed subvariety. Because $\Gamma\subset W$ contains no $G$-fixed points (Lemma~\ref{lem:emb-centres}(i)), $Z_F$ must be a $G$-invariant integral curve dominating $\Pp^1_{x,y}$. On $t=w=1$, rescaling $[s:t]$ and $[v:w]$ gives torus weights $-2,2$ to $s,v$ and $1,-1$ to $x,y$. The two sections $\{s=0\}$ and $\{v=0\}$ are exchanged by $\tau$. On the open torus of $F$, the ratio $sx^2/(vy^2)$ is torus-invariant with irreducible fibres, so $Z_F$ must be one of the smooth rational curves
\[
\Phi_\lambda:=\{sx^2=\lambda vy^2\}\subset F=\Pp^1_{x,y}\times\Pp^1_{s,v},\qquad \lambda\in\mathbb{C}^*
\]
(in fact only $\lambda=\pm 1$ are $\tau$-invariant, though the bound below holds uniformly for all $\lambda\in\mathbb{C}^*$).

In grade $j$, the space $W_j:=\gr_F^j H^0(W,mA)\subseteq H^0(F,\Oo_F(j,j))$ is spanned by the restrictions
\[
s^i v^l M^k P_{n-k}(x,y),\qquad n=i+l,\quad j=n+k,\quad 0\leq i,l\leq m,\quad 0\leq k\leq n.
\]
Since $n=i+l\leq 2m$, every section in $W_j$ is divisible by $M^{k_0}$, where $k_0:=\max(0,j-2m)$. At $p_A:=\{x=v=0\}$ (chart $y=s=1$), assigning weights $1,2$ to $x,v$ gives $M|_{y=s=1}=x^2+v$ weight~$2$, and since $l+k=j-i\geq j-m$, every section in $W_j$ has weighted order at least $2(j-m)_+$ at $p_A$ (where $r_+:=\max(r,0)$). Symmetrically, at $p_B:=\{y=s=0\}$ (chart $x=v=1$) with weights $1,2$ on $y,s$, every section in $W_j$ has weighted order at least $2(j-m)_+$.

Let $E_\lambda:=sx^2-\lambda vy^2$ define $\Phi_\lambda$ (so $E_{-1}=M$). For any $g\in W_j\setminus\{0\}$ with $r:=\ord_{\Phi_\lambda}(g)$, set $k':=r$ if $\lambda=-1$ and $k':=r+k_0$ if $\lambda\neq -1$. In both cases $r\leq k'$ and $k'\geq k_0\geq j-2m$. Dividing $g$ by $M^{k'}$ (when $\lambda=-1$) or by $M^{k_0}E_\lambda^r$ (when $\lambda\neq -1$) yields a section $\tilde g\in H^0(F,\Oo_F(j-2k',j-k'))$ not vanishing identically on $\Phi_\lambda$; hence $j-2k'\geq 0$. Putting $n':=j-k'$, we obtain $0\leq k'\leq n'\leq 2m$, and the map $(j,r)\mapsto(n',k')$ is injective (since $j=n'+k'$ determines $k_0$ and hence~$r$).

Parametrizing $\Phi_\lambda\cong\Pp^1_{[u_0:u_1]}$ by $([x:y],[s:v])=([u_0:u_1],[\lambda u_1^2:u_0^2])$, the second projection has degree~$2$, so $\Oo_F(j-2k',j-k')|_{\Phi_\lambda}\cong\Oo_{\Pp^1}(3j-4k')$. Since both $M$ and $E_\lambda$ are weight-homogeneous of weight~$2$ at $p_A$ and $p_B$, the quotient $\tilde g$ has weighted order at least $2(j-m-k')_+$ at both $p_A$ and $p_B$. Along $\Phi_\lambda$, the local substitutions near $p_A$ ($u_0=0$) and $p_B$ ($u_1=0$) are $v=\lambda^{-1}x^2$ and $s=\lambda y^2$, so $\tilde g|_{\Phi_\lambda}$ vanishes to order at least $2(j-m-k')_+$ at each of $p_A,p_B$. Restricting $\tilde g$ to $\Phi_\lambda$ therefore embeds $\gr_{\Phi_\lambda}^r(W_j)$ into sections of a line bundle on $\Pp^1$ of degree
\[
3j-4k'-4(j-m-k')_+=n'+2\min(n',2m-n')-k'\geq 0,
\]
giving
\[
\dim\gr_{\Phi_\lambda}^r(W_j)\leq n'+2\min(n',2m-n')-k'+1.
\]
Weighting by $r\leq k'$ and summing over the injective set of indices bounds the total weight by $U_\Phi(m)$ from Proposition~\ref{prop:exact-sums}. Off the diagonal $k'=n'$, the majorant equals $d_m(n',k')$, while the excess on the diagonal contributes only $O(m^3)$ after weighting; thus $U_{\Phi_\lambda}\leq 11/20$. (The exact residual weights are computed in Proposition~\ref{prop:residual-exact} below.)

Since $\widetilde{W}$ and $F$ are smooth near $\Phi_\lambda$, the pair $(\widetilde{W},F)$ is plt there, and $a-2b=A_{\widetilde{W},F}(\nu)>0$ for $b:=\nu(F)>0$. Applying Lemma~\ref{lem:two-filtration}(ii) gives
\[
S_{X_\circ}(\nu)\leq\frac{37}{20}b+\frac{11}{20}(a-2b)=\frac{11}{20}a+\frac{15}{20}b\leq\frac{37}{40}a<a.
\]

Finally, every $G$-invariant prime divisor $D$ on $W$ has $A_{X_\circ}(D)=1$, and Lemma~\ref{lem:emb-centres} together with Proposition~\ref{prop:emb-section-count} yields
\[
S_{X_\circ}(D)\leq\max\bigl\{\mathsf{J}(B),\,\mathsf{J}(A-B)\bigr\}=\max\left\{\frac{11}{20},\,\frac{3}{8}\right\}<1.
\]
Since there are no $G$-fixed points on $W$, the three curve cases and the divisor estimate exhaust all possible $G$-invariant centres on $W$, proving $\beta_{X_\circ}(\nu)>0$ for every $G$-invariant prime divisor over $X_\circ$. By Theorem~\ref{thm:val-crit}, $X_\circ$ is K-polystable.
\end{proof}

\subsection{Exact finite-$m$ graded sums and proof of Theorem~\ref{thm:examples}}

\begin{prop}\label{prop:exact-sums}
For every integer $m\geq 1$, let $W_B(m)$, $W_F(m)$, and $W_{\Gamma_0}(m)$ denote the sums of $d_m(n,k)$ over $0\leq k\leq n\leq 2m$ weighted by $k$, $n+k$, and $2m-n$, respectively, and let $U_\Phi(m)$ denote the sum of $k'\bigl(n'+2\min(n',2m-n')-k'+1\bigr)$ over $0\leq k'\leq n'\leq 2m$. Then
\begin{align*}
6\,W_B(m)&=m(11m^3+12m^2+10m+3),\\
6\,W_F(m)&=m(37m^3+54m^2+41m+12),\\
6\,W_{\Gamma_0}(m)&=m(14m^3+18m^2+13m+3),\\
6\,U_\Phi(m)&=m(m+1)(11m^2+7m+3).
\end{align*}
\end{prop}

\begin{proof}
For a fixed $n$, write $r:=r_n$. Since $d_m(n,k)=n-k+1+2r-r\mathbf{1}_{\{k=n\}}$, the row sum $T_n:=\sum_{k=0}^n d_m(n,k)$ and its $k$-weighted sum $P_n:=\sum_{k=0}^n k\,d_m(n,k)$ are
\[
T_n=\frac{(n+1)(n+2)}{2}+(2n+1)r,\qquad P_n=\frac{n(n+1)(n+2)}{6}+n^2r.
\]
The four sums in order are the sums over $0\leq n\leq 2m$ of $P_n$, $nT_n+P_n$, $(2m-n)T_n$, and $P_n+nr$. Splitting at $n=m$ (with $r=n$ for $0\leq n\leq m$ and $r=2m-n$ for $m<n\leq 2m$) and summing powers up to degree~$3$ yields the stated identities. Dividing by $mN_m=m(2m+1)(5m^2+5m+3)/3$ from \eqref{eq:emb-hilb} recovers the limits $11/20$, $37/20$, $7/10$, and the upper bound $11/20$ used above.
\end{proof}

Although the bounds in Proposition~\ref{prop:emb-curves} already suffice for K-polystability, we record the exact residual weights for $C_r$ and $\Phi_\lambda$ as a sharp refinement of our leading-image estimates. For a flag $S\supset C$ as in Lemma~\ref{lem:two-filtration}, write $W_C(m):=\sum_{i\geq 0}\sum_{j\geq 1}\dim C_i^j$.

\begin{prop}\label{prop:residual-exact}
Using the surface over $\{y=x\}$ for $C_r$ and the exceptional divisor $F$ of $\Bl_\Gamma W$ for $\Phi_\lambda$, we have
\begin{align*}
W_{C_r}(m)&=W_{\Gamma_0}(m),&
W_{\Phi_{-1}}(m)&=W_B(m),\\
W_{\Phi_\lambda}(m)&=W_B(m)-\frac{2m(m+1)(m^2+m+1)}{3}
&&(\lambda\in\mathbb{C}^*\setminus\{-1\}).
\end{align*}
In particular, $U_{C_r}=7/10$, $U_{\Phi_{-1}}=11/20$, and $U_{\Phi_\lambda}=7/20$ for all $\lambda\in\mathbb{C}^*\setminus\{-1\}$.
\end{prop}

\begin{proof}
\emph{Step 1: The flag over $\{y=x\}$.}
Keep $S,f_0,f_1$ from Case~2 of Proposition~\ref{prop:emb-curves}. The point $P:=S\cap\Gamma$ lies over $[1:1:0]\in\Pp^2$ and is disjoint from $C_r$. On the chart $x=y=t=w=1$, the defining equation of $S$ is $z+s+v+svz^3=0$, so $s,v$ are local parameters at $P$. The curves $e:=\{s=0\}|_S$ and $e':=\{v=0\}|_S$ are the exceptional section $e_0$ and its image under $\tau$; both are $(-1)$-curves meeting transversely at $P$ alone, with $e+e'\sim f_1$. Since every monomial in $V_{m,k}$ has $(s,v)$-degree $n=i+l\geq k$, the $k$-th leading image $E_k=\gr_S^k H^0(W,mA)$ lies in $H^0\bigl(S,\Ii_P^k((2m-k)f_0+mf_1)\bigr)$.

For $k,j\geq 0$ with $k+j\leq 2m$, set $\alpha:=2m-k-j$. We claim that
\begin{equation}\label{eq:point-jets}
h_{k,j}:=h^0\bigl(S,\Ii_P^k(\alpha f_0+mf_1)\bigr)=1+2m\alpha+\alpha+m-\binom{k+1}{2}+\left\lfloor\frac{(k-\alpha)_+^2}{2}\right\rfloor.
\end{equation}
When $\alpha=0$, choose $s_0,s_1\in H^0(S,f_1)$ with $s_0(P)\neq 0$ and $\Div(s_1)=e+e'$. By transversality of $e$ and $e'$ at $P$, the $m+1$ sections $s_0^{m-i}s_1^i$ ($0\leq i\leq m$) have distinct vanishing orders $2i$ at $P$ and form a basis of $H^0(S,mf_1)$ by Case~2; counting $i$ with $2i\geq k$ gives $h_{k,2m-k}=m+1-\lceil k/2\rceil$, matching \eqref{eq:point-jets}.

When $\alpha\geq 1$, blow up $P$ to obtain $S'$ with exceptional curve $E_P$ (retaining the notation for pullbacks). Then $-K_{S'}=f_0+f_1-E_P$ is nef and big: the fibre of $|f_0|$ through $P$ is smooth (by the discriminant) and its strict transform meets $-K_{S'}$ in~$1$, while every other integral curve meets both $f_0-E_P$ and $f_1$ nonnegatively, and $(-K_{S'})^2=3$. The strict transforms of $e$ and $e'$ are disjoint $(-2)$-curves, each having intersection number $\alpha-k$ with $D:=\alpha f_0+mf_1-kE_P$. Thus every effective member of $|D|$ contains at least $w:=\lceil(k-\alpha)_+/2\rceil$ copies of each; removing them leaves
\[
D':=\alpha f_0+(m-w)f_1-cE_P,\qquad c:=k-2w.
\]
Here $0\leq c\leq\alpha$ (since $c=k$ if $k\leq\alpha$, and $c\in\{\alpha-1,\alpha\}$ otherwise) and $c+w=k-w\leq(k+\alpha)/2\leq m$. Hence $D'=c(-K_{S'})+(\alpha-c)f_0+(m-w-c)f_1$ is nef, so $D'-K_{S'}$ is nef and big. Kawamata--Viehweg vanishing and Riemann--Roch yield
\[
h_{k,j}=\chi(D')=\chi(D)+2w(k-\alpha-w),
\]
establishing \eqref{eq:point-jets}.

For $j=0$, summing \eqref{eq:dmnk} over $n$ gives
\[
\dim E_k=\sum_{n=k}^{2m}d_m(n,k)=
\begin{cases}
4m^2-2mk+3m-k+1-\binom{k+1}{2}, & k\leq m,\\
1+3(2m-k)(2m-k+1)/2, & k\geq m
\end{cases}
\]
(since $\dim E_k$ depends only on the linear equivalence class $S\sim B$). This coincides with $h_{k,0}$, so the inclusion $E_k\subseteq H^0\bigl(S,\Ii_P^k((2m-k)f_0+mf_1)\bigr)$ is an equality. Because $C_r$ is disjoint from $P$, imposing residual order at least $j$ along $C_r$ cuts out a subspace of dimension $h_{k,j}$ (and $0$ when $k+j>2m$ by intersection with $f_1$). In particular, the boundary terms $\alpha=0$ with $j\geq 1$ contribute $\sum_{k=0}^{2m-1}(m+1-\lceil k/2\rceil)=m(m+2)$. Summing \eqref{eq:point-jets} over all $k,\alpha\geq 0$ with $k+\alpha\leq 2m-1$, and grouping the floor term by the positive difference $k-\alpha$ (even and odd separately), gives
\[
2\sum_{i=1}^{m-1}(m-i)i^2+2\sum_{i=0}^{m-1}(m-i)i(i+1)=\frac{m(m+1)(m^2-1)}{3}.
\]
Adding the polynomial terms yields $m(14m^3+18m^2+13m+3)/6=W_{\Gamma_0}(m)$.

\medskip
\noindent\emph{Step 2: The flags on $F$.}
Keep $W_j,n',k',r,k_0$ from Case~3 of Proposition~\ref{prop:emb-curves}. For $k'<n'$, the upper bound for $\dim\gr_{\Phi_\lambda}^r W_j$ obtained there equals $d_m(n',k')$. When $n'=k'$, the quotient $\tilde g$ has bidegree $(0,k')$, so it is a binary form in $s,v$ that the two endpoint bounds force to be divisible by $(sv)^{(k'-m)_+}$; its space therefore has dimension at most $k'-2(k'-m)_++1=d_m(k',k')$. For fixed $j$, the dimensions of all residual pieces sum to $\dim W_j=\sum_{n'+k'=j}d_m(n',k')$. Since $r\mapsto(n',k')$ is injective, every upper bound must be attained (with any missing index contributing~$0$).

For $\lambda=-1$ we have $r=k'$, so $W_{\Phi_{-1}}(m)=W_B(m)$. For $\lambda\neq -1$ we have $r=k'-(j-2m)_+$, so the loss relative to $W_B(m)$ is
\[
\sum_{n=m+1}^{2m}\sum_{k=2m-n}^{n}(n+k-2m)d_m(n,k)=\frac{2m(m+1)(m^2+m+1)}{3}.
\]
Indeed, setting $p:=n-m$ and $i:=k-(2m-n)$ transforms the inner sum into $\sum_{i=0}^{2p}i(2m+1-i)-2p(m-p)$ (including the diagonal correction), and summing over $1\leq p\leq m$ yields the displayed formula. Dividing by $mN_m$ gives the stated limits.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:examples}]
Part~(i) is proved in Propositions~\ref{prop:ex1-geom}--\ref{prop:ex1-models}. Part~(ii) is proved in Propositions~\ref{prop:double-tc-geom} and~\ref{prop:double-tc-kps} (and Proposition~\ref{prop:rank2-unique-proj}(ii) excludes any reduced four-cubic centre). Part~(iii) is proved in Propositions~\ref{prop:double-r-geom} and~\ref{prop:double-r-kps}. Part~(iv) is proved in Propositions~\ref{prop:emb-geom}, \ref{prop:emb-smooth}, and~\ref{prop:emb-curves}. Finally, part~(v) is proved in Proposition~\ref{prop:toric}.
\end{proof}


\begin{thebibliography}{KLPZ26}

\bibitem[ADL23]{ADL23}
K.~Ascher, K.~DeVleming, and Y.~Liu, \textit{K-stability and birational models of moduli of quartic K3 surfaces}, Invent. Math. \textbf{232} (2023), no.~2, 471--552, \arxivref{2108.06848}.

\bibitem[AZ22]{AZ22}
H.~Abban and Z.~Zhuang, \textit{K-stability of Fano varieties via admissible flags}, Forum Math. Pi \textbf{10} (2022), e15, 1--43, \arxivref{2003.13788}.

\bibitem[BCHM10]{BCHM10}
C.~Birkar, P.~Cascini, C.~D.~Hacon, and J.~McKernan, \textit{Existence of minimal models for varieties of log general type}, J. Amer. Math. Soc. \textbf{23} (2010), no.~2, 405--468.

\bibitem[Ber16]{Ber16}
R.~J.~Berman, \textit{K-polystability of $\Qq$-Fano varieties admitting K\"ahler--Einstein metrics}, Invent. Math. \textbf{203} (2016), no.~3, 973--1025, \arxivref{1205.6214}.

\bibitem[BJ20]{BJ20}
H.~Blum and M.~Jonsson, \textit{Thresholds, valuations, and K-stability}, Adv. Math. \textbf{365} (2020), Paper No.~107062, \arxivref{1706.04548}.

\bibitem[CLMP24]{CLMP24}
I.~Cheltsov, O.~Li, S.~Ma'u, and A.~Pinardin, \textit{K-stability and space sextic curves of genus three}, \arxivref{2404.07803}.

\bibitem[CS09]{CS09}
I.~Cheltsov and C.~Shramov, \textit{Extremal metrics on del Pezzo threefolds}, Proc. Steklov Inst. Math. \textbf{264} (2009), 30--44, \arxivref{0810.1924}.

\bibitem[Eis95]{Eis95}
D.~Eisenbud, \textit{Commutative algebra with a view toward algebraic geometry}, Grad. Texts in Math. \textbf{150}, Springer, New York, 1995.

\bibitem[Fuj81]{Fuj81}
T.~Fujita, \textit{On the structure of polarized manifolds with total deficiency one. II}, J. Math. Soc. Japan \textbf{33} (1981), no.~3, 415--434.

\bibitem[Gal18]{Gal}
S.~Galkin, \textit{Small toric degenerations of Fano threefolds}, \arxivref{1809.02705}.

\bibitem[Kaw07]{Kaw07}
M.~Kawakita, \textit{Inversion of adjunction on log canonicity}, Invent. Math. \textbf{167} (2007), no.~1, 129--133, \arxivref{math/0511254}.

\bibitem[KLPZ26]{KLPZ26}
A.-S.~Kaloghiros, Y.~Liu, A.~Petracci, and J.~Zhao, \textit{The boundary of K-moduli of prime Fano threefolds of genus twelve}, \arxivref{2603.29827}.

\bibitem[KM98]{KM98}
J.~Koll\'ar and S.~Mori, \textit{Birational geometry of algebraic varieties}, Cambridge Tracts in Math. \textbf{134}, Cambridge Univ. Press, Cambridge, 1998.

\bibitem[Laz10]{Laz10}
R.~Lazarsfeld, \textit{A short course on multiplier ideals}, in \textit{Analytic and algebraic geometry}, IAS/Park City Math. Ser. \textbf{17}, Amer. Math. Soc., Providence, RI, 2010, pp.~451--494, \arxivref{0901.0651}.

\bibitem[LX19]{LX19}
Y.~Liu and C.~Xu, \textit{K-stability of cubic threefolds}, Duke Math. J. \textbf{168} (2019), no.~11, 2029--2073, \arxivref{1706.01933}.

\bibitem[LZ22]{LZ22}
Y.~Liu and Z.~Zhu, \textit{Equivariant K-stability under finite group action}, Internat. J. Math. \textbf{33} (2022), no.~1, Paper No.~\href{https://doi.org/10.1142/S0129167X22500070}{2250007}, \arxivref{2001.10557}.

\bibitem[LZ25]{LZ25}
Y.~Liu and J.~Zhao, \textit{K-moduli of Fano threefolds and genus four curves}, J. Reine Angew. Math. \textbf{824} (2025), 1--38, \arxivref{2403.16747}.

\bibitem[MM81]{MM81}
S.~Mori and S.~Mukai, \textit{Classification of Fano $3$-folds with $B_2\geq 2$}, Manuscripta Math. \textbf{36} (1981/82), no.~2, 147--162.

\bibitem[PS74]{PS74}
C.~Peskine and L.~Szpiro, \textit{Liaison des vari\'et\'es alg\'ebriques. I}, Invent. Math. \textbf{26} (1974), 271--302.

\bibitem[SD74]{SD74}
B.~Saint-Donat, \textit{Projective models of $K$-$3$ surfaces}, Amer. J. Math. \textbf{96} (1974), 602--639.

\bibitem[Stacks]{Stacks}
The Stacks Project Authors, \textit{The Stacks Project}, Tags \stackstag{052P}, \stackstag{062Z}, \stackstag{0638}, \stackstag{080C}, and \stackstag{02O7}.

\bibitem[Xu21]{Xu21}
C.~Xu, \textit{K-stability of Fano varieties: an algebro-geometric approach}, EMS Surv. Math. Sci. \textbf{8} (2021), no.~1--2, 265--354, \arxivref{2011.10477}.

\bibitem[XZ21]{XZ21}
C.~Xu and Z.~Zhuang, \textit{Uniqueness of the minimizer of the normalized volume function}, Camb. J. Math. \textbf{9} (2021), no.~1, \href{https://doi.org/10.4310/CJM.2021.v9.n1.a2}{149--176}, \arxivref{2005.08303}.

\end{thebibliography}
\end{document}